\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs,needspace}
\usepackage[hcentering,textwidth=160mm,textheight=244mm,top=24mm,footskip=27pt]{geometry}
\usepackage[unicode,hidelinks,hypertexnames=false]{hyperref}
\usepackage{bookmark}
\hypersetup{
  pdftitle={Toral Packets and the Higher-Rank Duke Problem for SL\unichar{8345} \unichar{8905} (G\unichar{8336}\unichar{8319})\unichar{691}},
  pdfauthor={Ruida Di and Jie Yang},
  pdfsubject={Equidistribution on spaces of lattices with marked points},
  pdfkeywords={toral packets, equidistribution, lattices, torsion points},
  bookmarksdepth=2}
\allowdisplaybreaks[1]

\makeatletter
\newcommand{\headingroom}[1]{%
  \par\if@nobreak\else\Needspace{#1\baselineskip}\fi}
\renewcommand{\tocsection}[3]{%
  \indentlabel{\@ifnotempty{#2}{\@ifempty{#1}%
    {\makebox[2em][l]{#2.}}{#1 #2.\quad}}}#3}

\AddToHook{cmd/part/before}{\headingroom{10}}
\AddToHook{cmd/section/before}{\headingroom{4}}
\AddToHook{cmd/subsection/before}{\headingroom{5}}
\newcommand{\keepstatement}[1]{%
  \AddToHook{env/#1/before}{\headingroom{8}}%
  \AddToHook{env/#1/begin}{\samepage}%
  \AddToHook{env/#1/end}{\@endparpenalty=-50\relax}}
\renewcommand{\author@andify}{%
  \nxandlist{\unskip,\space}{\unskip,\space}{\unskip,\space}}
\makeatother
\keepstatement{thm}
\keepstatement{prop}
\keepstatement{lem}
\keepstatement{cor}
\AddToHook{env/proof/before}{\headingroom{4}}

\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}

\newcommand{\proofpart}[1]{\headingroom{3}\smallskip\noindent\textup{(#1)}\enspace\ignorespaces}
\newcommand{\proofstep}[1]{\headingroom{3}\smallskip\noindent\emph{#1.}\enspace\ignorespaces}

\renewcommand{\Pr}{\operatorname{Pr}}
\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}\newcommand{\R}{\mathbb R}
\newcommand{\A}{\mathbb A}\newcommand{\C}{\mathbb C}\newcommand{\F}{\mathbb F}
\newcommand{\OO}{\mathcal O}\newcommand{\wh}{\widehat}
\newcommand{\cP}{\mathcal P}
\newcommand{\p}{\mathfrak p}\newcommand{\fd}{\mathfrak d}
\newcommand{\T}{\mathbb T}
\newcommand{\one}{\mathbf 1}\newcommand{\bx}{\boldsymbol x}
\newcommand{\bm}{\boldsymbol m}\newcommand{\N}{\mathrm N}

\DeclareMathOperator{\Tr}{Tr}\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\SL}{SL}\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\diag}{diag}\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\disc}{disc}\DeclareMathOperator{\Fix}{Fix}
\DeclareMathOperator{\covol}{covol}\DeclareMathOperator{\vol}{vol}
\DeclareMathOperator{\Law}{Law}
\newcommand{\ee}{\mathrm e}
\newcommand{\av}{\mathbb E}

\newcommand{\ok}{\mathfrak o}

\newcommand{\ip}{\mathfrak c}

\newcommand{\DDk}{\mathfrak d_k}
\newcommand{\ba}{\mathfrak a}
\newcommand{\bb}{\mathfrak b}
\newcommand{\bd}{\mathfrak e}
\newcommand{\bg}{\mathfrak m}
\newcommand{\nabs}{N_0}
\newcommand{\sA}{\mathcal A}

\newcommand{\PP}{\mathcal G}
\newcommand{\htk}{h_k}

\title[Toral packets and the Duke problem for $\mathrm{SL}_n\ltimes(\mathbb G_a^n)^r$]{%
Toral Packets and the\\
Higher-Rank Duke Problem for $\boldsymbol{\mathrm{SL}_n\ltimes(\mathbb G_a^n)^r}$}

\author{Ruida Di}
\address{\normalfont Ruida Di, \scshape Morningside Center of Mathematics and
Chinese Academy of Sciences,\newline
55 Zhongguancun E Rd, Beijing~100190, China}
\email{drdmath@amss.ac.cn}
\author{Jie Yang}
\address{\normalfont Jie Yang, \scshape Qiuzhen College, Tsinghua University,
Beijing~100084, China}
\email{yangjie23@mails.tsinghua.edu.cn}


\begin{document}
\raggedbottom
\clubpenalty=10000
\widowpenalty=10000
\displaywidowpenalty=10000
\postdisplaypenalty=800

\begin{abstract}
We give a higher-dimensional analogue of Duke's theorem on the
equidistribution of closed geodesics on the modular surface.
For a sequence of totally real number fields of fixed degree at least
two, the full ideal-class packets of their maximal orders equidistribute
if and only if no number field other than the rationals embeds into
infinitely many terms of the sequence. In composite degree, growth
of the discriminant alone need not suffice.

We also treat norm-one toral packets over any fixed totally real base
field. We consider totally real extensions of fixed degree at least two
and full modules in a fixed isomorphism class over the base ring of
integers. The packets equidistribute if and only if the least height of
a multiplier outside the base field tends to infinity. The modules need
not be invertible over their multiplier orders.

In relative degree at least three, we allow a fixed number of prescribed
torsion points. Suppose the lattices equidistribute. Joint equidistribution
then fails precisely when a fixed nontrivial linear relation over the
base ring of integers holds among the points along an infinite subsequence.
We also obtain an asymptotic comparison with finite orbit averages in
the fibers, uniformly over all prescribed tuples.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}\label{v:intro}
\subsection{Main results}\label{v:results}
We study the higher-rank Duke problem for
$\SL_n\ltimes(\mathbb G_a^n)^r$, where $\SL_n$ acts by the standard
representation on each of the $r$ summands. The case $r=0$ concerns
lattices alone. Each additional summand records a point on the quotient
torus. We give an arithmetic criterion for the joint equidistribution of
a lattice and a prescribed tuple of torsion points. We also determine
the distribution of the points when only the underlying lattices are
assumed to equidistribute.

\smallskip\noindent\emph{Lattices with marked points.}
Let $k$ be a totally real field of degree $d_0=[k:\Q]$, with ring of integers $\ok$ and
$k_\infty=k\otimes_\Q\R$. Fix integers $n\ge3$, $r\ge0$ and a nonzero fractional
ideal $\ip$ of $\ok$. Set
\[
 P=\ok^{n-1}\oplus\ip,\qquad
 G_k=\prod_{\tau:k\hookrightarrow\R}\SL_n(\R),\qquad
 \Gamma_P=\{g\in\SL_n(k):gP=P\}.
\]
We use the diagonal embedding $\sigma:k\to k_\infty$,
$a\mapsto(\tau(a))_\tau$, also for vectors and matrices. Thus
$\Gamma_P\subset G_k$. A point of $X_{P,r}$ consists of a lattice
$\Lambda=g\sigma P$, $g\in G_k$, and an $r$-tuple in $k_\infty^n/\Lambda$.
We give $X_{P,r}$ the bundle topology over $X_{P,0}=G_k/\Gamma_P$,
identifying the fibers locally with $(k_\infty^n/\sigma P)^r$ via $g^{-1}$
for a local lift $g$.
The probability $m_{P,r}$ has Haar marginal on $X_{P,0}$ and product
Haar measure on each fiber $(k_\infty^n/\Lambda)^r$.

Let $K/k$ be a totally real extension of degree $n$ and set
$\nabs=[K:\Q]=nd_0$. Order the real embeddings $\sigma_j$ of $K$ above
each $\tau$ and write $j\mid\tau$ if $\sigma_j|_k=\tau$.
Grouping the coordinates by $\tau$, we write $\sigma$ also for
$a\mapsto(\sigma_j(a))_j$ from $K$ to $k_\infty^n$. This identifies
$K\otimes_\Q\R$ with $k_\infty^n$.

Let $M\subset K$ be a full $\ok$-module, i.e., a finitely generated
$\ok$-submodule spanning $K$ over $k$. Fix an $\ok$-isomorphism
$\vartheta:P\to M$ and $\bx=(x_1,\ldots,x_r)\in(K/M)^r$. We denote by
$\vartheta$ also the induced isomorphisms $k^n\to K$ and $k^n/P\to K/M$.

\smallskip\noindent\emph{The packet.}
For a number field $J$, write $\A_J$ and $\A_{J,f}$ for its adeles
and finite adeles. Let $N_{K/k}$ denote the relative norm, $\Res_{K/k}$
restriction of scalars, and $\mathbb G_m$ and $\mathbb G_a$ the
multiplicative and additive groups.
The norm-one torus and its adelic quotient are
\[
 T=\ker\big(\Res_{K/k}\mathbb G_m\xrightarrow{N_{K/k}}\mathbb G_m\big),
 \qquad [T]=T(k)\backslash T(\A_k).
\]
At a finite place $v$ of $k$, let $\ok_v$ be the valuation ring in the completion
$k_v$. For any full $\ok$-module $J$ write $J_v=J\otimes_{\ok}\ok_v$ and
$\wh J=\prod_{v\text{ finite}}J_v$.
Give the compact group $[T]$ Haar probability and let $t=(t_\infty,t_f)$
represent a class in $[T]$. Multiplication by $t_f$ transports $M$ to
$M(t)=K\cap t_f\wh M$ and each class in $K/M$ to a class in $K/M(t)$.
At infinity we divide the $j$-th coordinate by $t_{\infty,j}$ and
normalize the determinant over each $\tau$ using $\vartheta$.
Section~\ref{v:conventions} gives the formulas and proves that the lattice
$\Lambda_t$ and tuple $\bx_t$ depend only on the class of $t$.
Writing $\Law$ for distribution, we define the packet measures by
\[
   \lambda_{K,M,\bx}=\Law(\Lambda_t,\bx_t),\qquad
   \lambda_{K,M}=\Law(\Lambda_t).
\]
We suppress $\vartheta$ in the notation. An idele has absolute
module one if the product of its normalized local absolute values is one.

\smallskip\noindent\emph{The equidistribution criterion.}
Define the multiplier order of $M$ and the least height of a multiplier
outside $k$ by
\[
 \mathcal O=\{a\in K:aM\subseteq M\},\qquad
 \htk(\mathcal O)=\min_{\alpha\in\mathcal O\setminus k}\max_j|\sigma_j(\alpha)|.
\]
We impose no invertibility condition on $M$ over $\mathcal O$.
For $\bm=(m_1,\ldots,m_r)\in\ok^r$ put
$\bm\cdot\bx=\sum_{j=1}^r m_jx_j$. Denote the additive order of $y\in K/M$
by $\ord_{K/M}(y)$, or simply by $\ord(y)$ when the quotient is clear.
In particular, $\ord_{K/M}(0)=1$.

\begin{thm}\label{v:main}
Let $(K_i,M_i,\bx_i)$ be a sequence as above with $k,n,P,r$ fixed. Write $\mathcal O_i$ for the
multiplier order of $M_i$. Consider the conditions
\begin{align}
 \htk(\mathcal O_i)&\longrightarrow\infty,\label{v:height}\tag{M}\\
 \ord_{K_i/M_i}(\bm\cdot\bx_i)&\longrightarrow\infty
             \quad\text{for every fixed }0\ne\bm\in\ok^r.\label{v:tors}\tag{T}
\end{align}
\begin{enumerate}
\item The measures $\lambda_{K_i,M_i,\bx_i}$ converge weakly to $m_{P,r}$ if and only if
\eqref{v:height} and \eqref{v:tors} hold. For $r=0$ only \eqref{v:height} is required.
\item The same criterion holds at every fixed compact open finite level and on the adelic quotient of
$\SL_n\ltimes(\mathbb G_a^n)^r$ specified in Appendix~\ref{v:adelic}, for any choice of rational
representatives of the tuple at each index.
\item For $k=\Q$ and $P=\Z^n$ the criterion also holds on $X_{\Z^n,r}$ for the full packet
obtained by averaging over all idele classes of absolute module one with the transported tuple.
\end{enumerate}
\end{thm}

When $r=0$, Corollary~\ref{v:puretwo} extends the criterion to $n=2$.
Section~\ref{v:classpacket} deduces the criterion for full ideal-class
packets of maximal orders over $\Q$, including the quadratic case.
When $r>0$, it is essential to test all fixed nonzero rows in
\eqref{v:tors}. For instance, the entries of $(y_i,y_i)$ may both have
order tending to infinity, whereas the row $(1,-1)$ annihilates the
tuple for every $i$.

\smallskip\noindent\emph{Lifting a limit on the base.}
Theorem~\ref{v:lift} separates the contribution of the points from
that of the underlying lattices. It compares the marked packet with a
measure obtained by averaging over a finite orbit in each fiber.
For $p\in(k^n/P)^r$, let $\Omega_P(p)$ be the law of
\[
    (g\sigma P,gz),\qquad
    g\Gamma_P\sim m_{P,0},\qquad
    z\ \text{uniform on }\Gamma_P\cdot\sigma p .
\]
The orbit lies in $(k_\infty^n/\sigma P)^r$ and is finite since $p$ is
torsion. Replacing $g$ by another representative of $g\Gamma_P$ permutes
the possible values of $gz$. We identify $K_i/M_i$ with $k^n/P$ via
$\vartheta_i^{-1}$ and denote the space of continuous compactly supported
functions on $X$ by $C_c(X)$.

\begin{thm}\label{v:lift}
Suppose $\lambda_{K_i,M_i}\to m_{P,0}$.
\begin{enumerate}
\item We have $\lambda_{K_i,M_i,\bx_i}\to m_{P,r}$ if and only if \eqref{v:tors} holds.
\item For each $f\in C_c(X_{P,r})$ the comparison is uniform over all tuples,
\begin{equation}\label{v:compareorbit}
  \sup_{\bx\in(K_i/M_i)^r}
   \left|\lambda_{K_i,M_i,\bx}(f)
           -\Omega_P(\vartheta_i^{-1}\bx)(f)\right|\longrightarrow0 .
\end{equation}
\end{enumerate}
\end{thm}

The tuple in the packet is prescribed. Only the comparison measure
in \eqref{v:compareorbit} averages over its finite orbit.
For $\bx_i=(y_i,y_i)$ both measures are supported on the fiberwise
diagonal, regardless of the order of $y_i$.

\subsection{Background}\label{v:background}
For $k=\Q$, embed a fractional ideal of $K$ in $\R^n$ and rescale it to
covolume one. Its orbit under the positive diagonal subgroup of $\SL_n(\R)$
is compact by Dirichlet's unit theorem. Varying the ideal class and the
real signs gives a packet of periodic orbits. In degree two these project
to closed geodesics on the modular surface. Duke
\cite[Theorem 1(ii)]{Duke88} proved their equidistribution for fundamental discriminants.
Einsiedler, Lindenstrauss, Michel and Venkatesh gave a dynamical proof
\cite{Duke} and proved the cubic analogue \cite{ELMV}.

For a prime $p\ge5$, Lemke Oliver, Thorner and Zaman
\cite[Theorem 2.3]{LOTZ} considered orders in totally real fields of
degree $p$. They proved that outside an exceptional family of fields
the ideal-class packets equidistribute as the order discriminant grows.
For each $\epsilon>0$ one may choose the family to have
$O_{p,\epsilon}(X^\epsilon)$ fields of discriminant at most $X$.

In higher rank, arithmetic separation gives lower bounds for entropy
\cite{ELMVsep}. Khayutin \cite[Theorem 1.1]{Kha} obtained such bounds
for probability limits of maximal-order packets with doubly transitive
Galois action. Wieser and Yang \cite[Theorem 1.3]{WY} proved entropy
bounds for certain quartic packets with a quadratic subfield. After applying the rigidity theorem of Einsiedler, Katok
and Lindenstrauss \cite{EKL}, one still has to exclude proper homogeneous
components.

In prime relative degree, growth of the discriminant of the order
is equivalent to \eqref{v:height} (Corollary~\ref{v:prime}).
In composite degree a fixed intermediate field can
persist as the discriminant grows. For example, the maximal orders of
$\Q(\sqrt 2,\sqrt p)$, with $p$ an odd prime, always contain $\sqrt 2$.
Conversely, let $\OO_K$ denote the ring of integers of a fixed field $K$.
The orders $\Z+f\OO_K$ satisfy
\eqref{v:height} as $f\to\infty$. Proposition~\ref{v5:examples} proves both
assertions and describes \eqref{v:height} for maximal-order ideals in terms of
the subfields of $K_i$.

Over a general ground field the determinant also matters. Let
$C_J=J^\times\backslash\A_J^\times$ be the idele class group of a
number field $J$. Write $C_J^1$ for the kernel of the absolute module
$[s]\mapsto\prod_v|s_v|_v$, using absolute values normalized by the
product formula. The determinant is fixed on $[T]$, whereas averaging
over $C_K^1$ makes it vary in $C_k^1$.
Corollary~\ref{v:full} identifies the extra condition for equidistribution on
the full adelic space.

\Needspace{8\baselineskip}
\smallskip\noindent\emph{Packets with prescribed points.}
In our recent paper \cite[Theorem~1.1]{DWY} we proved equidistribution
of toral packets with prescribed torsion points on Hilbert--Kuga--Sato
varieties. The packets arise from CM quadratic extensions of $k$.
We assumed that the order discriminant tends to infinity and that,
for each fixed $0\ne\bm\in\ok^r$, the norm of the annihilator of
$\bm\cdot\bx_i$ tends to infinity. The latter condition is equivalent
to \eqref{v:tors} by Lemma~\ref{v5:rows}~\textup{(i)}.

In the CM case the norm-one torus is compact at infinity.
In \cite{DWY} we required two fixed finite places of $k$ above distinct
rational primes to split in every extension. At both places the
valuations of the conductor of the order and of the annihilator of
the tuple had to remain bounded.

Here the norm-one torus is split at every real place.
For totally real extensions of degree $n\ge3$, Theorem~\ref{v:main}
requires only \eqref{v:height} and \eqref{v:tors}, with no local
hypotheses at finite places. The orders of the points and the number
of primes supporting them may grow arbitrarily fast relative to the
order discriminant. Even when \eqref{v:tors} fails, Theorem~\ref{v:lift}
gives the uniform comparison \eqref{v:compareorbit} provided that the
underlying lattices equidistribute.

\subsection{Outline of the proof}\label{v:strategy}
We first prove Theorem~\ref{v:lift} assuming equidistribution on the
base, then deduce this assumption from \eqref{v:height}. Both steps
use Proposition~\ref{pos}, applied to the dual lattice for the points
and to the original lattice for the base.

\smallskip\noindent\emph{The vector count.}
Section~\ref{v:first} constructs the packet, proves the necessity of
\eqref{v:height} and \eqref{v:tors}, and states the weighted vector count. In \cite[Part~3]{DWY} we used a positive
sieve over ideals to treat points of large order. Here we group vectors
by relative norm. Section~\ref{v:sieve} gives the sieve inequality and
compares the Euler product with the zeta residue. To make the comparison
uniform, we count degree-one primes by interpolation determinants
and deduce a zero-free disc about $1$. The local Fourier estimates of
Section~\ref{v:local} give the divisibility bounds by Poisson
summation in Section~\ref{v:normsum}.

\smallskip\noindent\emph{The fibers.}
Suppose the underlying lattices equidistribute. A point close to zero
pairs almost trivially with every short dual vector. Section~\ref{v:zero}
uses these pairings as additive weights to bound the probability of
approaching zero (Proposition~\ref{v:approach}~\textup{(i)}). Applied
to a row whose value has order tending to infinity, this excludes mass
on its kernel in every weak limit (Corollary~\ref{v:rowlimit}).
Appendix~\ref{v:singleappendix} gives a uniform bound even for nonzero
points of bounded order.

In Section~\ref{v:markings} an entropy argument gives invariance of
every weak limit under the real root groups. If \eqref{v:tors} holds, the
kernel of each nonzero row has measure zero. Invariance under
integral shears then forces Haar measure in the fibers, proving
Theorem~\ref{v:lift}~\textup{(i)}.
For arbitrary tuples we pass to a subsequence and separate the rows
whose values have bounded order. Their joint projection determines
the finite part of the limiting law, while the remaining rows have
Haar projections. In Section~\ref{v:liftproof} we use this decomposition
to prove the uniform comparison in Theorem~\ref{v:lift}~\textup{(ii)}.

\smallskip\noindent\emph{The base.}
It remains to deduce equidistribution on the base from \eqref{v:height}.
In Section~\ref{v:center} we average over the real center to obtain a
measure on the space of absolute lattices invariant under the full
diagonal group. The vector count gives tightness and positive entropy.
By \cite[Theorem 1.3]{EKL} and Proposition~\ref{v:proper}, it suffices
to show that the limiting measure gives zero mass to certain diagonal
fixed sets.

In Section~\ref{v:tubes} short multipliers determine an intermediate
field $F$. The real embeddings of $K$ that agree on $F$ form blocks
of size $m=[K:F]$. A count of pairs consisting of a vector and a dual
vector bounds the mass of neighborhoods in which several matrix entries
are simultaneously small (Proposition~\ref{tubes}).

For $m\ge3$, Sections~\ref{v:plaque}--\ref{v:active} pass from cuts
to individual roots by conditioning on transverse cells. Composing
root displacements gives transitivity. A third embedding in the block
then allows us to propagate activity. By
Proposition~\ref{v:separation}~\textup{(ii)}, every set of uniformly
positive mass in a compact region contains two points whose displacement
is close to a nontrivial root translation. Section~\ref{blow} deduces
exact preservation of the blocks and excludes mass on the fixed sets.

For $m=2$, Section~\ref{two} counts pairs of lattices and estimates
entropy along one expanding coordinate. This completes the proof of
Theorem~\ref{v:main}~\textup{(i)} and gives the unmarked result in
degree two. Appendix~\ref{v:adelic} proves parts \textup{(ii)} and
\textup{(iii)}.

\part{A positive sieve for relative norm sums}

\section{Norm-one packets and the count of lattice vectors}\label{v:first}
A multiplier of bounded height outside $k$ can force a common symmetry
of the lattices. A relation of bounded height can confine the marked
points to the kernel of a fixed nonzero row. We construct the packet
and describe these two obstructions before stating the vector count.
The necessity argument for the unmarked packet also applies when $n=2$.

\subsection{Transport by the norm-one torus}\label{v:conventions}
We now construct the packet described in Section~\ref{v:results}.
For $y\in K/M$ choose a lift in $K$, still denoted by $y$. At the finite places put
\[
 M(t)=K\cap t_f\wh M,\qquad
 \widetilde y_t\in K,\qquad \widetilde y_t\equiv t_f y\bmod t_f\wh M .
\]
Let $e_1,\ldots,e_n$ be the standard basis of $k^n$. For each $\tau$
put $B_\tau=(\sigma_j(\vartheta(e_h)))_{j\mid\tau,\,1\le h\le n}$,
using the chosen ordering of the embeddings. Choose
$c_j\in\R^\times$ and form the diagonal matrix $d_t$ by
\begin{equation}\label{v:normal}
 \prod_{j\mid\tau}c_j=(\det B_\tau)^{-1}\quad\text{for each }\tau,
 \qquad d_t=\diag(c_j/t_{\infty,j})_j .
\end{equation}
The lattice and the image of $y$ are
\[
 \Lambda_t=d_t\sigma M(t),\qquad y_t=d_t\sigma\widetilde y_t\bmod\Lambda_t .
\]
Applying this formula to every entry of $\bx$ gives $\bx_t$.
Let $A_k$ denote the positive diagonal subgroup of $G_k$.

\begin{prop}\label{v5:normal}
Fix $\vartheta$ as in Section~\ref{v:results}.
\begin{enumerate}
\item The map $y\mapsto y_t$ is a well-defined $\ok$-linear map on $K/M$, and the transported
lattice and points depend only on the class of $t$ in $[T]$.
\item There is an isomorphism $\vartheta_t:P\to M(t)$ with the same top exterior power as
$\vartheta$. In particular $\Lambda_t$ belongs to $X_{P,0}$.
\item The law $\lambda_{K,M,\bx}$ is independent of the choice of scales in \eqref{v:normal} and is
$A_k$-invariant.
\end{enumerate}
\end{prop}
\begin{proof}
\textup{(i)} Additive approximation gives $\widetilde y_t$ uniquely modulo $M(t)$.
Changing the representative of $y$ adds an element of $t_f\wh M$ to the finite congruence.
The congruence is $\ok$-linear, as is the real scaling.
For $a\in T(k)$ we have $M(at)=aM(t)$ and may take $\widetilde y_{at}=a\widetilde y_t$.
Since $d_{at}\sigma(a z)=d_t\sigma z$ for $z\in K$, the lattice and points depend only on $[t]$.

\proofpart{ii}
Since $N_{K/k}t_f=1$, the top exterior powers of $M(t)$ and $M$ agree locally everywhere as
submodules of $\bigwedge_k^n K$. By Steinitz classification there is an isomorphism
$\vartheta_t:P\to M(t)$. Its determinant differs from that of $\vartheta$ by a unit of $\ok$,
which we remove by rescaling the first free coordinate of $P$. By \eqref{v:normal} and $N_{K/k}t_\infty=1$,
the real linear map determined by $\sigma(w)\mapsto d_t\sigma(\vartheta_t(w))$
for $w\in k^n$ has determinant one on every block and sends $\sigma P$ to $\Lambda_t$.

\proofpart{iii}
For a second choice $c'_j$, the ratios $c_j/c'_j$ have product one above each $\tau$.
Multiplying $t_\infty$ by these ratios realizes the change of scale and preserves Haar probability
on $[T]$. Taking $c'_j/c_j$ to be the entries of any element of $A_k$ proves invariance.
\end{proof}

\subsection{Two obstructions to equidistribution}\label{v:necessary}

Write $\N$ for the absolute ideal norm, defined on nonzero integral
ideals by the index in the ring of integers and extended multiplicatively
to fractional ideals. In particular $\N\ba=|\ok/\ba|$ for $0\ne\ba\subseteq\ok$.

For $r\ge1$ let $L(\bx)$ denote the least height of a nonzero
$\ok$-linear relation among the points. More precisely, for
$\bm=(m_1,\ldots,m_r)$ set
\[
 L(\bx)=\min_{\substack{0\ne\bm\in\ok^r\\ \bm\cdot\bx=0}}
                   \max_{j,\tau}|\tau(m_j)| .
\]
For a single point $y$ we write $L(y)$ for $L((y))$.

\begin{lem}\label{v5:rows}
Let $r\ge1$.
\begin{enumerate}
\item If $y\in K/M$ and $\ba=\operatorname{Ann}_{\ok}(y)$ is its annihilator, then
$\ord(y)\le\N\ba\le\ord(y)^{d_0}$.
\item The minimum defining $L(\bx)$ exists. For a sequence of tuples,
$L(\bx_i)\to\infty$ if and only if \eqref{v:tors} holds.
\end{enumerate}
\end{lem}
\begin{proof}
\textup{(i)} The inclusions $\Z y\subseteq\ok y\simeq\ok/\ba$ and $\ord(y)\ok\subseteq\ba$
give the lower and upper bounds, respectively.

\proofpart{ii}
The tuple is killed by the product of the additive orders of its coordinates. The admissible rows
are therefore nonempty and only finitely many have height below any fixed bound.
If $\ord(\bm\cdot\bx_i)$ is bounded on a subsequence for a fixed $\bm\ne0$, multiplying $\bm$ by
this order gives relations of bounded height. Conversely, if $L(\bx_i)$ stays bounded on a
subsequence, one nonzero relation recurs infinitely often, contradicting \eqref{v:tors}.
\end{proof}

\begin{prop}\label{v5:necessary}
In the setting of Theorem~\ref{v:main} the following obstructions hold.
\begin{enumerate}
\item Failure of \eqref{v:height} puts the base packets of a subsequence in a single closed
Haar-null fixed set of a nonscalar element of $A_k$.
\item Failure of \eqref{v:tors} puts a subsequence of marked packets in the kernel of a fixed
nonzero row. This kernel is closed and $m_{P,r}$-null.
\end{enumerate}
\end{prop}
\begin{proof}
\textup{(i)} Suppose \eqref{v:height} fails. Along a subsequence there are $\alpha_i\in\mathcal O_i\setminus k$ of
bounded height. Their degrees are bounded by $\nabs$, so their monic minimal polynomials have bounded
integral coefficients. Passing to a further subsequence fixes the ordered tuple $(\sigma_j\alpha_i)_j$.
The image of $k$ in the embedding coordinates is fixed, so this identifies all the fields $k(\alpha_i)$
with a single extension $E/k$, with their ordered embedding data. It identifies the suborders
$\ok[\alpha_i]$ as well.

The kernel of the norm on the totally positive units of $\ok[\alpha_i]$ has positive rank by Dirichlet's unit
theorem, since $[E:\Q]>[k:\Q]$. Choose a nonidentity unit in the kernel. Its norm from each $K_i$ is one,
and it acts by a fixed $a\in A_k$ on every $\Lambda_t$ in that subsequence. The unit lies outside $k$
since a totally positive scalar of relative norm one is one. Thus $a$ is nonscalar on at least one real
block. The fixed set of $a$ on $X_{P,0}$ is closed and Haar-null. In local lifts the equation
$g^{-1}ag\in\Gamma_P$ gives a countable union of cosets of a proper centralizer of positive codimension.
The closed-set inequality now excludes convergence to Haar.

\proofpart{ii}
By Lemma~\ref{v5:rows} \textup{(ii)}, a fixed nonzero row vanishes along a subsequence.
It vanishes throughout each of those packets by Proposition~\ref{v5:normal} \textup{(i)}.
On each fiber a nonzero row gives a
surjective torus homomorphism since any nonzero coefficient acts by an isogeny. Its kernel has measure
zero, and the kernels form a closed subset of $X_{P,r}$ in local frames.
\end{proof}

\subsection{The size of the multiplier order}
Write $R=\OO_K$ for the ring of integers of $K$.
Let $D=|\disc K|$ be the absolute field discriminant and
$\Delta=|\disc\mathcal O|$ the absolute discriminant of the multiplier
order. Along a sequence we write $\Delta_i=|\disc\mathcal O_i|$.
The vector count involves the index of a module in the ideal it
generates. We compare this index with $\Delta$ both for $M$ and for
its trace dual. Put $H=\sqrt D$ and $H_k=\sqrt{|\disc k|}$.
For any full module $J$ let $J^\vee$ be its dual for the absolute
trace pairing. Thus
\[
 r_0=[R:\mathcal O],\qquad \Delta=D r_0^2,\qquad
 J^\vee=\{z\in K:\Tr_{K/\Q}(zJ)\subset\Z\}.
\]
For $J=M$ or $M^\vee$ put $q=q_J=[RJ:J]$.

\begin{prop}\label{v5:indices}
For each such $J$ the following assertions hold.
\begin{enumerate}
\item The multiplier order of $J$ is $\mathcal O$, with $qR\subseteq\mathcal O$ and $r_0 RJ\subseteq J$.
\item We have $q\mid r_0\mid q^{n-1}$ and hence
\begin{equation}\label{v:sizes}
             q\le r_0\le q^{n-1},\qquad
             \Delta^{1/(2(n-1))}\le qH\le\Delta^{1/2}.
\end{equation}
\item The height satisfies
\begin{equation}\label{v:hmin}
     \htk(\mathcal O)^{2(\nabs-d_0)}\ll_{\nabs}\Delta .
\end{equation}
If $n$ is prime then $\Delta\le|\disc k|^n(2\htk(\mathcal O))^{d_0n(n-1)}$.
\end{enumerate}
\end{prop}
\begin{proof}
\textup{(i)} Multiplication is self-adjoint for the trace pairing. Passing to the bidual shows
that $M$ and $M^\vee$ have the same multipliers. Since $q$ kills $RJ/J$, every element of $qR$
preserves $J$. Since $r_0$ kills $R/\mathcal O$, the inclusion $r_0RJ\subseteq J$ follows.

\proofpart{ii}
At a finite place $v$ of $k$, the algebra $K\otimes_k k_v$ is a product
of local fields with maximal order $R_v=R\otimes_{\ok}\ok_v$. Its
fractional ideal $R_vJ_v$ is principal, so we may scale $J_v$ to a
lattice $L\subset R'=R_v$ with $R'L=R'$. The multiplier order of $L$
is $\mathcal O_v$, since the finitely many conditions for multiplication to
preserve a basis commute with localization and completion. Let $e,b$
be the lengths of $R'/L,R'/\mathcal O_v$ over $\ok_v$, and fix a
uniformizer $\varpi$.
Since $\varpi^e R'\subset L\subset R'$, multiplication by $\varpi^e R'$ takes $L$ into $L$.
Thus $\ok_v+\varpi^e R'\subset\mathcal O_v$. The quotient $R'/\ok_v$ is free of rank $n-1$
because $1$ is primitive, so $b\le(n-1)e$.

For the reverse inequality choose an $\ok_v$-basis $l_1,\ldots,l_n$ of $L$.
We work with the polynomial $x=\sum_i X_i l_i$ so that no assumption on the size
of the residue field is needed. If $(a_j)$ is an $\ok_v$-basis of $\mathcal O_v$,
then, in a basis of $R'$,
\[
       \det(xa_1,\ldots,xa_n)=u\varpi^b N_{K/k}(x),
       \qquad u\in\ok_v^\times.
\]
All columns lie in $L[X_1,\ldots,X_n]$, so $\varpi^e$ divides every coefficient
of this determinant. Modulo $\varpi$ the norm polynomial is a product of powers
of residue norms. Each factor is a nonzero polynomial since $R'L=R'$ gives a
nonzero projection to every residue field. Their product is therefore a nonzero
polynomial, even over a field on whose elements it vanishes identically.
Comparing coefficients gives $e\le b$.

Multiplying the local divisibilities gives $q\mid r_0\mid q^{n-1}$.
Now use $\Delta=D r_0^2$ and $H=\sqrt D$ to obtain \eqref{v:sizes}.

\proofpart{iii}
The first $d_0+1$ independent short elements of $\mathcal O$ include one outside $k$.
Consequently the last $\nabs-d_0$ successive minima in the sup norm are at least
$\htk(\mathcal O)$. All minima are at least one by the absolute norm. Minkowski's second
theorem now gives \eqref{v:hmin}. In prime degree a minimizing element generates $K/k$.
Each difference of conjugates above a fixed embedding of $k$ has modulus at most
$2\htk(\mathcal O)$. The power basis generates a suborder of $\mathcal O$, so its discriminant
gives the stated upper bound for $\Delta$.
\end{proof}

\subsection{The role of the order in composite degree}
For prime $n$ the two inequalities of Proposition~\ref{v5:indices} \textup{(iii)}
relate \eqref{v:height} directly to growth of $\Delta$. The next examples explain
why in general one must keep track of the order inside the field.

\begin{prop}\label{v5:examples}
The multiplier criterion has the following specializations.
\begin{enumerate}
\item For fractional ideals of maximal orders, \eqref{v:height} fails precisely when a fixed
extension $E/k$ of degree greater than one admits a $k$-embedding into infinitely many $K_i$.
\item For $k=\Q$ and $K_p=\Q(\sqrt2,\sqrt p)$, with $p$ running through the odd primes, the maximal
orders have unbounded discriminant and fail \eqref{v:height}.
\item For fixed $K/\Q$ of degree $n$ the modules $M_f=\Z+f\OO_K$ satisfy \eqref{v:height} as
the positive integer $f$ tends to infinity.
\end{enumerate}
\end{prop}
\begin{proof}
\textup{(i)} The multiplier order of a maximal-order ideal is the full ring of integers.
An integral generator of $E/k$ thus gives uniformly bounded multipliers outside $k$.
Conversely the bounded-degree argument in Proposition~\ref{v5:necessary} \textup{(i)}
produces the fixed field $E=k(\alpha_i)$ after extraction.

\proofpart{ii}
Each field contains $\sqrt2$, and the prime $p$ ramifies in its quadratic subfield $\Q(\sqrt p)$.
In particular $p$ divides the discriminant of $K_p$.

\proofpart{iii}
The order $M_f$ contains one and is therefore its own multiplier order.
The vector $\sigma(1)$ is primitive in $\sigma\OO_K$. Extend it to an integral basis to see that
projection modulo $\R\sigma(1)$ gives a lattice. The image of $\sigma M_f$ is $f$ times that lattice,
so any multiplier outside $\Q$ has height $\gg_K f$.
\end{proof}

\subsection{A weighted count of lattice vectors}
The main estimate of Part~1 applies to any full $\ok$-module $J\subset K$.
For $J=M$ it bounds the mass of short vectors. For $J=M^\vee$ the extra
weight will test the positions of the marks. We shall also need a moment bound
at the exceptional primes in order to count pairs of vectors in Section~\ref{v:tubes}.

\smallskip\noindent\emph{The lattice.}
We use $N_{K/k}$ both for the relative norm of ideals and for the norm
of elements. The latter retains its signs at infinity. Write $\kappa=\Res_{s=1}\zeta_K(s)$,
where $\zeta_K$ is the Dedekind zeta function of $K$. Set
\[
 I=RJ,\qquad \bb=N_{K/k}I,\qquad q=[I:J],\qquad Q=qH.
\]
Choose $l_j\in\R^\times$ with $\prod_j|l_j|=(Q\N I)^{-1}$, so that
$\diag(l_j)\sigma J$ has covolume one. We impose no bound on the ratios of the scales.

\smallskip\noindent\emph{The exceptional places.}
Let $S$ be a finite set of places of $k$ containing all finite places where
$J_v\ne I_v$ or $K/k$ ramifies. We require $\prod_{v\in S}(\N v)\le Q^{A_0}$
for a fixed $A_0$. Here and below $S$ consists only of finite places, and
different places above the same rational prime are counted separately.
For a finite place $v$ put $P_v=\N v$. Choose $\beta_v$ with
$I_v=\beta_v R_v$ and set $L_v=\beta_v^{-1}J_v$. Let $\disc_{\ok}R$
be the relative discriminant ideal of $R$ and let $v(\cdot)$ denote
the valuation normalized to be one on a uniformizer. Put
\[
 [R_v:L_v]=P_v^{e_v},\quad d_v=v(\disc_{\ok}R),\quad
 \rho_v=\prod_{\p\mid v}(1-P_v^{-f_{\p/v}}),\quad
 Z_S=\prod_{v\in S}\rho_v^{-1}.
\]
Here $\p$ runs over the primes of $K$ above $v$, and $f_{\p/v}$ is the residue degree. To record the part of the relative
norm supported on $S$, put
\[
 \sA(z)=\prod_{v\in S} v^{\,v(N_{K/k}(z_v/\beta_v))}\qquad(z\in\wh J)
\]
whenever the indicated local norms are nonzero. The symbol $v$ denotes a prime
ideal in the product and its normalized valuation in the exponent.

\smallskip\noindent\emph{The weight.}
Let $\T=\R/\Z$ and let $\alpha:\wh J\to\T^{m_0}$ be a continuous additive map trivial outside $S$, where
$m_0\ge1$ is fixed. There is no bound on the conductor at places of $S$. For a trigonometric polynomial
$g$ on $\T^{m_0}$ let $\widehat g(\lambda)$ be its Fourier coefficients and set
$\|g\|_{\rm A}=\sum_{\lambda\in\Z^{m_0}}|\widehat g(\lambda)|$.
For a compactly supported test $\phi$ on $\R^{\nabs}$ define
\[
 \mathcal I(\phi,g)=\int_{[T]}\sum_{\substack{w\in K^\times\\ t_fw\in\wh J}}
 \phi\big((l_jt_{\infty,j}\sigma_j w)_j\big)\,g(\alpha(t_fw))\,dt,\qquad
 \bar g_\alpha=\av_{z\in\wh J}g(\alpha(z))
\]
where $dt$ is Haar probability on $[T]$ and $\av_{z\in\wh J}$ denotes
expectation for additive Haar probability on $\wh J$. In the estimates below,
$Q^{o(1)}$ in an upper bound means $O_\epsilon(Q^\epsilon)$ for every
$\epsilon>0$. The constant may depend on $k,n$, the fixed tests and the fixed
exponent $A_0$, but is uniform in the admissible $S$, the real scales and
the conductors of the additive characters.

\Needspace{17\baselineskip}
\begin{prop}\label{pos}
Put $\nu=1/(7n)$ and $\xi=d_0/7$, and let $\phi_u$ denote the indicator of the ball of radius
$u$ about zero.
\begin{enumerate}
\item For fixed nonnegative $\phi\in C_c(\R^{\nabs})$ and fixed nonnegative trigonometric
polynomial $g$, as $Q\to\infty$,
\begin{equation}\label{eq:positive}
       \mathcal I(\phi,g)\le C_{k,n}\bar g_\alpha\int_{\R^{\nabs}}\phi(v)\,dv+o(1).
\end{equation}
The error is uniform in the real scales, $S$ and $\alpha$ for fixed $A_0$.
\item For $0<u\le B$ and any nonnegative trigonometric polynomial $g$ we have
\begin{equation}\label{v:ballphase}
 \mathcal I(\phi_u,g)
 \ll_{k,n,B,A_0} u^{\nabs}\bar g_\alpha+Q^{-\nu}\|g\|_{\rm A}
\end{equation}
even when $g$ varies with the data.
\item For $0<u\le1$ one has $\mathcal I(\phi_u,1)\ll_{k,n}u^\xi$. For this estimate
$S$ can be taken to consist of the required places alone.
\item For fixed $B$ the expected sum of $(\N\sA(t_fw))^{1/n}$ over the nonzero vectors
in $\mathcal I(\phi_B,1)$ is at most $Q^{o(1)}$.
\end{enumerate}
\end{prop}

Sections~\ref{v:sieve}--\ref{v:normsum} give the proof of Proposition~\ref{pos}.
We may assume $S$ nonempty throughout the proof. Adding a fixed place and
enlarging $A_0$ if necessary leaves the weight unchanged and can only increase
the moment in part \textup{(iv)}.

\section{An ideal sieve and the residue of the zeta function}\label{v:sieve}
We use an upper-bound sieve for ideals of $k$ with a periodic local
weight. The sieve separates the estimates for the weight on multiples
of a given ideal from an Euler product associated with the relative
norm. We bound this product here. Section~\ref{v:normsum} supplies the
estimates for multiples by Poisson summation.

\subsection{An upper bound with local weights}
Shiu's theorem \cite{Shiu} bounds sums of nonnegative multiplicative
functions in short intervals. We need a version for ideals with a
periodic local weight. Throughout this section $a,b,d,l,m$ are
integral ideals of $\ok$ and $p$ is a prime ideal. In inequalities and scalar
expressions we abbreviate $\N p$ to $p$, and similarly for other ideals.
Divisibility and arithmetic functions refer to the ideals themselves.
Write $(a,b)$ and $[a,b]$ for the greatest common divisor and the
least common multiple. Order the primes by norm, breaking ties once and for all.

\begin{lem}\label{sieve}
Let $Q>1$ and write $\delta_S=\prod_{p\in S}(1-1/p)$. Suppose $W$ is a nonnegative weight on ideals, supported on
$b\le Q^2$ prime to $S$. Suppose for each $d$ prime to $S$ that
\[
 \sum_{d\mid b}W(b)=X/d+O(B_0 Q^{1-\gamma}),
 \qquad X\ge0,\quad 0<\gamma<1.
\]
For any multiplicative $0\le f\le d_n$, with $d_n$ the $n$-fold ideal divisor function, we have
\[
 \sum_b W(b)f(b)\ll_{k,n,\gamma}
 \frac{X}{\delta_S\log Q}\exp\left(\sum_{p\le Q}\frac{f(p)}p\right)
       +B_0 Q^{1-5\gamma/6}.
\]
The error constant in the assumption is understood to be included in $B_0$.
\end{lem}

\begin{proof}
We first sieve the part of an ideal left after removing its small prime
powers. We then sum over the removed factors, separating the cases in which
the remaining part still begins with a small prime.

\proofstep{The sifted weight}
We use the elementary bounds $\#\{a:\N a\le x\}\ll_k x$ and $\sum_{\N a\le x}1/\N a\gg_k\log x$ for
$x\ge2$, by the usual ideal counting theorem for the fixed field $k$. The bound
$\sum_{p\le x}(\log p)/p\ll_k\log(2x)$ also follows by comparison with rational primes.

Take $Y=Q^\eta$ with $\eta=\gamma/40$ and $2\le z\le Y$. For any $d\le Y$ prime to $S$, the sum of
$W(dm)$ over $m$ with no prime $\le z$ dividing $m$ is
\begin{equation}\label{eq:sieve}
 \ll\frac{X}{d\delta_S\log z}+O(B_0 Y^4 Q^{1-\gamma}).
\end{equation}
Use the majorant $(\sum_{a\mid m}\lambda_a)^2$, with $\lambda_1=1$ and real
coefficients supported on squarefree $a\le z$ prime to $S$. On this set of
indices let $\mu_{\rm M}$ and $\varphi$ denote the ideal M\"obius and
Euler functions. Put $G=\sum_a 1/\varphi(a)$ and define the coefficients by
\[
 \sum_{a:\,l\mid a}\lambda_a/a
      =\mu_{\rm M}(l)/(\varphi(l)G).
\]
M\"obius inversion gives $\lambda_1=1$ and $|\lambda_a|\le a$.
For a pair $a,b$ in the square, the divisibility condition on $dm$ is
$d[a,b]\mid dm$. Its main term contributes to the quadratic form
\[
 \sum_{a,b}\frac{\lambda_a\lambda_b}{[a,b]}
 =\sum_l\varphi(l)\left(\sum_{l\mid a}\frac{\lambda_a}{a}\right)^2
 =\frac1G ,
\]
where we used $(a,b)=\sum_{l\mid a,b}\varphi(l)$. The total error is at most
$B_0 Q^{1-\gamma}(\sum_{a\le z}a)^2\ll_k B_0 Q^{1-\gamma}Y^4$.
Restoring all primes enlarges $G$ by at most $\delta_S^{-1}$, by separating the factor supported
on $S$. The restored sum dominates $\sum_{m\le z}1/m$ because the sum of $1/m$ over all $m$ with
radical $a$ equals $1/\varphi(a)$. Thus $G\gg_k\delta_S\log z$, proving \eqref{eq:sieve}.

\proofstep{The factorization}
Write $b=dm$, taking $d$ to be the longest initial product of complete prime
powers of $b$ in our ordering with $d\le Y$. Then $(d,m)=1$ and
$f(b)=f(d)f(m)$. We use $d_n(b)\le Q^{o(1)}$ for $b\le Q^2$, by grouping
the prime ideals above each rational prime in the usual divisor bound.

If $m=1$ or its least prime exceeds $Y^{1/4}$, then $m$ has a bounded number
of prime factors with multiplicity, since $m\le Q^2$. Apply \eqref{eq:sieve}
with $z=Y^{1/4}$ and use $f(m)\ll_{n,\gamma}1$. The main term has the required
size because
\[
 \sum_{d\le Y}\frac{f(d)}d
 \le \prod_{p\le Y}\left(1+\frac{f(p)}p+\sum_{a\ge2}\frac{d_n(p^a)}{p^a}\right)
 \ll_{k,n}\exp\left(\sum_{p\le Q}\frac{f(p)}p\right).
\]

\proofstep{A small prime left in $m$}
Let $p$ be the least prime of $m$ and suppose $p\le Y^{1/4}$.
If $d\le\sqrt Y$, the full power of $p$ in $m$ exceeds $\sqrt Y$ by
maximality of $d$. Hence some $p^a\mid b$ lies in $(Y^{1/4},Y^{1/2}]$,
with $a\ge2$. The sum of the reciprocals of these powers is
$O(Y^{-1/8}\log Y)$ by dyadic subdivision. Apply the hypothesis on the sums of $W$ to each such divisor with
$f(b)\le Q^{o(1)}$. The main contribution of these divisors is $\ll X/\log Q$.

It remains to take $d>\sqrt Y$, $p\le Y^{1/4}$. Choose $j$ by
$Q^{1/(j+1)}<p\le Q^{1/j}$. Then $f(m)\le n^{2(j+1)}$ and also $f(m)\le Q^{o(1)}$. All primes of $d$ are
$\le Q^{1/j}$. Fix $L$ so large that $L\eta/2>2\log n+2$. For $j\le(\log Q)/(4L)$ apply \eqref{eq:sieve}
with $z=\min(Y^{1/4},Q^{1/(j+1)})$. Here $m$ has no prime of norm at most $z$, even when
several primes have the same norm as $p$. The main term costs an extra factor $O_\eta(j+1)$. For
$\theta=Lj/\log Q\le1/4$, writing $P^+(d)$ for the largest prime norm dividing $d$, we~have
\[
 \sum_{\substack{d>\sqrt Y\\P^+(d)\le Q^{1/j}}}\frac{f(d)}d
 \ll_{k,n,L} e^{-\eta L j/2}\exp\left(\sum_{p\le Q}\frac{f(p)}p\right).
\]
Indeed insert $(d/\sqrt Y)^\theta$, sum the Euler product, and use $p^\theta-1\le e^L\theta\log p$ in the
prime terms. Terms of degree at least two contribute a bounded factor
since $2(1-\theta)\ge3/2$. The bound $\sum_{p\le u}(\log p)/p\ll\log(2u)$ suffices. The sum in $j$ now converges after
including $n^{2(j+1)}$. For larger $j$ all primes of $d$ are $\le e^{4L}$. Sum these $d$ together without
a sieve, using $\theta=1/4$ and $f(m)\le Q^{o(1)}$ for a main cost $\ll_{k,n,L}X Y^{-1/8}Q^{o(1)}$.

\proofstep{The accumulated error}
For the main terms we used the exponential bound $n^{2(j+1)}$ on $f(m)$.
For the errors we may always use the smaller of this bound and
$\max_{b\le Q^2}d_n(b)=Q^{o(1)}$. There are $O_k(Y)$ choices of $d$
and $O(\log Q)$ choices of $j$.
The prime-power case uses at most $O_k(\sqrt Y)$ divisors. The total error is therefore
$\ll B_0 Q^{1-\gamma+o(1)}Y^5$. Since $Y^5=Q^{\gamma/8}$, the exponent $1-7\gamma/8+o(1)$
is below $1-5\gamma/6$. Bounded $Q>1$ follows from the hypothesis for $d=1$ and boundedness
of the divisor function in this range.
\end{proof}

\subsection{Comparison of Euler products}\label{v:eulerpart}
Let $a_{K/k}(b)$ count the integral $R$-ideals of relative norm $b$. The
indicator $\one_{(b,S)=1}$ is one when $b$ is prime to every place in $S$
and zero otherwise. We apply Lemma~\ref{sieve} to
\[
                  f(b)=a_{K/k}(b)\one_{(b,S)=1}.
\]
The factor $Z_S^{-1}$ in the next estimate will cancel the cost of restricting
the local norm variables to~units.

\Needspace{12\baselineskip}
\begin{prop}\label{v5:euler}
For $Q=qH$ in Section~\ref{v:first}, the following estimates hold.
\begin{enumerate}
\item Every nontrivial zero $\rho$ of $\zeta_K$ satisfies
\begin{equation}\label{v:stark}
                    |1-\rho|\gg_{k,n}1/\log(2D).
\end{equation}
\item We have $0\le f\le d_n$ and
\begin{equation}\label{eq:euler}
 \exp\left(\sum_{p\le Q}\frac{f(p)}p\right)\ll_{k,n}\kappa(\log Q)/Z_S,
 \qquad\kappa^{-1}\ll_{k,n}\log Q .
\end{equation}
The first estimate in \eqref{eq:euler} holds for $Q$ sufficiently large in terms of $k,n,A_0$.
The implied constant is independent of $A_0$.
\end{enumerate}
\end{prop}
\begin{proof}
\textup{(i)} We give a direct proof for $K$, of absolute degree $d=\nabs$.
We use the interpolation determinant method of OpenAI \cite{OpenAIZero},
with horizontal derivatives as in Green \cite{GreenZero} and the Wronskian
argument of Barreto \cite{BarretoZero}. For the use of Frobenius classes
in this method see Kominers \cite{KominersZero}. We include the argument
because the uniformity in $K$ is important here. Taking a product over
ordered pairs of embeddings lets us count primes of degree one in $K$
even when $K/\Q$ is not Galois.

\proofstep{A prime sum over $\Q$}
In part \textup{(i)} let $\ell$ denote a rational prime. Write $r_K(\ell)$
for the number of primes of $K$ of norm $\ell$. For integers
$X\ge\max(D,100)$ we will prove
\begin{equation}\label{v:primeone}
 \sum_{\substack{\ell\le X\\\ell\nmid D}}r_K(\ell)\frac{\log\ell}{\ell}
 \ \ge\ \log X-\frac{d-1}{2}\log D-O_d(\log\log X).
\end{equation}
Take $B=(2X\sqrt D)^{1/d}$. There are $2X$ distinct $\alpha_t\in R$
with all conjugates of absolute value at most $B$. Indeed a translate
of $[0,B)^d$ contains at least $2X$ points of $\sigma R$, by averaging
over a fundamental domain of volume $\sqrt D$. Subtract one of these
points from all of them.

\proofstep{The determinants}
Let $L$ be the normal closure of $K$ over $\Q$. For each ordered pair
of distinct embeddings $\sigma_1,\sigma_2:K\to L$ set
$u_t=\sigma_1(\alpha_t)$ and $v_t=\sigma_2(\alpha_t)$. Put
\[
 Y=\lceil X/\log X\rceil,\qquad M=XY,\qquad
 U=\sum_{0\le i<X,\ 0\le j<Y} i=M(X-1)/2 .
\]
Use the $M$ monomials $z^i w^j$ in this rectangle as columns.
The rows are the functionals $P\mapsto(\partial_z^b P)(u_t,v_t)$
for $1\le t\le 2X$ and $0\le b<2Y$, with ordinary derivatives.

These columns are independent over $\C$. Otherwise a nonzero polynomial
$P$ in their span gives zero in every row. At most $Y-1$ of the
$P(z,v_t)$ vanish identically, since the $v_t$ are distinct and any
nonzero coefficient of $P$ in powers of $z$ has degree less than $Y$ in $w$.
All specializations lie in the span of the $Y$ coefficients in powers
of $w$. Choose a monic basis of their span with strictly increasing
degrees $d_1,\ldots,d_a$, where $1\le a\le Y$. The Wronskian has degree
$\sum d_i-\binom a2<aX$ and leading coefficient $\prod_{i<j}(d_j-d_i)$,
by taking the determinant of the monic falling factorials of orders
$0,\ldots,a-1$ at the $d_i$. Each nonzero $P(z,v_t)$ can be used as the
first basis vector, changing the Wronskian by a nonzero scalar.
Since this vector vanishes at $u_t$ to order at least $2Y$, the first
column of the Wronskian is divisible by $(z-u_t)^{2Y-a+1}$.
This gives multiplicity at least $a$ at more than $X$ distinct $u_t$,
a contradiction.

Fix one nonzero maximal minor for each pair and let $Z\in\OO_L\setminus\{0\}$
be their product. At every embedding of $L$ each entry of column $(i,j)$
is bounded by $X^{2Y} B^{i+Y}$. As $\log B\ll_d\log X$, the determinant
expansion gives, for every $\gamma:L\to\C$,
\[
 \log|\gamma Z|\le d(d-1)\big(U\log B+O_d(MY\log X+M\log M)\big)
       =d(d-1)U\log B+O_d(U).
\]

\proofstep{Counting the moved embeddings}
Fix $\ell\nmid D$ and a prime $\mathfrak P$ of $L$ over $\ell$.
Reduction modulo $\mathfrak P$ gives $d$ distinct maps
$R\to\overline{\F}_\ell$, since the embedding matrix of an integral
basis has determinant with square $D$. These are all the maps, as
$R/\ell R$ is a product of finite fields of total dimension $d$.
In particular inertia fixes all embeddings, hence fixes $L$, so
$\ell\OO_L$ is squarefree. The $\ell$-power map permutes the reductions
with $r_K(\ell)$ fixed points, one for each factor $\F_\ell$.
There are therefore exactly $d-r_K(\ell)$ ordered pairs of distinct
embeddings with
\[
          \sigma_1(x)^\ell\equiv\sigma_2(x)\pmod{\mathfrak P}
                   \qquad(x\in R).
\]
The pairs may depend on $\mathfrak P$.

In each corresponding minor replace column $(i,j)$ by the evaluations
of
\[
 z^{i-\ell e}(z^\ell-w)^e w^j,\qquad
 e=e_{ij}=\min\{\lfloor i/\ell\rfloor,Y-1-j\}.
\]
This change has determinant one, since all other terms have smaller
$z$-degree and remain in the rectangle. The factor $z^\ell-w$ vanishes
modulo $\mathfrak P$ at all the pairs $(u_t,v_t)$, and every positive
$z$-derivative of this factor has coefficients divisible by $\ell$.
The product rule thus puts every entry of the new column in
$\mathfrak P^{e_{ij}}$, even for $b\ge\ell$. With $E_\ell=\sum_{i,j}e_{ij}$
we obtain $Z\in\mathfrak P^{(d-r_K(\ell))E_\ell}$ for every $\mathfrak P$
above $\ell$. By squarefreeness this divisibility holds with $\ell\OO_L$
in place of $\mathfrak P$. Taking absolute norms, dividing the logarithms
by $[L:\Q]$ and using the archimedean bound gives
\[
 \sum_{\substack{\ell\le X\\\ell\nmid D}}
       (d-r_K(\ell)) E_\ell\log\ell
       \le d(d-1)U\log B+O_d(U).
\]

For $\ell>(\log X)^2$, omit the last $\lfloor X/\ell\rfloor$ indices
$j$. On the remaining columns $e_{ij}=\lfloor i/\ell\rfloor$, so
\[
 E_\ell\ge \left(1-\frac{1}{\log X}\right)\frac{U}{\ell}-M .
\]
Here $\lfloor X/\ell\rfloor/Y\le 1/\log X$.
After division by $U$ the errors are bounded by
\[
 \frac{dM}{U}\sum_{\ell\le X}\log\ell+
 \frac{d}{\log X}\sum_{\ell\le X}\frac{\log\ell}{\ell}\ll_d 1
\]
by Chebyshev's bound and Mertens' estimate
$\sum_{\ell\le x}(\log\ell)/\ell=\log x+O(1)$.
Restoring primes up to $(\log X)^2$ costs $O_d(\log\log X)$.
Since $d\log B=\log(2X)+\tfrac12\log D$, this gives
\[
 \sum_{\substack{\ell\le X\\\ell\nmid D}}
      (d-r_K(\ell))\frac{\log\ell}{\ell}
 \le (d-1)\log X+\frac{d-1}{2}\log D+O_d(\log\log X).
\]
Also $\sum_{\ell\mid D}(\log\ell)/\ell\ll\log\log X$, by splitting at
$\log X$ and using $\sum_{\ell\mid D}\log\ell\le\log D$.
Subtracting gives \eqref{v:primeone}.

\proofstep{The zero bound}
Take $X=(2D)^A$ with $A$ a sufficiently large integer depending only
on $d$, and set $h=1/\log X$. The right side of \eqref{v:primeone}
is at least $\tfrac12\log X$, uniformly in $D$. Positivity of the
Euler coefficients gives
\[
 -\frac{\zeta_K'}{\zeta_K}(1+h)
 \ge \sum_{\substack{\ell\le X\\\ell\nmid D}}
                  r_K(\ell)\frac{\log\ell}{\ell^{1+h}}
 \ge \frac{1}{2\ee h}.
\]
By the logarithmic derivative of the completed zeta function, for
$0<t<1/2$,
\[
 \sum_{\rho}\Re\frac1{1+t-\rho}
 =\frac1t+\frac{\zeta_K'}{\zeta_K}(1+t)+O_d(\log(2D)),
\]
where the sum runs over nontrivial zeros with multiplicity. Indeed
the Hadamard product paired about $1/2$ gives the zero sum.
The pole at $1$ accounts for $1/t$, and the discriminant, gamma
factors and the factor at zero contribute $O_d(\log(2D))$.
Increase $A$ if necessary so the error at $t=h$ is at most $1/(4\ee h)$.
All summands are nonnegative. For each $\rho$ we conclude that
\[
 \frac1{4\ee h}\le\frac1h-\Re\frac1{1+h-\rho}
       \le\frac{|1-\rho|}{h^2},
\]
since $|1+h-\rho|\ge h$. This proves \eqref{v:stark}.

\proofpart{ii}
The Euler factor at $p$ for ideals of $K$ is a product of at most $n$ factors
$(1-X^{f_{\p/p}})^{-1}$. Each factor is dominated coefficientwise by $(1-X)^{-1}$, so
$f\le d_n$.

We next compare the value of $\zeta_K$ just to the right of one with its
residue. In the completed logarithmic derivative, the sum
$\sum_\rho\Re(1+h-\rho)^{-1}$ is $O_{k,n}(\log(2D))$ at $h=1/\log(2D)$, since $\zeta_K'/\zeta_K\le0$. By
the distance bound it stays $O_{k,n}(\log(2D))$ for $0<h\le 3/\log(2D)$, by termwise comparison with that
value. Indeed $|1+h-\rho|\ge |1-\rho|\gg_{\nabs}1/\log(2D)$ and the two denominators in the comparison
have comparable modulus, while $1+h-\Re\rho$ grows by at most a factor of three. The same bound follows
for the logarithmic derivative of $h\zeta_K(1+h)$. Integrating gives
$\zeta_K(1+1/\log Q)\ll_{k,n}\kappa\log Q$, since
$Q\ge\sqrt D$. When $D$ is bounded, the estimate follows from the pole at one for the finitely
many possible fields. The lower bound $\zeta_K(1+1/\log Q)\ge1$ now gives the assertion about
$\kappa^{-1}$. For the other estimate, the contribution of the first powers of primes to
$\log\zeta_K(1+1/\log Q)$ bounds $\sum_{p\le Q}a_{K/k}(p)/p$ up to an error
$\ll n(\log Q)^{-1}\sum_{p\le Q}(\log p)/p\ll_{k,n}1$.
Finally $\log Z_S=\sum_{p\in S}a_{K/k}(p)/p+O_{k,n}(1)$ by expanding the local factors.
The terms with $p>Q$ total at most $nA_0/Q$, since the product restriction on $S$ permits
at most $A_0$ such primes. In particular
\[
 \sum_{p\le Q}\frac{f(p)}p+\log Z_S
 \le \log\zeta_K(1+1/\log Q)+O_{k,n}(1)+nA_0/Q .
\]
For $Q\ge A_0$ this gives the asserted uniform constant after exponentiation.
\end{proof}

\section{Local Fourier estimates for the norm}\label{v:local}
Completion of the norm sum in Section~\ref{v:normsum} introduces at
each finite place an additive character of the norm twisted by a
linear character. We estimate the resulting local sums over all
conductors, treating the first conductor separately over the residue
field.

\subsection{The local sum and its conductor}
Fix a finite place $v$ of $k$. In this section $p=\N v$ denotes the size
of its residue field $\F_p$, which may be a prime power. Choose a uniformizer
$\varpi$ of $k_v$. We abbreviate the data from Section~\ref{v:first} to
\[
  R'=R_v,\qquad L=L_v,\qquad d=d_v,\qquad e=e_v,\qquad b_*=e+d/2 .
\]
Write $N$ and $\Tr$ for the norm and trace of $K\otimes_k k_v$ over $k_v$.
Fix an additive character $\psi$ of $k_v$ trivial on $\ok_v$ and
nontrivial on $\varpi^{-1}\ok_v$, and a continuous additive character
$\chi$ of $L$. These characters take values on the complex unit circle.
For integers $a\ge0$, $t\ge1$ and $c'\in\ok_v^\times$ put
\[
 F(t,c',\chi)=\av_{y\in L}\one_{v(Ny)=a}\,
           \psi(\varpi^{-a-t}c'Ny)\chi(y).
\]
The expectation is with respect to additive Haar probability on $L$.
The integer $a$ specifies a norm valuation and $t$ is the conductor exponent of
the character on the unit part of the norm. We suppress $a$ in $F$.

\begin{lem}\label{local}
The bounds below are uniform in $a$ and in the residue cardinality.
\begin{enumerate}
\item For $t\ge2$,
\begin{equation}\label{eq:osc}
 |F(t,c',\chi)|\ll_{k,n}\min(1,p^{e+d/2-nt/2}).
\end{equation}
\item For $t=1$ the bound for $|F|$ is $O_{k,n}(p^{-1})$ if $b_*=0$ or $1/2$, and
$O_{k,n}(p^{-1/4})$ if $b_*=1$.
\item For every $b_*\ge0$,
\begin{equation}\label{eq:l1}
 1+\sum_{t\ge1}p^t\sup_{c',\chi}|F(t,c',\chi)|
        \ \ll_{k,n}\ p^{3b_*/4}.
\end{equation}
In particular adding an unramified place with $L=R'$ costs a bounded factor even when its residue cardinality grows.
\end{enumerate}
\end{lem}

\subsection{Cancellation on a residue class}
For $t\ge2$ and residue characteristic greater than $n$, we first compute the
absolute square of an average on one residue class. Write
$\mathfrak r=\operatorname{rad}(R')$. Tame ramification gives
$\mathfrak r=\varpi(R')^\vee$, where the dual is taken for the relative trace.

\begin{lem}\label{local:square}
Suppose $t\ge2$ and the residue characteristic exceeds $n$. For
$b\in R'^\times$, $c''\in\ok_v^\times$ and $z\in K\otimes_k k_v$, put
\[
 B=b+\mathfrak r,\qquad
 G_B=\av_{u\in B}\psi\big(\varpi^{-t}c''Nu+\Tr(zu)\big).
\]
Then
\begin{equation}\label{v:flatnorm}
 |G_B|^2=
 \frac{\one_{\{c''Nb/b+\varpi^t z\in\mathfrak r\}}}
      {[\mathfrak r:\varpi^{t-1}R']} .
\end{equation}
\end{lem}
\begin{proof}
For $\delta\in\varpi^{t-1}R'$ the norm expansion at $u\in B$ has no nonlinear terms
modulo $\varpi^t$, since $2(t-1)\ge t$. Translation by $\delta$ therefore gives a character
with linear coefficient $\varpi^{-t}(c''Nu/u+\varpi^t z)$ in the trace pairing.
Its restriction to $\varpi^{t-1}R'$ is trivial exactly when
$c''Nu/u+\varpi^t z\in\varpi(R')^\vee=\mathfrak r$. The class of $Nu/u$ modulo
$\mathfrak r$ depends only on $B$. Consequently either averaging over these translations
kills $G_B$, or the phase is unchanged by all of them on $B$.

Assume the condition in the numerator holds. The trace on $R'/\mathfrak r$ is the
sum of the residue field traces weighted by the ramification indices. In particular
its pairing is nondegenerate.
To prove the formula, square the modulus using two independent inputs $u,u+w$ in $B$. Here $w$ is uniform
in $\mathfrak r$ independently of $u$. For $w\notin\varpi^{t-1}R'$ we show that the mean in $u$ is zero.
Normalize valuations in each field factor by $v_j(\varpi)=1$. Put
\[
  \lambda=\min_j v_j(w_j)\in(0,t-1),\qquad
  D_\lambda=\{h:v_j(h_j)\ge t-1-\lambda\ \text{for all }j\}.
\]
Average the difference phase over $u\mapsto u+h$ for $h\in D_\lambda\subset\mathfrak r$. Its linear twist
cancels. With $x=w/u$, $y=h/u$, the change in the norm difference modulo $\varpi^t$ is
\[
 N(u+w+h)-N(u+h)-N(u+w)+N(u)
   \equiv Nu\,\big(\Tr x\,\Tr y-\Tr(xy)\big).
\]
Indeed expand in the embeddings over a splitting field. Every mixed term of degree at least three has
valuation strictly greater than $t-1$, and their sum lies in the ground field.

The form $Nu(\Tr x\,\Tr y-\Tr(xy))$ in $y$ has image $\varpi^{t-1}\ok_v$ on $D_\lambda$. For integral $\lambda$,
divide $x,y$ by $\varpi^\lambda,\varpi^{t-1-\lambda}$ respectively and reduce modulo $\mathfrak r$. The
first vector is nonzero, the trace pairing is perfect and $X\mapsto\Tr(X)-X$ is invertible since $n-1$ is
a unit. For nonintegral $\lambda$ the product of traces vanishes modulo $\varpi^t$, by rounding up the
two valuations separately. On a factor attaining the minimum, $x_j y_j$ ranges over $\varpi^{t-1}R'_j$ as
$y_j$ varies, and the residue trace with its ramification weight is onto. Thus the translation
average is zero by orthogonality. Translation here is by the fixed additive group $D_\lambda$
in the $u$ variable, which preserves the uniform law on $B$ even though $y=h/u$ depends on $u$.
Only $w\in\varpi^{t-1}R'$ contribute to the square in the surviving case, each with integrand
one. Their probability in $\mathfrak r$ gives the denominator in \eqref{v:flatnorm}.
\end{proof}

\subsection{Summing over conductors}
The bounds for $t\ge2$ and $t=1$ enter the conductor sum in
\eqref{eq:l1} in different ways. We first establish the two estimates
and then sum them with the weights $p^t$.

\begin{proof}[Proof of Lemma~\ref{local}]
\textup{(i)} \emph{Reduction to units.}
We first pass from the lattice $L$ to the maximal unit group.
Extend $\chi$ to $R'$ by trace duality, and expand $p^e\one_L$ into its $p^e$ additive characters on
$R'/L$. A valuation vector $\nu$ with $\sum_{\p\mid v}f_{\p/v}\nu_\p=a$ gives $y=\pi^\nu u$,
$u\in R'^\times$, where the notation uses one uniformizer in each factor. Its measure costs
$p^{-a}\rho_v$. The number of vectors is $\le(a+1)^n$ and $(a+1)^np^{-a}\ll_{k,n}1$. It therefore
suffices to bound, for any unit $c''$ and $z\in K\otimes_k k_v$, the absolute value of
\[
 \av_{u\in R'^\times}
        \psi\big(\varpi^{-t}c''Nu+\Tr(zu)\big)
     \qquad\text{by}\qquad O_{k,n}(p^{-(nt-d)/2}).
\]

\proofstep{Small residue characteristic}
Suppose the residue characteristic is at most $n$.
On the unit group the normalized restrictions of additive and multiplicative
Haar measure coincide.
$u\mapsto Nu/u$ has image containing every $(n-1)$-st power, as is seen by applying it to
$Nu/u^{n-1}$. The power subgroup has index $O_{k,n}(1)$. On each field factor outside
the residue characteristics dividing $n-1$, the principal units are $(n-1)$-divisible by
Hensel's lemma and the residue units are cyclic. At the finitely many remaining places of $k$
there are only finitely many local extensions of degree at most $n$ and the power subgroup
is open in each unit group. Thus the probability that $c''Nu/u$ lies in an additive coset
of an ideal $B\subset R'$ is $\ll_{k,n}\vol B$, with $\vol R'=1$.
Average over $u\mapsto u(1+v')$, where $v'$ is uniform in
$\varpi^{\lceil t/2\rceil}R'$. All nonlinear terms vanish modulo the
character. Orthogonality in $v'$ makes the inner average zero unless
\[
 c''Nu/u+\varpi^t z\in \varpi^{\lfloor t/2\rfloor}(R')^\vee ,
\]
where the dual is for the relative trace. The pushforward of unit
probability has bounded density on $R'$, so even for this fractional
ideal we may bound the probability by a constant times its volume,
$p^{d-n\lfloor t/2\rfloor}$. This is $O_{k,n}(p^{-(nt-d)/2})$ since
$p$ and $d$ are bounded in small residue characteristic.

\proofstep{Large residue characteristic}
Suppose now that the residue characteristic exceeds $n$.
Average first on each class $B=b+\mathfrak r$ and use Lemma~\ref{local:square}.
There are at most $n-1$ surviving residue classes, since the kernel of $b\mapsto Nb/b$ on the reduced
units consists of scalar $(n-1)$-st roots of unity. The unit class count is $\rho_v p^{n-d}$ and the
index in \eqref{v:flatnorm} is $p^{n(t-2)+d}$. Hence the full normalized bound is
$(n-1)\rho_v^{-1}p^{-(nt-d)/2}$ as required in \eqref{eq:osc}.

\proofpart{ii} \emph{The first conductor.}
For residue characteristic at most $n$ the trivial bound suffices since $k$ is
fixed. Suppose the characteristic exceeds $n$. If $a\ge1$, at least one component
of $y$ must reduce to zero in its residue field. Each residue projection of $L$
has positive rank, so the probability is at most $n/p$. It remains to consider $a=0$.

When $b_*=1$ it suffices to use scalar multiplication. Replace $y$ by $uy$ for $u$
uniform in $\ok_v^\times$. Unless the linear twist in $u$ factors modulo $\varpi$ this average is zero.
Otherwise it is a normalized sum $S(A,B)/(p-1)$ with $A\ne0$, where
\[
             S(A,B)=\sum_{u\in\F_p^\times}\psi_0(Au^n+Bu)
\]
and $\psi_0$ is a nontrivial residue character. The fourth moment summed over $A,B\in\F_p$ is $O_n(p^4)$.
Indeed orthogonality gives $p^2$ times the number of quadruples of equal pair sums and equal sums of
$n$-th powers. A zero pair sum costs at most $p^2$ quadruples. At any nonzero pair sum $s$, $X^n+(s-X)^n$
is nonconstant, so each first pair gives at most $n$ second pairs. Since $S(Ac^n,Bc)=S(A,B)$ for $c\ne0$,
at least $(p-1)/n$ coefficient pairs have the same sum. This proves the normalized bound $O_n(p^{-1/4})$.

When $b_*=0$ or $1/2$ we have $L=R'$. Put $\mathfrak r=\operatorname{rad}(R')$. If the additive twist varies on the radical the average
vanishes. Otherwise write the reduced algebra as $\prod_i\F_{p^{f_i}}$, the norm modulo $\varpi$ as
$\prod_i N_i^{e_i}$ with $N_i$ the residue norms and $e_i$ the ramification indices, and
$s_0=\sum_i f_i=n-d$ by tameness. Expand the norm phase on $\F_p^\times$ in multiplicative characters
$\eta$. Its coefficients have modulus $O(p^{-1/2})$ by the finite field Gauss sum formula, and
$O(p^{-1})$ at the trivial character. Unit proportions only decrease an upper bound. We record the three cases.
\begin{itemize}
\item If the additive twist is nonzero in every component, the inner normalized Gauss sums have product
$O_n(p^{-s_0/2})$ for each $\eta$, even if some pulled-back character is trivial. Summing gives
$O_n(p^{(1-s_0)/2})$.
\item If the twist vanishes on one component but not on all, only $\eta$ of order dividing its $e_i$ survive by surjectivity of
$N_i$. A nonzero component gives another saving of $p^{-1/2}$, hence a bound $O_n(p^{-1})$. In the
unramified case with both kinds of components the bound is $O_n(p^{-2})$, since only trivial $\eta$
survives and a nonzero linear form averages to $-1/(p^{f_i}-1)$ on the corresponding units.
\item If all components vanish and some $e_i=1$, again only trivial $\eta$ survives, giving $O(p^{-1})$.
\end{itemize}
For $d=0$ we have $s_0=n\ge3$, and for $d=1$ and $n\ge4$ we have $s_0\ge3$
and at least one unramified factor. Thus the cases above give $O_n(p^{-1})$.
For the remaining case $n=3,d=1$ the reduced norm is $X^2Y$. Sum first over
$Y\ne0$. For at most two values of $X$ the coefficient of $Y$ vanishes.
The other inner sums have absolute value one. Normalization gives $O(p^{-1})$.

\proofpart{iii} \emph{The conductor sum.}
For $t=1$ use \textup{(ii)} if $b_*<3/2$. Otherwise $p\le p^{3b_*/4}$, so the trivial bound
suffices. For $t\ge2$ split the sum in \eqref{eq:l1} at $2b_*/n$. Below
the splitting point sum $p^t$, and above it sum $p^{b_*-(n/2-1)t}$ by \eqref{eq:osc}. Both sums are
$O_{k,n}(p^{2b_*/n})$, which is $O_{k,n}(p^{3b_*/4})$ since $n\ge3$.
\end{proof}

\section{From norm fibers to the vector count}\label{v:normsum}
To prove Proposition~\ref{pos}, we first compute the volume of $[T]$
and the local measures on the norm fibers. Unfolding then reduces the
problem to a sum over $k$ (Lemma~\ref{norm:unfold}). We apply Poisson
summation and the local bounds of Section~\ref{v:local} to verify the
divisibility estimates in the sieve of Section~\ref{v:sieve}.

Write $\A_K$ for the adeles of $K$, $\A_{K,f}$ for their finite part,
and $N=N_{K/k}$ for the norm on elements, ideles and idele classes.

\subsection{The volume of the norm-one torus}
An element of $k^\times$ that is a norm everywhere locally need not
be a norm from $K^\times$. Lemma~\ref{knot} accounts for this obstruction
in the volume of $[T]$. At the finite places put
$U=\prod_v R_v^\times$, $U_v^1=\ker(N:R_v^\times\to\ok_v^\times)$ and
\[
 c_v=[\ok_v^\times:N R_v^\times],\qquad C=\prod_v c_v .
\]
Give $U_v^1$ volume one and at infinity use $\prod_{j<n}dx_j/|x_j|$ in $n-1$ signed coordinates of each
norm-one block. Let $V$ be the resulting volume of $[T]$.

\begin{lem}\label{knot}
Let $K^{\rm ab}_0$ be the largest subfield of $K$ abelian over $k$ and put
$d_{\rm ab}=[K^{\rm ab}_0:k]$.
\begin{enumerate}
\item
The kernel of $N:C_K^1\to C_k^1$ modulo $[T]$ is the group
\[
 \mathcal K_{K/k}=(k^\times\cap N\A_K^\times)/N K^\times,\qquad
 |\mathcal K_{K/k}|\ll_n1 .
\]
\item The annihilator of $NC_K^1$ in the character group of $C_k^1$ identifies by reciprocity
with the character group of $\operatorname{Gal}(K^{\rm ab}_0/k)$. Hence $[C_k^1:NC_K^1]=d_{\rm ab}$.
\item We have $c_v=1$ at unramified places and $c_v\ll_{k,n}1$ everywhere.
With the chosen local~measures,
\begin{equation}\label{eq:V}
    V=\frac{d_{\rm ab} H\kappa}
    {|\mathcal K_{K/k}|\, C\, H_k\kappa_k}
                          \gg_{k,n} H\kappa/C ,
          \qquad \kappa_k=\Res_{s=1}\zeta_k(s).
\end{equation}
\end{enumerate}
\end{lem}
\begin{proof}
\textup{(i)} A class $[s]$ in the kernel has principal norm. Send $[s]$ to $Ns$ modulo
$NK^\times$. Every element of $k^\times\cap N\A_K^\times$ has a preimage of module one by
the product formula. If $Ns\in NK^\times$, divide $s$ by a rational element with the same
norm. Thus the kernel of this second map is exactly the image of $[T]$. By Hilbert 90 the
obstruction is the locally trivial part of $H^1(k,T)$. Take the Galois closure over $k$ and its group
$G_0\le S_n$. Tate's duality in the form of \cite[Theorem 2.3]{MN} identifies the dual of the obstruction with
\[
 \ker\left(H^2(G_0,X^*(T))\longrightarrow
                \prod_v H^2(D_v,X^*(T))\right),
       \qquad X^*(T)=\Z^n/\Z(1,\ldots,1)
\]
for decomposition groups $D_v$ at all places. For the relation with
the Hasse norm principle see also \cite{HKY}. There are
only finitely many permutation actions to consider and each $H^2(G_0,X^*(T))$ is finitely generated and
killed by $|G_0|$. This proves the bound.

\proofpart{ii}
Put $B=NC_K^1$. The subgroup $B$ is closed in $C_k^1$ by compactness.
It contains every $n$th power, by taking the norm of a scalar idele.
Hence every continuous character of $C_k^1$ trivial on $B$ has order
dividing $n$.

For $J=k,K$ the absolute module $C_J\to\R_{>0}$ admits a continuous
section, obtained by varying one positive real coordinate. Its image
is connected, so restriction identifies the finite-order characters
of $C_J$ with those of $C_J^1$. Thus a finite-order character of
$C_k^1$ is trivial on $B$ precisely when its unique finite-order
extension to $C_k$ is trivial on $NC_K$.

By global Artin reciprocity, composition with $N$ on finite-order
idele class characters corresponds to restriction of Galois characters
from $k$ to $K$. The characters trivial on restriction are exactly
those factoring through $\operatorname{Gal}(K^{\rm ab}_0/k)$.
This identifies the character group of $C_k^1/B$ and gives
$[C_k^1:B]=d_{\rm ab}$ by Pontryagin duality. Since $NU\subseteq B$,
the image of $B$ in $C_k^1/NU$ has the same index.

\proofpart{iii}
The norm on units of an unramified extension is surjective. At any finite place, the image
contains all scalar $n$-th powers. Their index is bounded by $n$ away from primes dividing
$n$ by reduction to the residue field, and is finite at the remaining finitely many places by
openness of the power map. This proves the bounds for $c_v$.
Use logarithmic measures on the real module-one coordinates of $C_K^1,C_k^1$, counting on signs and
probability on maximal finite units. The class number formula gives volumes $H\kappa,H_k\kappa_k$. For
example, over $K$ the count of signs is $2^{\nabs}$, the quotient by torsion units divides this by two
and the remaining factors are the class number and the regulator. Consider
\[
                     C_K^1/U\longrightarrow C_k^1/NU .
\]
On both quotients use the real measures just specified, with counting measure on the finite cosets. The
source then has volume $H\kappa$. The target maps to $C_k^1/\widehat\ok^\times$ by a covering of degree
$C$, since $\widehat\ok^\times$ embeds into $C_k^1$ and $[\widehat\ok^\times:NU]=C$. It therefore has
volume $C H_k\kappa_k$. Equivalently, in the quotient integration formula one divides by the inherited
volume $1/C$ of $NU$ in the maximal finite units.

The kernel of $C_K^1/U\to C_k^1/NU$ consists of exactly $|\mathcal K_{K/k}|$ translates of the image of $[T]$. Indeed a
representative whose norm class belongs to $NU$ can be divided by an element of $U$ to put its class in
the original kernel. Moreover $U$ meets that kernel in $\prod_v U_v^1$, since a principal idele whose
real components are all one is one. Thus passing to the quotients merges none of the obstruction classes.
The image of $[T]$ has volume $V$, using probability on $\prod_v U_v^1$. Locally the real logarithmic
coordinates split into sums within the embedding blocks and $n-1$ coordinates per block. With one
dependent sum omitted the Jacobian has absolute value one. The same product decomposition holds for sign
counting. Consequently
\[
           H\kappa=|\mathcal K_{K/k}|\,V
                        \frac{C H_k\kappa_k}{d_{\rm ab}} ,
\]
as claimed.
\end{proof}

\subsection{Local weights on a norm fiber}
The torus integral gives each orbit of $U_v^1$ mass one. The Fourier estimate
of Section~\ref{v:local} uses additive probability on $L_v$. We now compare
these normalizations. Keep the notation of Proposition~\ref{pos}.
For $0\ne s\in\bb$ write $(s)\bb^{-1}=\ba b$ where $\ba$ is supported on $S$ and $b$ is
prime to $S$. Write $a_v=v(\ba)$,
choose a uniformizer $\varpi_v$, and put $\gamma_v=(N\beta_v)\varpi_v^{a_v}$ so $\gamma_v$ generates
$(\bb\ba)_v$. The local unit argument is $s/\gamma_v$. For each $v\in S$ and $u_v\in\ok_v^\times$ use the
sum of the probability measures on all $U_v^1$-orbits of $y_v\in R_v$ with
\[
                              Ny_v=\varpi_v^{a_v}u_v.
\]
Restrict this sum of measures to $L_v$ without renormalizing. Integrate
$g(\alpha((\beta_v y_v)_{v\in S}))$ against the product of the restricted orbit measures
and denote the resulting function by $B_{\ba,g}(u)$, where $u=(u_v)_{v\in S}$.
In the argument of $\alpha$ we set the coordinates outside $S$ to zero.
Extend $B_{\ba,g}$ by zero off the units and define $W_{\ba,g}$ and $\mu_{\ba,g}$ by
\[
 B_{\ba,g}(u)=\frac{(\N\ba) Z_S}{q C}\,W_{\ba,g}(u),\qquad
 \mu_{\ba,g}=\av_{\wh J}\one_{\sA(z)=\ba}\,g(\alpha(z)).
\]
\begin{lem}\label{v5:unitlaw}
For fixed $\ba$ supported on $S$ we have the following facts.
\begin{enumerate}
\item If $w\in K^\times$ and $t_fw\in\wh J$, then $s=N_{K/k}w\in\bb\setminus\{0\}$
and $\sA(t_fw)$ is the $S$-part of $(s)\bb^{-1}$.
\item The function $B_{\ba,g}$ is locally constant. At $v\notin S$ the number of admissible
$U_v^1$-orbits is the local factor of $f(b)$.
\item With additive probability on $\prod_{v\in S}\ok_v$,
$\int W_{\ba,g}=\delta_S\mu_{\ba,g}$ and $\sum_\ba\mu_{\ba,g}=\bar g_\alpha$.
\item For a Fourier monomial $g$, the normalized local coefficient of $W_{\ba,g}$ at conductor
$v^t$, $t>0$, equals $(1-P_v^{-1})F(t,c',\chi)$ in the notation of Section~\ref{v:local},
with $a=a_v$. The coefficient at frequency zero has modulus at most one.
\end{enumerate}
\end{lem}
\begin{proof}
\textup{(i)} At each finite place $v$ we have $t_v w/\beta_v\in L_v\subseteq R_v$
and $N_{K/k}(t_v)=1$. Thus $s/N_{K/k}\beta_v$ is integral at $v$ and its valuation
is the exponent of $v$ in $(s)\bb^{-1}$. Restricting to $S$ gives the asserted shell label.

\proofpart{ii} Two vectors with the same component valuations and the same nonzero norm
differ by a unit of norm one. At a place in $S$, multiplication by a scalar close enough to one preserves
$L_v$ and the test and multiplies the norm by its $n$-th power. These powers form an open
subgroup. Outside $S$ we have $L_v=R_v$ and the norm on maximal units is onto. Each valuation
vector giving the prescribed norm valuation contributes exactly one orbit, as in the count $f(b)$.

\proofpart{iii}
Fix one component valuation vector of total norm valuation $a_v$. Its shell has additive
mass $P_v^{-a_v}\rho_v$ in $R_v$. Its conditional probability is the translate of Haar
probability on $R_v^\times$ by a generator of the shell. The normalized unit norm
$Ny/\varpi_v^{a_v}$ is therefore uniform on a coset of $N R_v^\times$ of unit-group
probability $1/c_v$, with conditional laws equal to the orbit probabilities.
For a test $F$ on $L_v$ extend $F$ by zero to $R_v$. Write $B_v(F;u_v)$ for the sum of its
orbit integrals at unit argument $u_v$ and $d^\times u_v$ for unit probability.
Since $L_v$ has additive mass $P_v^{-e_v}$, summing over the valuation vectors gives
\[
 \av_{y\in L_v}\one_{v(Ny)=a_v}F(y)
   =P_v^{e_v-a_v}\rho_v c_v\int_{\ok_v^\times}B_v(F;u_v)\,d^\times u_v .
\]
Applying this identity one place at a time gives the reciprocal product
$(\N\ba)Z_S/(qC)$ in the definition of $W_{\ba,g}$.
Passing from probability on the units to additive probability on $\ok_v$ multiplies the
local integral by $1-P_v^{-1}$. The product is $\delta_S$, proving the mean identity.
The zero-norm locus is a finite union of proper linear subspaces at each $v\in S$, hence null.
Summing over the remaining disjoint shells gives $\sum_\ba\mu_{\ba,g}=\bar g_\alpha$.

\proofpart{iv}
The local variable is $u_v=Ny_v/\varpi_v^{a_v}$. A frequency of conductor $v^t$ therefore
contributes $\psi(\varpi_v^{-a_v-t}c'Ny_v)$ for some unit $c'$.
Composing the monomial with the local map $y_v\mapsto\alpha(\beta_v y_v)$ gives the additive
character $\chi$. The integral over $L_v$ is $F(t,c',\chi)$, with the factor $1-P_v^{-1}$
from \textup{(iii)}. At frequency zero the integral of the modulus is at most one.
\end{proof}

\subsection{Unfolding by the relative norm}
For each $s\in k$ and each ideal $\ba$ supported on $S$ put
\[
 l_\tau^*=\prod_{j\mid\tau} l_j,\qquad y(s)=(l_\tau^*\tau(s))_\tau,\qquad
 U(s)=(s/\gamma_v)_{v\in S}.
\]
The tuple $U(s)$ depends on $\ba$ through $\gamma_v$. We always use the
ideal in the summand under consideration. Recall that
$f(b)=a_{K/k}(b)\one_{(b,S)=1}$. For a nonnegative trigonometric polynomial
$g$ define the measure on $k_\infty$
\[
 \mathcal N_g=\frac1V\sum_{\ba}\
 \sum_{\substack{0\ne s\in\bb\ba\\ b=(s)(\bb\ba)^{-1}}}
       \one_{s\in N(K^\times)} f(b)B_{\ba,g}(U(s))\,\delta_{y(s)} ,
\]
where $\ba$ is supported on $S$ and $\delta_y$ denotes a point mass.
Let $\mathcal N_1^*$ be the measure obtained by taking $g=1$ and multiplying each
summand by $(\N\ba)^{1/n}$.

For $y=(y_\tau)_\tau$ off the coordinate planes, let $W_\phi(y)$ be the integral of
$\phi(v)$ on $\prod_{j\mid\tau}v_j=y_\tau$ for all $\tau$. In each block integrate
the first $n-1$ signed coordinates against $\prod_j dv_j/|v_j|$ and determine the
last coordinate by the product. Set $W_\phi=0$ on the coordinate planes.

\begin{lem}\label{norm:unfold}
For every nonnegative bounded Borel function $\phi$ of compact support,
\begin{enumerate}
\item $\displaystyle\mathcal I(\phi,g)=\int W_\phi(y)\,d\mathcal N_g(y)$.
With $g=1$ and the additional weight $(\N\sA(t_fw))^{1/n}$ on each vector,
the integral on the right is taken against $\mathcal N_1^*$.
\item $\displaystyle\int_{k_\infty}W_\phi(y)\,dy=\int_{\R^{\nabs}}\phi(v)\,dv$.
\end{enumerate}
\end{lem}
\begin{proof}
\textup{(i)} For $s\in N(K^\times)$ choose $w_s\in K^\times$ of norm $s$.
Every $w$ of norm $s$ has a unique expression $w_s a$ with $a\in T(k)$.
The sum over $a$ unfolds integration on $[T]$ to $1/V$ times integration on
$T(\A_k)$. Nonnegativity justifies this rearrangement.

By Lemma~\ref{v5:unitlaw} \textup{(i)}, only $s\in\bb\setminus\{0\}$ occur,
and the ideal $\sA(t_fw)$ is the $S$-part $\ba$ of $(s)\bb^{-1}$.
At $v$ the variable $t_v w_s/\beta_v$ ranges over the fiber of norm $s/N\beta_v$.
Each $U_v^1$-orbit has measure one before restriction to $L_v$. Thus the places
in $S$ give $B_{\ba,g}(U(s))$ and the other finite places give $f(b)$.
The real integral is $W_\phi(y(s))$ by the normalization of the signed logarithmic
coordinates. These are exactly the factors of the asserted measure, including the
additional weight when present.

\proofpart{ii}
Fix the first $n-1$ real coordinates of a block above $\tau$ and write $w$ for
their product. If $v_*$ is the last coordinate, the substitution $y_\tau=w v_*$
gives $dy_\tau=|w|\,dv_*$ in Lebesgue measure. This cancels the denominators
in the $n-1$ logarithmic measures. Apply the change of variables in every block.
\end{proof}

\subsection{Divisibility estimates by Poisson summation}
Let $\mathcal B$ be a rectangular box of side lengths $R_\tau>0$ contained
in a fixed bounded box of $k_\infty$. Use a nonnegative smooth majorant
$\Phi_{\mathcal B}$ obtained by translating and rescaling a fixed smooth
compactly supported majorant of the unit cube. Its integral is $c_\Phi R_*$
where $R_*=\prod_\tau R_\tau$.

\begin{lem}\label{v5:complete}
For any $\ba$ supported on $S$ and any trigonometric polynomial $g$, uniformly over integral
$\bd$ prime to $S$,
\begin{equation}\label{eq:complete}
 \sum_{s\in\bb\ba\bd}
 \Phi_{\mathcal B}(y(s)) W_{\ba,g}(U(s))
 =
 \frac{c_\Phi R_* Q}{H_k\,\N\ba\,\N\bd}\delta_S\mu_{\ba,g}
       +O_{k,n,\Phi,A_0}(Q^{3/4+o(1)}\|g\|_{\rm A}).
\end{equation}
\end{lem}
\begin{proof}
We take $S$ nonempty as in Section~\ref{v:first}, so the summand at $s=0$ vanishes.
If $g\ne0$, divide by $\|g\|_{\rm A}$ and work with Fourier norm one. The case $g=0$ is immediate.

To prove \eqref{eq:complete}, expand on the finite local quotients in the variables $u_v$. Group the
additive characters by their conductor ideal $\bg$ supported in $S$. On $\bb\ba\bd$ they remain distinct
by the Chinese remainder theorem. Indeed $U(s)$ uses a local generator at each place of $S$ and $\bd$ is
a unit there. Let $\mathcal L=y(\bb\ba\bd)$, a lattice of covolume $H_k\N\ba\,\N\bd/Q$. In Poisson
summation each character gives a translate of the Euclidean dual of $\mathcal L$. These translates are
disjoint for distinct characters, and for conductor $\bg$ lie in the dual of $y(\bb\ba\bd\bg)$. The only
zero frequency gives the main term by Lemma~\ref{v5:unitlaw} \textup{(iii)}.

After multiplying Fourier variables coordinatewise by the $R_\tau$, every nonzero point of this latter
dual lattice has sup norm at least
\[
       \left(\frac{Q R_*}{H_k^2\,\N\ba\,\N\bd\,\N\bg}\right)^{1/d_0}.
\]
Indeed before multiplication the dual consists of the vectors $(\tau(z)/l_\tau^*)_\tau$ with
$z\in\DDk^{-1}(\bb\ba\bd\bg)^{-1}$, where $\DDk$ is the absolute different of $k$. Apply the product
formula for the ideal norm and $\prod_\tau |l_\tau^*|=1/(Q\N\bb)$. For a lattice of minimum at least
$s_0$ the sum of $(1+\|\xi\|)^{-2d_0-2}$ over nonzero points is $O_{d_0}(s_0^{-d_0})$, by disjoint balls
and dyadic subdivision starting at the minimum. For a fixed conductor, disjointness allows
us to bound the union of the frequency cosets by this single lattice with zero removed.
Writing $s_0$ for the displayed lower bound, the resulting Fourier sum before the local
coefficients is
\[
 \ll_{k,\Phi} \frac{R_*}{\covol(\mathcal L)}s_0^{-d_0}
  = H_k\,\N\bg
\]
up to a fixed constant. There is no additional multiplicity for the characters of conductor
$\bg$. For each fixed frequency of $g$, take the maximum of the local coefficients at
each conductor. Multiply the bounds of Lemmas~\ref{v5:unitlaw} \textup{(iv)}
and~\ref{local} \textup{(iii)} including the zero conductor term and use
\[
 \prod_{v\in S}P_v^{e_v+d_v/2}=Q/H_k^n,\qquad
                   C_{k,n}^{|S|}=Q^{o(1)}
\]
for any fixed $C_{k,n}\ge1$. The first identity follows from the
relative discriminant formula. For the second, primes of norm at most
$B$ contribute $O_{k,B}(1)$ to $|S|$ and the rest contribute at most
$A_0\log Q/\log B$. Letting $B$ grow gives $|S|=o(\log Q)$.
Each place with $e_v=d_v=0$ thus costs only a bounded factor.
Each monomial of $g$ composes with $\alpha$ to give a single additive character, and all
estimates in Lemma~\ref{local} are uniform in that character. Summing with the absolute Fourier
coefficients, of total mass one, proves \eqref{eq:complete} independently of the support of $\widehat g$
and the aspect ratios of the boxes.
\end{proof}

\subsection{Large valuations at the exceptional places}
The bound in \eqref{eq:complete} is uniform in $\ba$. To sum it, we first
estimate the contribution of large $\N\ba$ directly from the local measures.

\begin{lem}\label{v5:tails}
Let $g=1$. The following estimates hold for ideals $\ba$ supported on $S$.
\begin{enumerate}
\item The pointwise bound is $W_{\ba,1}(u)\le Q^{o(1)}\mu_{\ba,1}$ for every $u$.
\item The moment of order $1/(2n)$ satisfies
\begin{equation}\label{eq:crude}
 \sum_\ba(\N\ba)^{1/(2n)}\mu_{\ba,1}\le Q^{o(1)} .
\end{equation}
\item For every fixed $C_0>0$ one has
\[
              \sum_{\N\ba\le C_0Q}(\N\ba)^{1/n}\mu_{\ba,1}\le Q^{o(1)} .
\]
\end{enumerate}
\end{lem}
\begin{proof}
\textup{(i)} On the units $W_{\ba,1}$ is nonnegative and invariant under scalar $n$-th powers.
Their index in $\prod_{v\in S}\ok_v^\times$ is at most $C_{k,n}^{|S|}=Q^{o(1)}$. Thus the
supremum is at most this index times the unit mean $\mu_{\ba,1}$ by Lemma~\ref{v5:unitlaw}
\textup{(iii)}. Off the units the function vanishes by definition.

\proofpart{ii} Since $R_vL_v=R_v$, the projection of $L_v$ to each field component
contains a unit. Let $e_{\p/v}$ be the ramification index and
$v_\p$ the valuation giving a local uniformizer of $K_\p$ value one.
For $y$ uniform on $L_v$ put
$Z=\max_{\p\mid v}\lceil v_\p(y_\p)/e_{\p/v}\rceil$. For $h\ge1$ one has $\Pr(Z\ge h)\le nP_v^{-h}$ by
counting scalar multiples of a unit modulo $\p^{e_{\p/v}(h-1)+1}$ in each component. Since $v(Ny)\le nZ$
the local moment is at most $1+O_n(P_v^{-1/2})$. Multiplying over $v\in S$ gives the bound.
Products of bounded constants over $S$ are $Q^{o(1)}$ since only boundedly many prime ideals have a bounded~norm.

\proofpart{iii}
The event $v(Ny)=a_v$ implies $Z\ge\lceil a_v/n\rceil$. The tail bound in \textup{(ii)} gives
$\mu_{\ba,1}\le n^{|S|}(\N\ba)^{-1/n}$. For every fixed $C_0>0$ the number of $S$-supported ideals of
norm $\le C_0 Q$ is $Q^{o(1)}$. Indeed it is bounded by
$(C_0Q)^u\prod_{v\in S}(1-P_v^{-u})^{-1}=Q^{u+o(1)}$ for every fixed $u>0$. Summing the bound
for $(\N\ba)^{1/n}\mu_{\ba,1}$ proves \textup{(iii)}.
\end{proof}

\subsection{The mass of a box}
We split the sum defining $\mathcal N_g$ at $\N\ba=Q^\omega$. The choice
\[
 \omega=\frac{n}{5(n+1)},\qquad \nu=\frac1{7n},\qquad
 \eta_0=\frac12\left(\frac{\omega}{n}+\nu\right)
\]
balances the cost of the large valuations with the accumulated sieve errors
and leaves $\eta_0>\nu$ for the final integration.

\begin{prop}\label{v5:box}
Let $\mathcal B$ range over rectangular boxes inside a fixed bounded box.
\begin{enumerate}
\item The weighted mass satisfies $\mathcal N_1^*(\mathcal B)\le Q^{o(1)}$.
\item For nonnegative trigonometric polynomials $g$ of Fourier norm one,
\begin{equation}\label{eq:signed}
 \mathcal N_g(\mathcal B)\le C_{k,n}\bar g_\alpha\vol(\mathcal B)
                             +O_{k,n,A_0}(Q^{-\eta_0}).
\end{equation}
The error may also depend on the enclosing box.
\end{enumerate}
\end{prop}
\begin{proof}
The condition $(b,S)=1$ in $f(b)$ forces the correct $\ba$. All summands are nonnegative.
We may discard the global norm indicator for an upper bound without using a Hasse norm principle.

In a bounded box the norm of $(s)\bb^{-1}$ is $\ll Q$ because
\[
                   \prod_\tau |y_\tau(s)|=\N((s)\bb^{-1})/Q.
\]
\textup{(i)} The nonzero points of $y(\bb\ba)$ in the enclosing box number $O(Q/\N\ba)$,
since the sup norm of a nonzero point is at least $(\N\ba/Q)^{1/d_0}$.
Using \eqref{eq:V}, the formula for $B_{\ba,1}$ and the divisor bound for $f(b)$ gives
\[
 \mathcal N_1^{*}(\mathcal B)
 \ll\frac{Z_S}{Q\kappa}\sum_{\N\ba\ll Q}
    (\N\ba)^{1+1/n}Q^{o(1)}\mu_{\ba,1}\frac{Q}{\N\ba}
     \le Q^{o(1)}
\]
by Lemma~\ref{v5:tails} \textup{(i), (iii)} and \eqref{eq:euler}.

\proofpart{ii}
The normalization of $g$ implies $0\le g\le1$. Thus the contribution of $\N\ba>Q^\omega$ is
at most $Q^{-\omega/n}\mathcal N_1^*(\mathcal B)$.
For fixed $\ba$ give an integral ideal $b$ the weight
\[
  \sum_{\substack{s\ne0\\ (s)=\bb\ba b}}
           \Phi_{\mathcal B}(y(s)) W_{\ba,g}(U(s)).
\]
Every generator is included. A term vanishes if $b$ is divisible by a place in $S$,
since then $U(s)$ has a nonunit component. The support of the smooth weight forces
$\N b\ll Q/\N\ba$, hence $\N b\le Q^2$ for large $Q$. Divisibility by $\bd$ gives precisely
the left side of \eqref{eq:complete}, since $S\ne\varnothing$ removes $s=0$.
Apply Lemma~\ref{sieve} with
\[
 X=\frac{c_\Phi R_* Q}{H_k\,\N\ba}\delta_S\mu_{\ba,g},
 \qquad \gamma=6/25,\qquad B_0=1 .
\]
Indeed $3/4<1-\gamma$ absorbs the uniform $o(1)$ and the fixed constant of
Lemma~\ref{v5:complete} once $Q$ is sufficiently large.
By \eqref{eq:euler} and \eqref{eq:V}, the total
contribution for $\N\ba\le Q^{\omega}$ to $\mathcal N_g(\mathcal B)$ is
\begin{align*}
 &\ll_{k,n}\sum_{\N\ba\le Q^{\omega}}
 \frac{(\N\ba) Z_S}{Q\kappa}
 \left(\frac{R_* Q\,\mu_{\ba,g}}{\N\ba}
                       \frac{\kappa}{Z_S}
              +O_{k,n}(Q^{1-5\gamma/6})\right)\\
 &\ll_{k,n} R_*\bar g_\alpha+O_{k,n,A_0}(Q^{-1/(5(n+1))+o(1)}).
\end{align*}
Indeed the number of $\ba$ in this sum is $Q^{o(1)}$, $Z_S=Q^{o(1)}$, and $\omega-5\gamma/6=-1/(5(n+1))$.
The factors $\delta_S$, $Z_S$ and $C$ cancel from the main bound.
As $\omega/n=1/(5(n+1))>\nu$ for $n\ge3$, both errors are $O(Q^{-\eta_0})$.
\end{proof}

\subsection{Integration at the real places}
We now pass from the box estimate to the original integral.
The weight at the real places need not be bounded near a coordinate
hyperplane.

\begin{proof}[Proof of Proposition~\ref{pos}]
By homogeneity we may take $\|g\|_{\rm A}=1$ when $g\ne0$.
Lemma~\ref{norm:unfold} reduces the estimate to integrating $W_\phi$ against
$\mathcal N_g$. The only difficulty with applying Proposition~\ref{v5:box}
directly is the growth of $W_\phi$ near the coordinate planes.

\proofpart{i}
On compact sets off the coordinate planes, $W_\phi$ is continuous by integration in the first
$n-1$ coordinates on each block. For fixed compact support the free coordinates are bounded
away from zero there. Use upper step sums and Proposition~\ref{v5:box} \textup{(ii)}.
For a test in the box $|v_j|\le B^{1/n}$,
\[
 W_\phi(y)\ll_{k,n}\|\phi\|_\infty
                 \prod_\tau (1+\log(B/|y_\tau|))^{n-1}
 \qquad (0<|y_\tau|\le B)
\]
by integrating over the simplex of logarithms in each block. Subdivide each $|y_\tau|$ dyadically below $B$.
Since $\prod |y_\tau|\ge1/Q$ on the norm sum, there are $O_{k,n,B}((1+\log Q)^{d_0})$ relevant boxes,
with logarithms $O_{k,n,B}(1+\log Q)$. Their total error is
$O_{k,n,B,\phi,A_0}(Q^{-\eta_0}(1+\log Q)^{\nabs})$.
The volume main terms near any coordinate plane tend to zero with the width, by convergence of the
product of geometric series with polynomial weights. First let $Q$ tend to infinity with a
fixed cutoff at the coordinate planes, then shrink the cutoff. This proves \eqref{eq:positive}.

\proofpart{ii}
For $0<u\le B$ majorize the ball by the cube of radius $u$ and use the logarithmic estimate with upper
product $u^n$ in each block. The dyadic volume sum is bounded by
\[
  C_{k,n}\bar g_\alpha\prod_\tau
       \left(u^n\sum_{a\ge0}2^{-a}(1+a)^{n-1}\right)
          \ll_{k,n} u^{\nabs}\bar g_\alpha .
\]
The dyadic decomposition in part \textup{(i)} gives the same bounds for the number of boxes
and for the logarithms, uniformly in $u$, since
$\prod_\tau|y_\tau|\ge Q^{-1}$. As $\eta_0>\nu$, the error is $O_{k,n,B,A_0}(Q^{-\nu})$. Restoring
$\|g\|_{\rm A}$ proves \eqref{v:ballphase}. For bounded $Q$ the same inequality follows by
packing, since a nonzero difference of lattice vectors has product of absolute coordinates at
least $1/Q$.

\proofpart{iii}
For $g=1$ the original count does not depend on $S$. By the discriminant formula and
the definition of $q$,
\[
          \prod_v P_v^{e_v+d_v/2}=Q/H_k^n .
\]
The product of the norms of the required places is therefore at most $Q^2$.
Take those places for $S$, adding one fixed place if necessary and enlarging the fixed
exponent $A_0$ accordingly.
There are no vectors if $Qu^{\nabs}<1$. Otherwise $Q^{-\nu}\le u^{\nabs\nu}=u^\xi$ and
$u^{\nabs}\le u^\xi$. Apply \textup{(ii)}.

\proofpart{iv}
By Lemma~\ref{norm:unfold} \textup{(i)} the weighted count is
$\int W_{\phi_B}\,d\mathcal N_1^*$. The logarithmic bound in \textup{(i)} costs at most a fixed
power of $1+\log Q$ on its support. Proposition~\ref{v5:box} \textup{(i)} absorbs this factor
in $Q^{o(1)}$.
\end{proof}

\subsection{Short vectors in the packet}\label{v:shortvectors}
We record the consequence of Proposition~\ref{pos} that controls
excursions into the cusp. Give $k_\infty^n$ the Euclidean norm in the
embedding coordinates. Write $\lambda_1(\Lambda)$ for the length of
a shortest nonzero vector in a lattice $\Lambda$ and put
$b_P=\covol(\sigma P)=H_k^n\N\ip$. Every lattice in $X_{P,0}$ has
covolume $b_P$.

\begin{cor}\label{v:cusp}
Fix $k,n,P$ as in Section~\ref{v:results}.
\begin{enumerate}
\item For Haar probability on $[T]$ and $0<u\le1$,
\begin{equation}\label{v:thinlattice}
 \Pr_{t\in[T]}\{\lambda_1(b_P^{-1/\nabs}\Lambda_t)\le u\}
       \ll_{k,n} u^{d_0/7}.
\end{equation}
\item If the measures $\lambda_{K_i,M_i}$ converge weakly to a
probability $\rho$ on $X_{P,0}$, then
\[
 \int_{X_{P,0}}\log^+\!\bigl(1/\lambda_1(\Lambda)\bigr)\,d\rho(\Lambda)
 <\infty ,
 \qquad \log^+ x=\max\{0,\log x\}.
\]
\end{enumerate}
\end{cor}
\begin{proof}
\textup{(i)} Take $J=M$ and $l_j=b_P^{-1/\nabs}c_j$ with the
$c_j$ of \eqref{v:normal}. The lattice $\diag(l_j)\sigma M$
has covolume one, so the scales satisfy the product condition in
Section~\ref{v:first}. After the substitution $t\mapsto t^{-1}$,
the condition $t_f w\in\wh M$ in the count becomes $w\in M(t)$,
and the vector being counted is $b_P^{-1/\nabs}d_t\sigma w$.
Thus $\mathcal I(\phi_u,1)$ is the expected number of nonzero vectors
of length at most $u$ in $b_P^{-1/\nabs}\Lambda_t$. The event in
\eqref{v:thinlattice} requires at least one such vector. The result
follows from Proposition~\ref{pos}~\textup{(iii)}.

\proofpart{ii} The set $\{\Lambda:\lambda_1(\Lambda)<v\}$ is open
for each $v>0$. By the open-set inequality and \textup{(i)},
\[
 \rho\{\lambda_1<e^{-s}\}\ll_{k,n,P} e^{-sd_0/7}\qquad(s\ge0).
\]
Indeed, use $u=b_P^{-1/\nabs}e^{-s}$ when $u\le1$ and the trivial
bound otherwise. Integrating over $s\ge0$ gives the assertion.
\end{proof}

\part{Prescribed points on the lattices}

\section{Bounds near the zero section}\label{v:zero}
For the lifting theorem we need to exclude mass at zero in the
limiting distribution of a row whose value has order tending to
infinity. We first bound the probability that several points approach
zero simultaneously. We then specialize to the value of a single row.

For $y\in K/M$ let $y_t$ be its image in $k_\infty^n/\Lambda_t$ as
in Section~\ref{v:conventions}. With the quotient distance induced by
the Euclidean norm, put
\[
 \delta_t(y)=b_P^{-1/\nabs}
     \operatorname{dist}_{k_\infty^n/\Lambda_t}(y_t,0).
\]
This is the distance to zero after rescaling the lattice to covolume
one. Recall that $L(\bx)$ is the least height of a nonzero integral
relation among the points (Section~\ref{v:necessary}) and that
$\Delta=|\disc\mathcal O|$. Neither estimate below requires
equidistribution on the base.

\begin{prop}\label{v:approach}
Let $r\ge1$, $c=1/(16n(n-1))$ and $\beta=1/(20n)$. For $0<\epsilon\le1$ we have the
following uniform bounds for Haar probability on $[T]$.
\begin{enumerate}
\item For every $K,M$ and $\bx\in(K/M)^r$,
\begin{equation}\label{v:tuple}
 \Pr_{t\in[T]}\{\max_{j\le r}\delta_t(x_j)\le\epsilon\}
    \ll_{k,n,r} \epsilon^{rd_0}+L(\bx)^{-rd_0}+\Delta^{-c}.
\end{equation}
\item
For every nonzero $y\in K/M$, including points of bounded order,
\begin{equation}\label{v:one}
 \Pr_{t\in[T]}\{\delta_t(y)\le\epsilon\}
              \ll_{k,n} \min\{\epsilon^{d_0}+\Delta^{-c},\ \epsilon^\beta\}.
\end{equation}
\end{enumerate}
\end{prop}

We prove \textup{(i)} in Section~\ref{v:tupleproof} by evaluating
short dual vectors on the prescribed points. Applied with $r=1$,
this gives the estimate needed for Theorem~\ref{v:lift}. Part
\textup{(ii)} removes the dependence on the order of a nonzero point
and gives decay as $\epsilon\to0$ even for fixed $\Delta$. Its proof
in Appendix~\ref{v:singleappendix} uses the action of local norm-one
units on a fixed torus.

\subsection{The dual lattice and local characters}\label{v:quicklift}
Fix $J$ and the scales $l_j$ of Proposition~\ref{pos}. For $w\in K$ write
$V_t(w)=(l_jt_{\infty,j}\sigma_j w)_j$. For $B\ge1$ and a bounded Borel
function $f$ on $\wh J$ define
\[
 \mathcal J_B(f)=\int_{[T]}\sum_{\substack{w\in K^\times,\ t_fw\in\wh J\\
                                     \|V_t(w)\|\le B}}
                      f(t_fw)\,dt .
\]
For the marked problem take $J=M^\vee$. For each finite place $v'$ of
$k$, let $\psi_{v'}^{\rm add}$ be the component at $v'$ of the standard
character $\A_k/k\to\R/\Z$ whose archimedean component is the sum of
the real coordinates.
For any real lattice $\Lambda$ its Euclidean dual is
$\Lambda^\vee=\{w:\langle w,v\rangle\in\Z\text{ for all }v\in\Lambda\}$.
We use $\Tr_{K/k}$ also for the trace on each completed~algebra.

\begin{lem}\label{v5:dualphases}
With these choices the following statements hold.
\begin{enumerate}
\item The nonzero vectors of the dual of $b_P^{-1/\nabs}\Lambda_t$ are precisely
\[
  v=V_t(w),\qquad l_j=b_P^{1/\nabs}/c_j,\qquad
                       t_f w\in\wh J,\quad 0\ne w\in K .
\]
\item For $y\in K/M$ choose any lift to $K$, also denoted by $y$.
The pairing of $v$ with $b_P^{-1/\nabs}y_t$ modulo one equals
$\alpha_y(t_fw)$, where for $z\in\wh J$ we put
\[
          \alpha_y(z)=-\sum_{v'\ {\rm finite}}\psi_{v'}^{\rm add}
                            (\Tr_{K/k}(z_{v'}y)).
\]
The character $\chi_y=\exp(2\pi i\alpha_y)$ has the same order as $y$.
\end{enumerate}
\end{lem}
\begin{proof}
\textup{(i)} Under the real embeddings the absolute trace pairing is the Euclidean pairing.
The finite dual of $t_f\wh M$ is $t_f^{-1}\wh J$. The inverse transpose of
$b_P^{-1/\nabs}d_t$ has diagonal entries $b_P^{1/\nabs}t_{\infty,j}/c_j$, giving exactly
the displayed vectors. The dual has covolume one, so the scales satisfy the product condition
in Section~\ref{v:first}.

\proofpart{ii}
Apply the product formula for the additive character to $\Tr_{K/k}(w\widetilde y_t)$.
Replacing $\widetilde y_t$ by $t_f y$ at the finite places leaves the character unchanged,
since $t_fw\in\wh J$ and $\widetilde y_t-t_f y\in t_f\wh M$.
Changing the lift of $y$ by $m\in M$ adds the local traces of
$z_{v'}m$, on which the corresponding characters are trivial. Thus
$\alpha_y$ is well defined, and the archimedean pairing is the negative
of the displayed sum of finite components. Local trace duality makes
$\alpha_y$ trivial on $\wh J$ exactly when $y=0$ in $K/M$.
Applying this equivalence to each integer multiple of $y$ proves the order assertion.
\end{proof}

\subsection{Characters with arbitrary support}
Proposition~\ref{pos} restricts the product of the norms of the places
supporting the additive weight. Our marks satisfy no such restriction.
We first bound the contribution of a character with large support. We then
average away these frequencies while keeping the test nonnegative.

Let $S_{\rm bad}$ consist of the places with $e_v+d_v>0$, those over rational
primes at most $n$, and those where $k_v/\Q_l$ is ramified, with $l$ the
rational prime below $v$. Call all other finite places good. For a continuous
character $\chi$ of $\wh J$, written multiplicatively, let $\chi_v$ denote
its restriction to $J_v$. Put
\[
          D(\chi)=\prod_{\substack{v\ \mathrm{good}\\\chi_v\ne1}}P_v.
\]
\begin{lem}\label{v5:good}
Let $\chi$ be a continuous character of $\wh J$.
\begin{enumerate}
\item The product defining $D(\chi)$ is finite.
\item If $D(\chi)>Q^2$, then
\begin{equation}\label{v:manygood}
                |\mathcal J_B(\chi)|\ll_{k,n,B} D(\chi)^{-1/4+o(1)}.
\end{equation}
\end{enumerate}
\end{lem}
\begin{proof}
\textup{(i)} The kernel of $\chi$ contains an open subgroup, since a sufficiently short arc about one
contains no nontrivial subgroup. Hence only finitely many local factors are nontrivial.

\proofpart{ii} The argument applies to any $J$ of Section~\ref{v:first}. By \eqref{v:ballphase} with $g=1$,
$\mathcal J_B(1)\ll_{k,n,B}1$.
At a good place in the product, write $t_vw=\beta_v y_v$ with $y_v\in R_v$. Average over independent
multipliers in $U_v^1$ in the torus integral. This preserves all vector constraints. When $y_v$ is a
unit, the normalized local average is $O_n(P_v^{-1/2})$ for every nontrivial character $\chi_v$.

To verify this bound absorb $y_v$ into the character. Write $p=P_v$ and express the character on $R_v$ as
$\psi(\varpi^{-h}\Tr(z\,\cdot))$ with $h\ge1$ and $z\in R_v\setminus\varpi R_v$, using the unramified
trace pairing. At $h=1$ the residue distribution is uniform on the norm-one group, since a principal
scalar can correct the norm by Hensel's lemma. Insert multiplicative characters of the residue field of
the base. If the additive form is nonzero on every field factor the normalized bound is $O_n(p^{1-n/2})$
by the Gauss sum bound, including the cost of the norm constraint. If the form vanishes on any factor
only the trivial multiplicative character survives by surjectivity of the residue norm, and a nonzero
factor saves $O_n(p^{-1})$. For $h\ge2$ multiply a unit $u\in U_v^1$ by $1+\varpi^{h-1}w'$ for a
uniformly chosen residue $w'$ of relative trace zero, correcting by a scalar $1\bmod\varpi^h$. Averaging
gives zero unless $zu$ reduces to a scalar by trace duality. The
reduction of $z$ is nonzero. If any of its components vanishes, $zu$
cannot be scalar. Otherwise that scalar has $n$th power equal to the
residue norm of $z$, and each choice determines $u$ modulo $\varpi$.
Thus at most $n$ of the $\gg_n p^{n-1}$ residue units of norm one survive.

Use the trivial bound at nonunits. For each summand with a vector in the ball, the product of $P_v$ over
good places where $y_v$ is a nonunit is at most
\[
               \N((N_{K/k}w)\bb^{-1})
                    = Q\prod_j|V_t(w)_j|\le QB^{\nabs}.
\]
Indeed each such place divides the integral ideal on the left, since $N_{K/k}t_f=1$. Thus on every
summand the product of the local averages is bounded by
$D(\chi)^{-1/2+o(1)}(QB^{\nabs})^{1/2}$, absorbing one bounded factor per supporting good place. The
estimate $\mathcal J_B(1)\ll_{k,n,B}1$ proves \eqref{v:manygood}.
\end{proof}

\begin{prop}\label{v:allphases}
Fix $s\ge1$ and $A_1>0$. Set $\nu=1/(7n)$. For every continuous additive map $\alpha:\wh J\to\T^s$ and
every nonnegative trigonometric polynomial $g$ with Fourier support in $[-Q^{A_1},Q^{A_1}]^s$,
\begin{equation}\label{v:allphasebound}
 \mathcal J_B(g\circ\alpha)
   \ll_{k,n,s,B,A_1} \int_{\wh J}g(\alpha(z))\,dz
                               +Q^{-\nu}\|g\|_{\rm A}.
\end{equation}
There is no restriction on the order or support of $\alpha$. The error exponent is independent of the
number of coordinates and the chosen polynomial frequency range.
\end{prop}

\begin{proof}
If $\alpha$ is supported in $S=S_{\rm bad}\cup S_1$, where $S_1$ consists of good places with
$\prod_{v\in S_1}P_v\le Q^{A_2}$ for fixed $A_2$, then \eqref{v:ballphase} gives
\begin{equation}\label{v:smallphase}
 \mathcal J_B(g\circ\alpha)\ll_{k,n,B,A_2}
       \int_{\wh J}g(\alpha(z))\,dz + Q^{-\nu}\|g\|_{\rm A}.
\end{equation}
Indeed $\prod_{v\in S_{\rm bad}}P_v\ll_{k,n}Q^2$ by Section~\ref{v:first},
so $A_0=A_2+3$ suffices for large $Q$.

\proofstep{A common exceptional set}

Among $\lambda\in\Z^s$ in the Fourier box for which
\[
             D(\chi_\lambda)\le Q^2,\qquad
     \chi_\lambda(z)=\exp(2\pi i\,\lambda\cdot\alpha(z)),
\]
choose a basis of their rational span from these rows. Include in $S_1$ their good supports and the good
places above primes dividing a nonzero maximal minor $m$ of the basis matrix (take $m=1$ in rank zero).
Then $|m|\le s!Q^{sA_1}$. By Cramer's rule $m\lambda$ is an integral combination of basis rows for every
row in this span. Outside $S$ multiplication by $m$ is invertible on each $J_v$. Thus every character in
the indicated small-product range is supported in $S$, and
$\prod_{v\in S_1}P_v\le Q^{2s}|m|^{d_0}\le Q^{A_2}$ for $A_2=2s+sA_1d_0+1$ and large $Q$.

\proofstep{Averaging the remaining coordinates}
Write $\alpha=\alpha_S+\alpha_{S^c}$ by restricting the input to the two sets
of places. With additive Haar probability on the complementary factors put
\[
 g_0(u)=\int_{\prod_{v\notin S}J_v}g\big(u+\alpha_{S^c}(z)\big)\,dz .
\]
Then $g_0\ge0$ and $\|g_0\|_{\rm A}\le\|g\|_{\rm A}$. Orthogonality retains
exactly the modes trivial outside $S$. Apply \eqref{v:smallphase} to
$g_0\circ\alpha_S$. Its mean is the full mean of $g\circ\alpha$ by Fubini. Each discarded
mode costs $O_{k,n,B}(Q^{-1/2+o(1)})$ before its coefficient by \eqref{v:manygood}. This proves
\eqref{v:allphasebound}.
For bounded $Q$, the bound $\mathcal J_B(1)\ll_{k,n,B}1$ and
$\|g\|_\infty\le\|g\|_{\rm A}$ suffice after enlarging the error constant.
\end{proof}

\subsection{Simultaneous approach to zero}\label{v:tupleproof}
A single short dual vector tests all the prescribed points.
To detect relations over $\ok$, we pair it with each point multiplied
by the elements of an integral basis of $\ok$.

\begin{proof}[Proof of Proposition~\ref{v:approach} \textup{(i)}]
Fix an integral basis $a_1,\ldots,a_{d_0}$ of $\ok$.
Take $J=M^\vee$, $Q=[RM^\vee:M^\vee]H$ and $l_j=b_P^{1/\nabs}/c_j$.
Form the map
\[
  \alpha=(\alpha_{a_hx_j})_{h,j}\colon\wh J\longrightarrow\T^s,
  \qquad s=rd_0 ,
\]
using Lemma~\ref{v5:dualphases}. Minkowski's theorem gives a nonzero vector
of length at most $B=B(\nabs)$ in the dual of every lattice of covolume one.
If all the marks are within normalized distance $\epsilon$ of zero, pair their
short lifts, multiplied by $a_h$, with this same vector. Multiplication by each
$a_h$ preserves $\Lambda_t$ and has bounded operator norm. Hence for at least
one summand of $\mathcal J_B$, all $s$ coordinates of the phase have distance
at most $C_{k,n}\epsilon$ from zero in $\T$.

For an integer $l\ge1$ use the product test
\[
        g(z)=\prod_{j=1}^s
                \left|l^{-1}\sum_{u=0}^{l-1}e^{2\pi i u z_j}\right|^2,
        \qquad \|g\|_{\rm A}=1 .
\]
Put $\nu=1/(7n)$ and take
\[
 l=\left\lceil c_0\min\{\epsilon^{-1},L(\bx),Q^\nu\}\right\rceil
\]
with $c_0>0$ sufficiently small in terms of $k,n,r$. If $l>1$, then
$l\epsilon\le2c_0$, so the geometric sum formula bounds $g$ below by
a positive constant on the phase box. If $l=1$, then $g=1$. In either
case the probability in \eqref{v:tuple} is $\ll_{k,n,r}\mathcal J_B(g\circ\alpha)$.

Each nonzero frequency $(b_{hj})$ of $g$ defines a row $\bm$ by
\[
             m_j=\sum_h b_{hj}a_h,\qquad 1\le j\le r .
\]
Linear independence of the $a_h$ gives $\bm\ne0$, and
$|b_{hj}|\le l-1<c_0L(\bx)$ makes the height of $\bm$ strictly less
than $L(\bx)$. Thus $\bm\cdot\bx\ne0$. The corresponding character
of $\wh J$ is $\chi_{\bm\cdot\bx}$, which is nontrivial by
Lemma~\ref{v5:dualphases}~\textup{(ii)}. Hence the additive mean of
$g\circ\alpha$ is the constant coefficient $l^{-s}$ of $g$.

Since $l-1\le Q^\nu$, Proposition~\ref{v:allphases} with $A_1=\nu$ gives
\[
 \mathcal J_B(g\circ\alpha)
 \ll_{k,n,r} l^{-s}+Q^{-\nu}
 \ll_{k,n,r} \epsilon^s+L(\bx)^{-s}+Q^{-\nu}.
\]
Here $s=rd_0\ge1$ and $Q\ge1$. By \eqref{v:sizes} for $M^\vee$,
$Q^{-\nu}\le\Delta^{-1/(14n(n-1))}\le\Delta^{-c}$, as required.
\end{proof}

\subsection{Avoidance of row kernels}\label{v:avoidance}
For $\bm=(m_1,\ldots,m_r)\in\ok^r$ and a tuple $\mathbf z=(z_1,\ldots,z_r)$ on
$k_\infty^n/\Lambda$, the row $\bm\cdot\mathbf z=\sum_j m_j z_j$
is well defined since $\ok$ preserves $\Lambda$. Write
\[
 D_{\bm}(\Lambda,\mathbf z)=
 b_P^{-1/\nabs}\operatorname{dist}_{k_\infty^n/\Lambda}
                    (\bm\cdot\mathbf z,0).
\]
We apply Proposition~\ref{v:approach}~\textup{(i)} with $r=1$ to the value of this row.

\begin{cor}\label{v:rowlimit}
Suppose $\lambda_{K_i,M_i}\to m_{P,0}$ and fix $0\ne\bm\in\ok^r$.
Let $\bx_i\in(K_i/M_i)^r$ satisfy
$\ord_{K_i/M_i}(\bm\cdot\bx_i)\to\infty$. Then the following hold.
\begin{enumerate}
\item For $0<\epsilon\le1$,
\[
 \limsup_{i\to\infty}
    \lambda_{K_i,M_i,\bx_i}\{D_{\bm}\le\epsilon\}
       \ll_{k,n}\epsilon^{d_0}.
\]
\item Every weak limit $\mu$ of these marked measures satisfies
$\mu\{(\Lambda,\mathbf z):\bm\cdot\mathbf z=0\}=0$.
\end{enumerate}
\end{cor}
\begin{proof}
\textup{(i)} By Proposition~\ref{v5:necessary}~\textup{(i)},
convergence on the base implies \eqref{v:height}.
Proposition~\ref{v5:indices}~\textup{(iii)} then gives $\Delta_i\to\infty$.
Put $y_i=\bm\cdot\bx_i$. If $0\ne a\in\ok$ annihilates $y_i$, then
$(a)\subseteq\operatorname{Ann}_{\ok}(y_i)$. By
Lemma~\ref{v5:rows}~\textup{(i)},
\[
 \ord(y_i)\le\N\operatorname{Ann}_{\ok}(y_i)
 \le |N_{k/\Q}(a)|\le\max_\tau|\tau(a)|^{d_0}.
\]
Taking the minimum over $a$ gives $L(y_i)^{d_0}\ge\ord(y_i)\to\infty$.

Transport commutes with $\bm$ by Proposition~\ref{v5:normal}~\textup{(i)}.
In particular $D_{\bm}(\Lambda_t,(\bx_i)_t)=\delta_t(y_i)$ on the
$i$-th packet. Proposition~\ref{v:approach}~\textup{(i)} with $r=1$ gives
\[
 \lambda_{K_i,M_i,\bx_i}\{D_{\bm}\le\epsilon\}
 \ll_{k,n} \epsilon^{d_0}+L(y_i)^{-d_0}+\Delta_i^{-c}.
\]
Taking the upper limit for fixed $\epsilon$ proves \textup{(i)}.

\proofpart{ii} The set $\{D_{\bm}<\epsilon\}$ is open. Indeed,
in a local frame a lift of the row value varies continuously, and
the strict inequality holds if some lattice translate of that lift
has length less than $b_P^{1/\nabs}\epsilon$. Along a subsequence
converging to $\mu$, the open-set inequality and \textup{(i)} give
\[
 \mu\{D_{\bm}=0\}\le\mu\{D_{\bm}<\epsilon\}
       \ll_{k,n}\epsilon^{d_0}.
\]
Letting $\epsilon$ decrease to zero proves the assertion.
\end{proof}

\section{Lifting a Haar limit on the base}\label{v:markings}
Assume $\lambda_{K_i,M_i}\to m_{P,0}$. We first use entropy to show
that every weak limit of the marked measures is $G_k$-invariant.
This reduces Theorem~\ref{v:lift} to a question about
$\Gamma_P$-invariant probabilities on a fixed product of tori.
Corollary~\ref{v:rowlimit} excludes mass at zero for each row whose
value has order tending to infinity. Integral shears then determine
the fiber law under \eqref{v:tors}. We treat rows of bounded order
separately to obtain the comparison for arbitrary tuples.

\subsection{Invariance under the real root groups}\label{v:direct}
We use the entropy argument of \cite[Proposition 5.1]{BRHW} in the standard
representation. One diagonal element expands a prescribed root interval.
A second fixes the root parameter and contracts the relevant fiber directions.
The second element allows us to compare conditional laws even before we know
invariance along the root.

\begin{prop}\label{v:rootinv}
Suppose $\mu$ on $X_{P,r}$ is an $A_k$-invariant probability projecting to $m_{P,0}$, and
\begin{equation}\label{v:logtail}
    \int \log^+(1/\lambda_1(\Lambda))\,dm_{P,0}(\Lambda)<\infty ,
\end{equation}
where $\lambda_1$ is shortest vector length. If $n\ge3$ then $\mu$ is $G_k$-invariant.
\end{prop}

Until the end of the proof of Proposition~\ref{v:rootinv} use its
hypotheses and assume $r\ge1$. All actions are on the left. Write $E_{ij}$ for
the matrix unit with a single $1$ in position $(i,j)$. For $i\ne j$ in one
real factor put $U(u)=1+uE_{ij}$, acting trivially in the other factors.
Choose $S\in A_k$ with diagonal logarithms $-1,-2$ at $i,j$ and $3/(n-2)$
at the other coordinates of this factor. In every remaining factor take
trace-zero logarithms with no zero entry. Thus
\[
                   SU(u)S^{-1}=U(eu).
\]
Let $W$ be the expanding subspace of $S$ on $V=(k_\infty^n)^r$. The group $U$ fixes $W$ pointwise. Choose
$B\in A_k$ commuting with $U$ and contracting $W$ strictly, by taking equal positive logarithms at $i,j$,
equal negative logarithms at the other coordinates of this factor and the inverse of $S$ in the remaining
factors. The simultaneous choices explain the use of $n\ge3$.

Write $\mathcal F$ for the full base $\sigma$-algebra. We use $\mathsf H$ for
entropy in this section, with natural logarithms. When one partition refines
another, its conditional entropy is the mean entropy of the child probabilities
in a parent. We use only refinements with countably many children.

\begin{lem}\label{root:interval}
There is a measurable partition $\xi$ of the base, also denoted by $\xi$ when
lifted to $X_{P,r}$ with whole fibers, with the following properties.
\begin{enumerate}
\item Almost every atom is an interval $U(I_q)q$ of length in $(0,1]$ and
midpoint $q$, up to endpoints. The conditional measure of $m_{P,0}$ on
the interval is normalized length.
\item The partition $S^{-1}\xi$ refines $\xi$ with a uniform bound on the number
of children per interval. With respect to $m_{P,0}$ we have
\begin{equation}\label{v:intervalentropy}
       \mathsf H(S^{-1}\xi\mid\xi)=1,\qquad
       m_{P,0}\{\text{distance along } U\text{ to a }\xi\text{ endpoint}<s\}
                      \ll s.
\end{equation}
\end{enumerate}
\end{lem}
\begin{proof}
\textup{(i)} Almost every base point has no nontrivial $U$ period. Such a period
would shrink under backward iterates of $S$, contradicting local injectivity along recurrent returns to a
compact set. First tile these free orbits measurably by intervals of lengths in $[1/2,1]$, giving a
partition $\xi_0$. To do so, use countably many local transverse sections with injective open strips of
times $(-2,2)$ covering the free points. They exist by local flow coordinates and compactness of a
slightly longer arc on a free orbit. Assign each orbit to the first strip it meets. For almost every such
orbit the hits on the corresponding section are unbounded in both directions by recurrence, applied in
the strip and then to its saturation by countably many rational translates. The hit times are separated
by at least two. Divide each gap of length $L$ into $\lceil L\rceil$ equal intervals. The construction is
measurable, as one can enumerate hit times via rational visits to a strip and subtraction of the strip coordinate.
We use half-open intervals, with midpoint and length as measurable labels.
The set of orbits on which the construction succeeds is $U$-invariant and conull.
Intersect its translates by all integral powers of $S$ to make it $S$-invariant as well,
using that $S$ normalizes $U$.

Base Haar conditionals are normalized length on the intervals, by translation invariance along $U$. This
holds also for subdivisions into measurable intervals of positive length. For example translate a Haar
point by an independent uniform time in $[-2,2]$ and restrict to translations within its interval. Given
the starting point, the endpoint there is uniform. Given the endpoint, the restriction weights its Haar
law by the interval length divided by four. Since this weight is constant on each interval,
disintegration gives the asserted uniform conditional law.

Now put $\xi=\bigvee_{j\ge0} S^j\xi_0$. Its atoms are intersections of intervals
on the free orbits. For $\xi_0$ the probability of lying within distance $s$
of an endpoint is $O(s)$ since each length is at least $1/2$. For $S^j\xi_0$
the bound is $O(se^{-j})$ by invariance. Summing over $j$ gives the second
estimate in \eqref{v:intervalentropy}, since a limiting endpoint is approximated
by endpoints of the intersecting intervals. In particular the lengths are
positive almost surely and their logarithms are integrable. The preceding
argument for conditional measures applies to these intervals.

\proofpart{ii}
We have $S^{-1}\xi=\xi\vee S^{-1}\xi_0$. Each interval of $S^{-1}\xi_0$ has
length at least $1/(2e)$, so only boundedly many can meet one parent. If $L(x)$
is the parent length at $x$, the child has length $e^{-1}L(Sx)$.
By part \textup{(i)} its conditional probability is $e^{-1}L(Sx)/L(x)$.
The mean of its negative logarithm is one by invariance and integrability
of $\log L$. This gives the first identity of \eqref{v:intervalentropy}.
\end{proof}

\subsection{The fiber coordinate and conditional independence}
In a base interval use coordinates
\[
                 x=U(u)(q,Y),\qquad u\in I_q,\qquad
                       Y\in V/\Lambda_q^r ,
\]
where $\Lambda_q$ is the lattice at the midpoint. Thus $Y$ is measured at $q$
and transported by $U(u)$ along the interval. The following observation isolates
the only place in the proof where we use the contracting element $B$.

\begin{lem}\label{root:independence}
Use $\xi$ from Lemma~\ref{root:interval}. Let $\mathcal L$ be a measurable label taking values in a standard Borel space.
Suppose that $\mathcal L$ is a function of $(q,Y)$, that it determines $q$, and
that within a label the fiber coordinates differ by images of vectors in $W$.
Then
\begin{equation}\label{v:rootind}
                u\ \text{and } Y \text{ are independent given }\mathcal L .
\end{equation}
\end{lem}
\begin{proof}
Here it is important that $B$ centralizes $U$ and contracts $W$. Draw $x\sim\mu$ and an independent $t$ uniform
on $[-2,2]$. Put $z=U(t)x$, let $\tilde\mu$ be its law and let $F(z)=\Law(t\mid z)$. As $B$ commutes with
$U$, the joint law of $(z,t)$ is invariant by $(z,t)\mapsto(Bz,t)$. Hence $\tilde\mu$ is $B$-invariant
and $F(Bz)=F(z)$ almost surely.

Let $\pi$ be a finite measure on pairs $(z,z')$ whose two marginals are dominated by $\tilde\mu$. We~claim~that
\[
  \operatorname{dist}(B^l z,B^l z')\longrightarrow0\quad\pi\text{-a.e.}
  \quad\Longrightarrow\quad F(z)=F(z')\quad\pi\text{-a.e.}
\]
Indeed, for a continuous test $\psi$ on $[-2,2]$ write $f(z)=\int\psi\,dF(z)$. Choose $h$ continuous of
compact support with $\|f-h\|_{L^1(\tilde\mu)}<\eta$. By invariance and domination,
\[
 \int |f(z)-f(z')|\,d\pi
 \le 2\eta+\int |h(B^l z)-h(B^l z')|\,d\pi .
\]
The last integral tends to zero by uniform continuity and dominated convergence. Let $\eta$ tend to zero
and take a countable determining family of tests. We use the quotient of a right-invariant metric on the
real affine group, so that displacement by a vector tending to zero gives distance tending to zero.

In the experiment defining $\tilde\mu$ write the original sample as
$x=U(u)(q,Y)$. Restrict the joint law, without normalizing, to the
event that $x$ and $z=U(t)x$ have the same base interval. In input
coordinates this means $u+t\in I_q$. In output coordinates
$z=U(u')(q,Y)$ it means $u'-t\in I_q$. The equivalence uses freeness
on the conull set of Lemma~\ref{root:interval}, so there is no period
ambiguity. On this event $u'=u+t$, and both $Y$ and $\mathcal L$ are
unchanged. In the restricted experiment the law of $(q,Y)$ is its
original marginal weighted by
$|I_q|/4$, and $u'$ is then uniform on $I_q$, independent of the original $u$ given $(q,Y)$. Thus for
almost every restricted output the conditional law $\Law_\mu(u\mid q,Y)$ is obtained by restricting
$F(z)$ to $u'-t\in I_q$, normalizing and sending $t$ to $u'-t$.
Indeed the normalizing factor is the conditional probability of staying in the
interval given $z$, and is positive almost everywhere for the restricted output law.

Write $\nu_0$ for the original joint law of $(q,Y)$. Push the finite measure
$(|I_q|/4)\,d\nu_0$ forward to the labels $\mathcal L$. At each label draw
two independent fiber values from the conditional law and use the same independent
$u'$ uniform on $I_q$ for both. Each output has exactly the restricted output
law, so both marginals of the resulting pair measure $\pi$ are dominated by $\tilde\mu$.
The outputs differ by a translation in $W$ since $U$ fixes $W$. They are forward
asymptotic under $B$, so their $F$ values agree. The restriction and change of variable are the same for the
two outputs. Thus $\Law_\mu(u\mid q,Y)$ agrees almost surely on two independent conditional fiber draws
given $\mathcal L$, so it is almost surely constant for almost every conditioning label. The reweighting by
$|I_q|/4$ is strictly positive and depends only on $q$. Since $\mathcal L$ is a function of $(q,Y)$, this
proves \eqref{v:rootind} for $\mu$.
\end{proof}

\subsection{Entropy and uniformity on root intervals}
The label in Lemma~\ref{root:independence} must determine $q$ and
restrict differences of the fiber coordinates to the image of $W$.
We construct such a label for which the conditional distribution
of $u$ remains uniform.

\begin{proof}[Proof of Proposition~\ref{v:rootinv}]
The case $r=0$ is immediate. For $r\ge1$ fix the root $U$ and the elements
$S,B$ above. We shall construct a label $\mathcal L$ to which
Lemma~\ref{root:independence} applies, and prove by entropy that $u$ is
uniform on $I_q$ given this label.

\proofstep{The past of a fiber partition}
Use $\xi$ from Lemma~\ref{root:interval}. Choose a countable label
$\mathcal P$ of $(q,Y)$ that does not use $u$. No probabilistic
independence is assumed here. Require two points with the same label
at $q$ to have designated lifts differing by at most
$c\lambda_1(\Lambda_q)$, for a small fixed $c>0$. For instance choose shortest
representatives with measurable tie breaking, then use cubes of side
$c\lambda_1(\Lambda_q)/\sqrt{\nabs r}$, taking $r>0$. By Minkowski's second theorem $\Lambda_q$ contains
$\nabs$ independent vectors of length $O(1+\lambda_1(\Lambda_q)^{1-\nabs})$ since the covolume is fixed.
Their parallelepiped bounds the covering radius. The logarithm of the number of possible labels over $q$
is $O(1+\log^+(1/\lambda_1(\Lambda_q)))$. Thus $\mathsf H_\mu(\mathcal P\mid\xi)<\infty$ by \eqref{v:logtail},
since bounded $U$ times change shortest length by bounded factors.

For the label at time $j$ put $\mathcal P_j=S^{-j}\mathcal P$ and use subscripts $[a,b]$ for joins over
integer times. Let
\[
             \mathcal L=\xi\vee\mathcal P_{(-\infty,0]} .
\]
The partition $S^{-1}\mathcal L$ refines $\mathcal L$. The $\mathcal L$-label depends only on
$(q,Y)$. Indeed $S^{-j}$ sends the initial
base interval into a single $\xi$ interval with midpoint $q_{-j}$, for $j\ge0$. Write
$S^{-j}q=U(\tau_j)q_{-j}$ with $|\tau_j|\le1$. The fiber coordinate there is $U(\tau_j)S^{-j}Y$,
independent of $u$. Likewise on a specified child of $S^{-1}\xi$ the next label $\mathcal P_1$ depends
only on $Y$ and the child, using the same computation with the next midpoint.

Two fiber values in an atom of $\mathcal L$ have designated lifts at time zero differing by a vector in
$W$. To see this, write $w_{-j}$ for the difference of the designated lifts in the past midpoint
coordinates, with $\|w_{-j}\|\le c\lambda_1(\Lambda_{q_{-j}})$. The maps between consecutive past
coordinates are of the form $U(s)S$ with $|s|\le1+e$. They and their inverses are uniformly bounded and
carry one lattice onto the next. Thus the differences transform under the actual linear maps, since the
discrepancy is a lattice vector shorter than the shortest nonzero length for sufficiently small $c$. Consequently
\[
                     w_{-j}=U(\tau_j)S^{-j}w_0 .
\]
The shortest lengths are bounded above by the fixed covolume condition. Hence $S^{-j}w_0$ stays bounded
as $j\to\infty$, proving $w_0\in W$ since $S$ has no neutral fiber coordinate.

The label $\mathcal L$ is now a function of $(q,Y)$, determines $q$ and
satisfies the required condition on fiber differences. Lemma~\ref{root:independence}
gives \eqref{v:rootind}.

\proofstep{The entropy contributed by the fiber}
From now on all entropies are taken with respect to $\mu$. Use the ordered
child numbers as labels for $S^{-1}\xi$ over $\xi$. Put
\[
 h_f=\mathsf H(\mathcal P_1\mid\mathcal F\vee\mathcal P_{(-\infty,0]})
     =\mathsf H(\mathcal P_0\mid\mathcal F\vee\mathcal P_{[1,\infty)}).
\]
Indeed, the two expressions are limits of the same successive differences of
block entropies given the invariant base, obtained by removing opposite ends.
For $j\ge0$ the refinement of $\xi$ by $S^{-j}\xi$ gives
\[
 \mathsf H(\mathcal P_{-j}\mid\xi)
 =\mathsf H(\mathcal P_0\mid S^{-j}\xi)
 \le\mathsf H(\mathcal P_0\mid\xi)<\infty .
\]
Also $\mathsf H(\mathcal P_1\mid\xi)\le 1+\mathsf H(\mathcal P_0\mid\xi)$ by first
revealing $S^{-1}\xi$. Thus every finite block used below has finite conditional
entropy by the chain rule.
For clarity, convergence of these entropies under increasing conditioning follows
first for finite labels from martingale convergence. For a countable label $J$ with
$\mathsf H(J\mid\mathcal D)<\infty$, merge all but the first $m$ values into one label to form
$J^{(m)}$. For every conditioning finer than $\mathcal D$ the error is at most
$\mathsf H(J\mid\mathcal D\vee J^{(m)})$, which tends to zero by the summable conditional
entropy tail. We use this with $\mathcal D=\xi$ or $\mathcal F$.

\proofstep{The entropy contributed by the base}
For $L\ge1$ the chain rule gives
\begin{align*}
 & \mathsf H(S^{-1}\xi\vee\mathcal P_1\mid\xi\vee\mathcal P_{[-L+1,0]})\\
 &\quad=1+\mathsf H(\mathcal P_{[-L+1,1]}\mid S^{-1}\xi)
                        -\mathsf H(\mathcal P_{[-L+1,0]}\mid\xi)\\
 &\quad=1+\mathsf H(\mathcal P_{-L}\mid\xi\vee\mathcal P_{[-L+1,0]})\\
 &\quad\ge 1+\mathsf H(\mathcal P_0\mid\mathcal F\vee\mathcal P_{[1,L]}).
\end{align*}
In the second equality shift the first block back one step using stationarity. The inequality reveals the
whole base. Taking $L\to\infty$ by conditional entropy convergence gives
\[
                \mathsf H(S^{-1}\mathcal L\mid\mathcal L)\ge 1+h_f .
\]
For the reverse bound, $\mathcal F=\xi\vee\sigma(u)$ modulo null sets,
since $q$ and $u$ recover the base point. Given $\mathcal L$, the next
child is a function of $u$, and $\mathcal P_1$ is a function of $Y$
and the child. By \eqref{v:rootind} the conditional law of $Y$ given
$\mathcal L$ does not change on revealing $u$ or just the child.
The chain rule therefore gives
\begin{align*}
 \mathsf H(S^{-1}\mathcal L\mid\mathcal L)
 &=\mathsf H(S^{-1}\xi\mid\mathcal L)
                 +\mathsf H(\mathcal P_1\mid S^{-1}\xi\vee\mathcal L)\\
 &=\mathsf H(S^{-1}\xi\mid\mathcal L)+\mathsf H(\mathcal P_1\mid\mathcal F\vee\mathcal L)
 \le 1+h_f .
\end{align*}
The second term on the last line is $h_f$, since $\mathcal F$ determines
$\xi$. The two bounds leave no loss in the first term. In particular
\[
 \mathsf H(S^{-1}\xi\mid\mathcal L)=\mathsf H(S^{-1}\xi\mid\xi)=1 .
\]

\proofstep{From equality of entropy to invariance}
The conditional distribution of the child given $\xi$ is the mean of the
child distributions given $\mathcal L$ in that interval. Equality of the two
entropies and strict concavity on the finite simplex force these distributions
to agree almost surely. For a depth-$j$ descendant, stationarity identifies the next child distribution
given $S^{-j}\mathcal L$ with the length ratios in $S^{-j}\xi$. Since $S^{-j}\mathcal L$
refines $\mathcal L\vee S^{-j}\xi$, the tower property gives these same ratios after conditioning
only on the initial label and the depth-$j$ descendant. Iteration gives the product of the ratios.

The descendant lengths are at most $e^{-j}$. Their base probabilities are the length ratios, so $u$ given
$\mathcal L$ is uniform on $I_q$. By \eqref{v:rootind} the same is true given $(q,Y)$. Thus conditional
averaging along each lifted interval with $Y$ fixed is ordinary length averaging. By $S^j$ invariance
this holds also on its expanded image, an interval of length $e^j|I_q|$ parametrized by $U$. Translation
by a fixed $U(t)$ changes the integral of any test of sup norm at most one on this normalized interval by
at most $2\min(1,|t|e^{-j}/|I_q|)$. Integrating and sending $j\to\infty$ gives $U$-invariance. The
argument applies to each root in each factor. These root groups generate $G_k$, proving the proposition.
\end{proof}

\subsection{The row criterion}\label{v:row}
We now pass from invariance under $G_k$ to invariance under integral
changes of frame. The root group of Section~\ref{v:direct}
will no longer be used. For the rest of this section $U=k_\infty^n/\sigma P$
denotes the reference torus. The identification of $X_{P,r}$ with the
quotient of $G_k\times U^r$ by
\[
            (g,z)\cdot\gamma=(g\gamma,\gamma^{-1}z),
                     \qquad \gamma\in\Gamma_P ,
\]
is given by $(g,z)\mapsto(g\sigma P,gz)$.

\begin{lem}\label{v5:suspension}
Consider the quotient map $G_k\times U^r\to X_{P,r}$ just defined.
\begin{enumerate}
\item The $G_k$-invariant probabilities on $X_{P,r}$ correspond bijectively to the
$\Gamma_P$-invariant probabilities on $U^r$.
\item This correspondence commutes with integral row projections.
\end{enumerate}
\end{lem}
\begin{proof}
\textup{(i)} Lift a $G_k$-invariant probability by counting preimages under the quotient map. For
any Borel subset of $U^r$ the resulting measure in the first variable is left invariant and locally
finite, hence a multiple of Haar measure. Normalizing $G_k/\Gamma_P$ to have volume one gives a product
with a probability $\nu$, invariant under the deck action on the fiber. Conversely each such $\nu$
descends with Haar measure to an invariant probability.

\proofpart{ii} Each integral row map $U^r\to U$ is $\Gamma_P$-equivariant. Applying it
to the second factor of the product therefore commutes with descent to the quotient.
\end{proof}

\begin{lem}\label{v:rowlemma}
A $\Gamma_P$-invariant probability $\nu$ on $U^r$ is Haar if and only if
\[
             \nu\{z:\bm\cdot z=0\}=0
                      \qquad (0\ne\bm\in\ok^r).
\]
\end{lem}
\begin{proof}
Necessity follows by surjectivity of every nonzero row. For the converse write $P=\bigoplus_{j=1}^n P_j$
and $z=(z_j)_j$ with $z_j\in(k_\infty/\sigma P_j)^r$. Put $I_j=\DDk^{-1}P_j^{-1}$, so that characters of
$U^r$ have coordinate frequencies in $I_j^r$ under the trace pairing. Fix a character with a nonzero
frequency $\bm$ in coordinate $a$. For each $j\ne a$ apply the shears adding $u z_j$ to $z_a$,
$u\in P_aP_j^{-1}$. Average independently over increasing boxes in integral bases of these ideals. The
new factors are ordinary character averages on free abelian groups. By orthogonality and bounded
convergence the Fourier coefficient receives a contribution only from
\[
   \bm\cdot z_j\in \sigma(\DDk^{-1} P_a^{-1}P_j)
                   \qquad(j\ne a)
\]
where we may take any lifts of the $z_j$. Indeed the right side is the trace dual of the ideal of available shears.

Choose a positive integer $h$ with $hI_a\subset\ok$ and let $\eta$ be the pushforward of the full measure
$\nu$ by the row $h\bm$. On the set singled out above, $h\bm\cdot z$ lies in the $a$-th coordinate torus
$U_a\subset U$ because $hI_a P_j\subset P_j$. We show that $\eta(U_a)=0$.

Indeed $\eta$ is $\Gamma_P$-invariant by equivariance of the row, and gives no mass to torsion by the
hypothesis for all positive multiples of $h\bm$. Fix $j\ne a$. The opposite shears adding $u z_a$ to
$z_j$, with $u\in P_jP_a^{-1}$, give infinitely many images of $U_a$ of equal measure. Two distinct
images meet only in torsion since the difference of the two slopes induces an isogeny from the $a$-th to
the $j$-th coordinate torus. Finiteness forces $\eta(U_a)=0$. Thus the set contributing to the Fourier
coefficient is $\nu$-null. The same argument applies to any one frequency for which the projection by
$h\bm$ gives zero mass to torsion. Applying it to all nonconstant characters proves the lemma.
\end{proof}

\subsection{The finite-orbit comparison}\label{v:liftproof}
We first treat tuples satisfying \eqref{v:tors}. For arbitrary
tuples the comparison reduces to identifying the joint distribution
of the rows of bounded order and controlling all other rows.

\begin{proof}[Proof of Theorem~\ref{v:lift}]
The projection to the base is a locally trivial bundle with compact fiber,
hence proper. The assumed convergence on the base therefore gives tightness
for every sequence of tuples. Every subsequential limit is $A_k$-invariant
by Proposition~\ref{v5:normal} \textup{(iii)} and projects to $m_{P,0}$.

Corollary~\ref{v:cusp}~\textup{(ii)} applied to the limiting measure
$m_{P,0}$ gives \eqref{v:logtail}. Thus
Proposition~\ref{v:rootinv} makes every subsequential limit
$G_k$-invariant. By Lemma~\ref{v5:suspension}~\textup{(i)} each such
limit corresponds to a $\Gamma_P$-invariant probability on $U^r$.

\proofpart{i} Necessity follows from
Proposition~\ref{v5:necessary}~\textup{(ii)}. Suppose \eqref{v:tors}
holds, and let $\mu$ be a subsequential limit with fiber law $\nu$.
For each $0\ne\bm\in\ok^r$, the order of $\bm\cdot\bx_i$ tends to
infinity. Corollary~\ref{v:rowlimit}~\textup{(ii)} gives zero
$\mu$-mass to the kernel of this row. As the correspondence in
Lemma~\ref{v5:suspension}~\textup{(ii)} commutes with row projections,
\[
               \nu\{z\in U^r:\bm\cdot z=0\}=0
                         \qquad(0\ne\bm\in\ok^r).
\]
Lemma~\ref{v:rowlemma} implies that $\nu$ is Haar on $U^r$.
Consequently $\mu=m_{P,r}$. Tightness and uniqueness of the limit
prove convergence.

\proofpart{ii}
\emph{The orbit in a frame.}
We no longer impose \eqref{v:tors}. Write $p_i=\vartheta_i^{-1}\bx_i$. In a frame for a sample lattice,
its tuple belongs to the finite orbit of $p_i$ under $\Gamma_P$. In fact take
$\vartheta_{i,t}:P\to M_i(t)$ with the same top exterior power as
$\vartheta_i$, as in Proposition~\ref{v5:normal} \textup{(ii)}.
Let $\operatorname{Aut}^1(\wh P)$ be the subgroup of $\SL_n(\A_{k,f})$
preserving $\wh P$. The finite change of coordinates satisfies
\[
             \vartheta_{i,t}^{-1} t_f\vartheta_i
                         \in\operatorname{Aut}^1(\wh P).
\]
On torsion we use the identification $k^n/P\simeq\A_{k,f}^n/\wh P$
given by the diagonal map and additive approximation. By strong
approximation, $\Gamma_P=\SL_n(k)\cap\operatorname{Aut}^1(\wh P)$
is dense in $\operatorname{Aut}^1(\wh P)$, since the latter is open.
A tuple killed by $b\in\Z_{>0}$ belongs to $(b^{-1}\wh P/\wh P)^r$
and is fixed by the congruence subgroup modulo $b$. Its stabilizer is
therefore open, so its two orbits agree. This argument proves membership
in the orbit without asserting uniformity within it.

\proofstep{The rows that stabilize}
Take any sequence of tuples and pass to joint subsequences of convergence of the packet laws and the
reference laws $\Omega_P(p_i)$. The former limits are $G_k$-invariant by Proposition~\ref{v:rootinv} and
the latter by construction. Write $\nu$ and $\nu'$ for their respective fiber laws. By countability of
$\ok^r$ and finiteness of each set of points of bounded order, we may extract further so that for every
$a\in\ok^r$, either $a\cdot p_i$ is eventually constant or its order tends to infinity. The rows of the
first kind form a saturated submodule $S$. Indeed if $c a\in S$ with $0\ne c\in\ok$,
let $m$ be the eventual order of $ca\cdot p_i$. As $N_{k/\Q}(c)/c\in\ok$,
$m|N_{k/\Q}(c)|$ kills $a\cdot p_i$ for all sufficiently large $i$. The subsequence
dichotomy forces $a\in S$.

On any finite generating set of $S$ the values stabilize together. The resulting joint projection of each
limiting fiber law is supported on the same finite $\Gamma_P$-orbit. This follows because membership in
the corresponding orbit bundle is closed in local frames and holds on every sufficiently late packet and
reference law. Invariance forces the uniform distribution on that orbit.

\proofstep{The rows whose orders tend to infinity}
Fix $a\notin S$. For every $c\in\ok\setminus\{0\}$, saturation gives $ca\notin S$, so
$\ord(ca\cdot p_i)\to\infty$. Part \textup{(i)} therefore gives one-mark Haar convergence for
the packet projection. The reference projection is uniform in each frame on the orbit of
$a\cdot p_i$. Write $\mathfrak f$ for its annihilator. The orbit consists of the points of
exact annihilator $\mathfrak f$ in the subgroup
$U[\mathfrak f]=\{z\in U:\mathfrak f z=0\}\simeq\mathfrak f^{-1}P/P$.
Locally these are primitive columns modulo each prime power, each completable to a determinant-one matrix
in a local basis. Use strong approximation to combine the local actions. By inclusion and exclusion the orbit size is
\[
            (\N\mathfrak f)^n\prod_{v\mid\mathfrak f}(1-(\N v)^{-n})
                  \ge (\N\mathfrak f)^n/\zeta_k(n).
\]
Use the decomposition $P=\bigoplus_j P_j$ of Lemma~\ref{v:rowlemma}.
Under the trace pairing the character group of $U$ is
$P^*=\bigoplus_j\DDk^{-1}P_j^{-1}$. For a fixed nonzero frequency
$m\in P^*$ the unnormalized character sum over this orbit is
\[
        \sum_{\mathfrak d\mid\mathfrak f}
            \mu_{\rm M}(\mathfrak f/\mathfrak d)(\N\mathfrak d)^n
                        \one_{\{m\in\mathfrak d P^*\}}.
\]
Indeed the inner sum over $U[\mathfrak d]$ vanishes unless the character is trivial there. Only finitely
many ideals can occur for fixed $m\ne0$, by a nonzero coordinate. The normalized coefficient is thus
$O_{k,P,m}((\N\mathfrak f)^{-n})$. As the row order tends to infinity so does $\N\mathfrak f$, proving
convergence of these orbit measures to Haar on $U$. Integrating in local frames over the fixed Haar base
gives the same convergence on $X_{P,1}$ by bounded convergence. The row projection is a proper continuous
map of the bundles, since the fibers over the base are compact. Passing to the limit and using the
uniqueness of the fiber law shows that this row projects both $\nu$ and $\nu'$ to Haar on $U$.

\proofstep{Comparison of Fourier coefficients}
To compare all characters of $U^r$, write their coordinate frequencies as $\bm_j\in I_j^r$,
$I_j=\DDk^{-1}P_j^{-1}$. If $\bm_j\notin kS$ for some $j$, clearing denominators gives a row outside $S$.
The proof of Lemma~\ref{v:rowlemma} makes this Fourier coefficient zero for both limiting laws, since
that row has Haar projection. Otherwise each $\bm_j$ belongs to $I_j S$. Indeed the saturated submodule
$S$ has an integral projection onto it since the quotient is projective over the Dedekind ring $\ok$.
Applying this projection to $I_j^r$ gives $I_j S$ and its $k$-linear extension fixes $kS$ pointwise. Expressing each
$\bm_j$ as a sum of generators of $S$ with coefficients in $I_j$ now writes the character as a product of
characters of the generating row projections. Thus it depends only on the restriction to $S$, on which
the two laws agree. All Fourier coefficients coincide, so the two limits agree. A sequence violating
\eqref{v:compareorbit} is consequently impossible.
\end{proof}

\part{Equidistribution on the base}

\section{From the relative packet to the full diagonal action}\label{v:center}
By Theorem~\ref{v:lift}, it remains to prove that \eqref{v:height}
implies $\lambda_{K_i,M_i}\to m_{P,0}$. Throughout Part~3 we assume
\eqref{v:height} and usually suppress the index $i$ in the arithmetic
data. For the original module $M$ the parameters are
\[
 I=RM,\quad q=[I:M],\quad r_0=[R:\mathcal O],\quad
                Q=qH,\qquad \Delta=|\disc\mathcal O|=D r_0^2 .
\]
We shall use Proposition~\ref{v5:indices} \textup{(ii), (iii)} throughout.

The diagonal action on $X_{P,0}$ preserves the determinant in each $k$-block.
To apply measure rigidity we also need the directions that rescale entire
blocks. We add them by averaging over a compact quotient of the center.
Lemma~\ref{v:cover} shows how to recover the original measure from this average.
The main result of the section, Proposition~\ref{v:proper}, reduces convergence
of the average to excluding a countable family of fixed sets.

\subsection{A finite cover and the central average}
From now on in Part~3, we use row lattices and right actions on
\[
       X=\Gamma\backslash G,\qquad
       G=\SL_{\nabs}(\R),\qquad \Gamma=\SL_{\nabs}(\Z).
\]
In particular a lattice $g\sigma P$ in the column convention corresponds,
after normalization, to the row lattice $L_P g^{\mathsf T}$, where
$L_P=b_P^{-1/\nabs}(\sigma P)^{\mathsf T}$. We write $A$ for the positive
diagonal subgroup of $G$. Let $\GL_n^+(\R)$ denote the matrices of positive
determinant and $1_n$ the identity matrix. Put
\[
 H_0=\left\{(g_\tau)\in\prod_\tau\GL_n^+(\R):
                    \prod_\tau\det g_\tau=1\right\},\quad
 Z=\left\{\diag(z_\tau\,1_n)_\tau:z_\tau>0,\ \prod_\tau z_\tau=1\right\}.
\]
Embed the group $U^+$ of totally positive units of $\ok$ in $Z$ by
$u\mapsto\diag(\tau(u)1_n)_\tau$. The product map $A_k\times Z\to A$
is an isomorphism, with central coordinate the positive $n$th root
of the determinant in each block. We let $(a,z_0)$ act on the product
below by $(g\Gamma_P,U^+z)\mapsto(ag\Gamma_P,U^+zz_0)$.

\begin{lem}\label{v:cover}
Put $Y=L_P H_0$ and let $m_Y$ be its invariant probability.
\begin{enumerate}
\item The orbit $Y$ is closed and embedded in $X$.
\item The map
\[
 \begin{aligned}
       X_{P,0}\times(U^+\backslash Z)&\longrightarrow Y,\\
       (g\Gamma_P,U^+z)&\longmapsto L_P g^{\mathsf T}z
 \end{aligned}
\]
is a finite covering. Product Haar probability on the covering space is
$A$-ergodic and projects to $m_Y$.
\item Let $\omega_i$ be the image under this covering of the product of the base packet
with Haar probability on $U^+\backslash Z$. If $\omega_i\to m_Y$, then
$\lambda_{K_i,M_i}\to m_{P,0}$.
\end{enumerate}
\end{lem}
\begin{proof}
\textup{(i)}
Consider a convergent sequence in the orbit and lift locally to bases $g_i\to g$ in $\SL_{\nabs}(\R)$. A
fixed integral generator of $k$ acts through a diagonal $C_0$ separating its embedding blocks. Then
$g_i C_0 g_i^{-1}$ is integral, hence eventually constant. For all large $i,j$ the displacements
$g_i^{-1}g_j$ commute with $C_0$, and being small are in $H_0$. The same holds on passage to the limit.
This also proves the embedded orbit topology in a small chart.

\proofpart{ii}
Factoring $(\det g_\tau)^{1/n}$ out of each block gives $H_0=G_k Z$ and
$A=A_k Z$. The stabilizer of $L_P$ in $H_0$ consists of the $\ok$-automorphisms
of $P$ of totally positive determinant, written in row coordinates. Indeed,
passing to the $k$-span identifies the block action with a $k$-linear map.
Its determinant image is $U^+$, since one free coordinate can be scaled by any
totally positive unit. The subgroup generated by the determinant-one stabilizer
and the central $U^+$ has image $(U^+)^n$ and contains the kernel. Its index is
therefore $[U^+:(U^+)^n]<\infty$.

This subgroup gives the displayed covering, and the product Haar measure
projects to Haar measure by $H_0$-invariance. The quotient $U^+\backslash Z$
is compact by Dirichlet's theorem. An $A$-invariant function upstairs is
independent of the central variable by translation invariance. It is then
constant by the Mautner argument for $A_k$ on $X_{P,0}$.

\proofpart{iii}
The product measures on the covering space are $A$-invariant. Since a finite covering is
proper, convergence downstairs gives tightness upstairs. Every limit upstairs projects to $m_Y$.
On each fiber any conditional probability is bounded by the covering degree times the uniform
probability on the fiber. The latter probabilities are the Haar conditionals by the covering
construction. Hence the limit has a bounded density with respect to Haar. That density is
$A$-invariant, so \textup{(ii)} forces it to be one. Projection to $X_{P,0}$ proves the claim.
\end{proof}

\subsection{Comparison with the absolute full packet}
Call $\omega_i$ the centrally averaged, or saturated, packet measure.
We compare it with the full packet, which allows every determinant component.
Recall that $C_K^1$ is the group of idele classes of absolute module one.
The real scales $b_P^{-1/\nabs}c_j$ have product of absolute values
$1/(Q\N I)$. For a representative $s=(s_\infty,s_f)$ in $C_K^1$ the
corresponding row lattice consists of the vectors
\[
               (b_P^{-1/\nabs}c_j\sigma_j w/s_{\infty,j})_j,
                  \qquad w\in K\cap s_f\wh M .
\]
At the finite places the stabilizer of $M$ is
$U_M=\prod_v\mathcal O_v^\times$. View $Z$ as a subgroup at infinity and put
$B_M=[T] Z U_M$ inside $C_K^1$.

\begin{lem}\label{v5:dom}
The saturated measure $\omega_i$ of Lemma~\ref{v:cover} is related to the full packet as follows.
\begin{enumerate}
\item The subgroup $B_M$ is compact and satisfies
\begin{equation}\label{domination}
               [C_K^1:[T] Z U_M]\le \Delta^{o(1)}.
\end{equation}
\item The pushforward of Haar probability on $B_M$ is $\omega_i$. The integral of any
nonnegative $U_M$-invariant count on this subgroup is at most $\Delta^{o(1)}$ times its integral
against Haar probability on $C_K^1$.
\end{enumerate}
\end{lem}
\begin{proof}
\textup{(i)} The group $B_M$ is compact since $U^+$ in $Z$ maps into $U_M$
modulo rational elements. Let $N:C_K^1\to C_k^1$ be the relative norm. Then
\[
 [C_K^1:B_M]=[N(C_K^1):N(B_M)]\,[\ker N:\ker N\cap B_M].
\]
Since $[T]\subset\ker N\cap B_M$, Lemma~\ref{knot} bounds the second factor by
$|\mathcal K_{K/k}|$. For the first factor use $N(B_M)=N(Z)N(U_M)$.
The group $N(Z)$ is the full group of positive real module-one ideles of $k$ at
infinity, by taking positive $n$-th roots in each block. Quotienting $C_k^1$ by
$N(Z)\widehat\ok^\times$ leaves the narrow class group. Hence the first factor is
at most the narrow class number times $[\widehat\ok^\times:N(U_M)]$.
Off $qD$ the local norm is surjective on units, and at the other places the norm
image contains every scalar $n$-th power. The index at each such place is
bounded in terms of $k,n$, and their number is $o(\log\Delta)$. Lemma~\ref{knot} \textup{(i)}
therefore gives \eqref{domination}.

\proofpart{ii}
The group $U_M$ fixes the lattice. Averaging over $Z$ modulo $U^+$ and over $[T]$ gives
the image of Haar probability on $B_M$, since representatives of $U^+$ act through $U_M$.
The full Haar integral is the average over the cosets of $B_M$. Retaining only the identity
coset proves the upper bound by \textup{(i)}.
\end{proof}

\subsection{Consequences of the vector count}
The first three bounds below control limiting measures. The last will be
used before passage to the limit in Section~\ref{v:tubes}.

Here and in Section~\ref{v:tubes} the letter $p$ denotes a rational
prime. We collect all factors
above $p$ by writing $K_p=K\otimes_\Q\Q_p$, $R_p=R\otimes_\Z\Z_p$
and $J_p=J\otimes_\Z\Z_p$ for a full lattice $J\subset K$. Choose
$\beta_p=(\beta_v)_{v\mid p}$ from the local generators in
Section~\ref{v:first} with $J=M$, so $I_p=\beta_pR_p$.
Let $S_0$ be the rational primes dividing $qD$.
For the representative $s$ above write $s_p=(s_v)_{v\mid p}$.
For a nonzero vector with label $w$ at this parameter set
\[
 \mathcal A_p(w,s)=v_p\big(N_{K/\Q}(w/(s_p\beta_p))\big),\qquad
                 A_{\rm exc}(w,s)=\prod_{p\in S_0}p^{\mathcal A_p(w,s)} .
\]
Here $v_p$ is normalized by $v_p(p)=1$. Write $\lambda_1$ for the length of
a shortest nonzero vector. Fix a smooth metric on $G$ and denote the ball
of radius $r$ about its identity by $B(r)$.

\begin{prop}\label{v5:limits}
Under \eqref{v:height} the following bounds hold.
\begin{enumerate}
\item We have $\omega_i\{\lambda_1<r\}\ll_{k,n}r^{d_0/7}$ for $0<r\le1$. The measures are
tight and each limit $\omega$ is an $A$-invariant probability on $Y$.
\item For nonnegative $\phi\in C_c(\R^{\nabs})$, each limit satisfies
\[
 \int\sum_{0\ne v\in L}\phi(v)\,d\omega(L)\le C_{k,n}\int\phi .
\]
\item For each compact $\Omega\subset X$ and all sufficiently small $r$,
\begin{equation}\label{v:ball}
              \omega(xB(r))\ll_\Omega r^{\nabs}\qquad(x\in\Omega).
\end{equation}
\item On the parameter space of $\omega_i$ the expected sum of $A_{\rm exc}(w,s)^{1/(2n)}$ over nonzero
vectors in a fixed ball is at most $\Delta^{o(1)}$. The sum is unchanged by $U_M$.
\end{enumerate}
\end{prop}
\begin{proof}
\textup{(i)} Under \eqref{v:height}, Proposition~\ref{v5:indices} \textup{(ii), (iii)}
gives $\Delta\to\infty$ and $\Delta^{1/(2(n-1))}\le Q\le\Delta^{1/2}$. In particular $Q\to\infty$.
Apply Proposition~\ref{pos} \textup{(iii)} to $J=M$ after inverting the torus
parameter. Central rescaling preserves the product of the absolute scales. Thus the bound holds
uniformly before the central average. Mahler's criterion gives tightness. The support and
invariance assertions follow from Lemma~\ref{v:cover} and $A$-invariance of the product laws.

\proofpart{ii}
For $\phi\ge0$ as in the statement write $F_\phi(L)=\sum_{0\ne v\in L}\phi(v)$.
This function is continuous, since in a neighborhood of any fixed lattice
only finitely many vectors in a local frame can meet the support of $\phi$.
For $B>0$, weak convergence and Proposition~\ref{pos} \textup{(i)} give
\[
 \int\min(F_\phi,B)\,d\omega
    =\lim_i\int\min(F_\phi,B)\,d\omega_i
    \le C_{k,n}\int\phi
\]
along the chosen subsequence, using the same uniformity in the central
scales as in part \textup{(i)}. Let $B\to\infty$ by monotone convergence.

\proofpart{iii}
For $x\in\Omega$, choose a nonzero vector of $x$ of uniformly bounded length. Every lattice in
$xB(r)$ contains the translate of this vector within distance $O_\Omega(r)$ of it. Use a smooth
majorant of this Euclidean ball of integral $O_\Omega(r^{\nabs})$ in part \textup{(ii)}.

\proofpart{iv}
Take $S$ to be all places of $k$ over $S_0$. Their product of norms is
at most $(qD)^{d_0}\le Q^{2d_0}$. For each $p\in S_0$ we have
\[
 \mathcal A_p(w,s)
  =\sum_{v\mid p} [\ok/v:\F_p]\,
            v\bigl(N_{K/k}(w/(s_v\beta_v))\bigr).
\]
Thus $A_{\rm exc}(w,s)=\N\sA(s_f^{-1}w)\ge1$. Inverting the torus
parameter as in part \textup{(i)}, Proposition~\ref{pos} \textup{(iv)}
bounds even the sum with exponent $1/n$. Each element of $U_M$ and
its inverse are locally integral, so it preserves the finite lattice
and all the valuations.
\end{proof}

\subsection{Covering a family of orbit segments}\label{v:subdivide}
We shall use the same covering argument here and in Section~\ref{v:active}.
Write $\mathfrak a=\{b\in\R^{\nabs}:\sum_j b_j=0\}$ and
$a(b)=\diag(e^{b_j})_j$ for $b\in\mathfrak a$. For $r>0$ put
$U(r)=\{h\in G:\|h-1\|_\infty\le r\}$ in the entrywise norm.
Choose initial lifts $g(x)\in G$ of the points $x\in X$ under consideration.
For the flow $x\mapsto xa(sb)$ use the displacements
\[
           h_{xy}(s)=a(-sb)g(x)^{-1}g(y)a(sb).
\]
They send $x a(sb)$ to $y a(sb)$ at time $s$ and satisfy the cocycle identity in $x,y$. They are never
reset when the orbit leaves a compact set.

\begin{lem}\label{v5:meshcover}
There is a constant $r_{\rm loc}(\nabs)>0$ with the following property.
Suppose all the displacements $h_{xy}(s)$ in a set lie in $U(r)$ with
$0<r\le r_{\rm loc}(\nabs)$. For any $L>0$ we may
subdivide into at most
\[
                  C_{\nabs}\exp(C_{\nabs} L\|b\|_\infty)
\]
sets so that all displacements in each stay in $U(r)$ during $[s,s+L]$.
\end{lem}
\begin{proof}
Choose a reference point
$x_0$ and mesh the entries of $h_{x_0 x}(s)$ at scale $c_{\nabs} r e^{-2L\|b\|_\infty}$. In one mesh box,
subtracting the matrices and then multiplying by a bounded inverse gives the desired estimate after
conjugation. In particular the number of choices is independent of $r$ and of the distance into the cusp.
\end{proof}

\subsection{Homogeneous components and their stabilizers}\label{v:pieces}
Central units of $k$ fix every point of $Y$. To detect an obstruction to
equidistribution inside $Y$ we must find a stabilizer that acts nontrivially
within a $k$-block.
\begin{prop}\label{v:proper}
Let $\omega$ be a limit in Proposition~\ref{v5:limits}.
\begin{enumerate}
\item
Almost every $A$-ergodic component of $\omega$ is homogeneous on a connected block diagonal orbit in $Y$.
\item
If such a component is not $m_Y$, it is supported on $\Fix(a)=\{x:xa=x\}$ for a positive diagonal
$a\in A$ with algebraic entries that is not scalar in at least one $k$-embedding block. In particular the
exceptional components are carried by a countable union of these fixed~sets.
\end{enumerate}
\end{prop}

We first prove the entropy statement needed for measure rigidity. For
$b\in\mathfrak a$, call $b$ regular when its entries are pairwise distinct.

\begin{lem}\label{base:positive}
Let $\omega$ be as in Proposition~\ref{v5:limits}, fix a regular $b$, and let
$S_b$ be the map $x\mapsto xa(b)$.
\begin{enumerate}
\item Every $S_b$-invariant probability $\nu\le C\omega$ for some finite $C$
has positive entropy for $S_b$.
\item Almost every $A$-ergodic component of $\omega$ has positive entropy for $S_b$.
\end{enumerate}
\end{lem}
\begin{proof}
\textup{(i)} Put $\eta=\min_{j\ne k}|b_j-b_k|>0$. We deduce positive entropy
from \eqref{v:ball}. Compare the criterion for dynamical balls in
\cite[Corollary 3.3]{ELMVsep}. A finite partition records the part
of the orbit in a compact set. Lemma~\ref{v5:meshcover} supplies the extra
subdivisions needed during excursions.

Let $B_*$ be the bound in Lemma~\ref{v5:meshcover} for $L=1$, and take $0<\theta<1$ such that
$2\theta\log B_*<\eta/2$. Choose a compact set $\Omega$ of $\nu$-mass greater than $1-\theta/10$. In this
order of choices, fix $0<r\le r_{\rm loc}(\nabs)$ sufficiently small for uniqueness on $\Omega$ of a relative displacement in
$U(e^{2\|b\|_\infty}r)$, by compactness and discreteness of the stabilizers. Partition $\Omega$ into
finitely many Borel sets, each using a local lift with all pairwise displacements in $U(r)$. Give the
complement a single further symbol. Denote this finite partition by $\cP$.

The name of a point is the sequence of its $\cP$-symbols at times $0,\ldots,2t$.
By stationarity and Markov's inequality a set of mass at
least $1/2$ starts in $\Omega$, is in $\Omega$ at the midpoint, and uses the complement symbol at most
$2\theta t$ times, for all large $t$. Fix such a name and follow the displacements determined by the
initial lifts. Suppose at an integer step they all lie in $U(r)$. If the next symbol is in $\Omega$,
after conjugation they lie in $U(e^{2\|b\|_\infty}r)$, hence by uniqueness coincide with the small
displacements of the new symbol and are again in $U(r)$. For a complement symbol subdivide using at most
$B_*$ choices to ensure the same bound. Thus each such name splits into at most $B_*^{2\theta t}$ pieces
with small displacements at all integer times.

At the midpoint, relative to one point in each piece all off-diagonal entries are $O(e^{-\eta t})$ by the
two endpoint constraints. The diagonal entries range near 1 and their product differs from 1 by
$O(e^{-\eta t})$ by the determinant condition. Hence each midpoint piece is covered by
$O(e^{(\nabs-1)\eta t})$ group balls of radius $O(e^{-\eta t})$, with centers in a fixed compact
enlargement of $\Omega$, by meshing $\nabs-1$ diagonal entries. Its measure is
$O_{\Omega,C}(e^{-\eta t})$ by \eqref{v:ball} and invariance. Consequently in the event just chosen each
name has conditional probability $O_{\Omega,C}(e^{-\eta t/2})$. Writing $D_t$ for this event and
$\cP_0^{2t}$ for the name partition, we get
\[
 \mathsf H_\nu(\cP_0^{2t})\ge
 \nu(D_t) \mathsf H_{\nu(\,\cdot\,\mid D_t)}(\cP_0^{2t})
 \ge \tfrac12\big(\eta t/2-O_{\Omega,C}(1)\big).
\]
The first inequality follows by conditioning on the indicator of $D_t$, and the second by the bound on
the largest conditional atom. Dividing by $2t+1$ gives a positive entropy rate.

\proofpart{ii}
A component for the $A$-action need not be ergodic for $S_b$. We show directly
that a positive mass of zero-entropy components would contradict part \textup{(i)}.
Use the ergodic decomposition for the continuous $A$-action on $X$.
The zero entropy condition is measurable by
testing finite partitions from a countable generating algebra. These suffice since approximating a
partition $\cP$ by $\cP'$ costs at most $\mathsf H(\cP\mid\cP')$ in the upper bound for its entropy rate, by the chain rule.

If zero entropy components had positive weight, their normalized mixture $\nu$ would be dominated by a
fixed multiple of $\omega$. For each finite partition and $\epsilon>0$, choose $L$ so the component
average of length-$L$ name entropy is at most $\epsilon L$, by bounded convergence after division by $L$.
Group these components into finitely many classes by their length-$L$ probability vectors, sufficiently
finely that the weighted sum of the class mixture entropies for these names is at most $2\epsilon L$, by
uniform continuity. For $j$ consecutive such blocks, first reveal the class and use subadditivity inside
each invariant class mixture. The resulting upper bound for name entropy under $\nu$ is the entropy of
the class label plus $2j\epsilon L$. Let $j\to\infty$ and then
$\epsilon\to0$. Every finite partition would have zero entropy rate for
$\nu$, contrary to part \textup{(i)}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{v:proper}]
\textup{(i)} Apply Lemma~\ref{base:positive} \textup{(ii)} with one regular
$b$. Since $\nabs\ge3$, \cite[Theorem 1.3]{EKL} applies to almost every
$A$-ergodic component. Inversion identifies our right action on $\Gamma\backslash G$
with the left action by inverses on $G/\Gamma$ and preserves the entropy of
the time-one map. Thus almost every component is homogeneous.

Fix one such component. Its support is a closed finite-volume orbit. In particular,
it can be written as $xL$ for a closed subgroup $L$ of $G$. This
support is contained in $Y$ since $Y$ is closed and $\omega(Y)=1$.
It is $A$-invariant, so its tangent space at $x$ contains all diagonal
directions and is contained in the tangent space of $Y$. The stabilizer
in $G$ is discrete, hence the orbit map identifies these inclusions
with inclusions of Lie algebras. In particular $H_1=L^\circ$ contains
$A$ and lies in $H_0$. Each $H_1$-orbit in $xL$ is open and $A$-invariant.
It has positive measure since $xL$ is the support. Ergodicity therefore gives $xL=xH_1$.
The Lie algebra is the diagonal algebra together with a set of root spaces. The directed graph
of the roots is transitive by brackets. Unimodularity, forced by finite volume, balances incoming and
outgoing degrees at each vertex by taking the trace of the adjoint action of every trace-zero diagonal.
Applying balance to a source component and then deleting it successively shows that no edge joins
different strongly connected components. Thus $H_1$ is the connected block diagonal group for a
refinement of the $k$-blocks.

\proofpart{ii}
\emph{The commutant of the stabilizer.}
Let $\Lambda=\operatorname{Stab}_{H_1}(x)$. Its commutant is exactly the algebra of
scalars on these refined blocks. For any commuting matrix its orbit under conjugation carries a finite
invariant probability, pushed from $\Lambda\backslash H_1$ by inverse conjugation. Recurrence for a
regular diagonal forces this measure to be supported on diagonal matrices, since every off-diagonal entry
grows or shrinks exponentially. The image point itself lies in the support. Conjugating by within-block
root groups forces equality within each block. The reverse inclusion is immediate.

\proofstep{The rational algebra}
The commutant is defined over the rational structure given by the lattice $x$, since the commutation
equations have rational coefficients in that frame. Its rational algebra is a field $E$. Indeed it is
reduced and commutative, and a nontrivial rational idempotent would select a proper set of blocks on
whose rational subspace $\Lambda$ has determinant of absolute value one, by preserving its lattice. The
absolute determinant on that subspace would therefore descend to a map from $\Lambda\backslash H_1$ to
$\R_{>0}$. Its restriction to $A$ is surjective, since one can expand a coordinate of the selected blocks
and contract a coordinate outside them. Pushing forward the invariant probability would give a
translation-invariant probability on $\R_{>0}$, which is impossible. Since $E\otimes_\Q\R$ is the algebra
of the real block scalars, $E$ is totally real and its degree equals the number of blocks. It contains
$k$ since $k$ acts rationally on $x$ and commutes with $H_0$.

If $E=k$ the blocks are exactly the prescribed $k$-blocks, hence $H_1=H_0$ and the measure is $m_Y$.
Otherwise the order in $E$ preserving $x$ has a totally positive unit outside $k$ by the rank inequality.
Its matrix $a$ is in $A$, central in $H_1$ and stabilizes $x$, so fixes the whole orbit. It cannot be
scalar on each $k$-block, since the rational points in the real span of $k$ inside $E\otimes_\Q\R$ are
precisely $k$. The ordered coordinates of $a$ are algebraic, proving countability.
\end{proof}

\begin{cor}\label{v:prime}
If $n\ge3$ is prime, then $\lambda_{K_i,M_i,\bx_i}\to m_{P,r}$ if and only if $\Delta_i\to\infty$ and
\eqref{v:tors} holds.
\end{cor}
\begin{proof}
In prime degree, Proposition~\ref{v5:indices} \textup{(iii)} gives the equivalence of
\eqref{v:height} with $\Delta_i\to\infty$. Necessity follows from Proposition~\ref{v5:necessary}.
For sufficiency, pass to a limit using Proposition~\ref{v5:limits} \textup{(i)} and consider
the field $E$ constructed in the proof of Proposition~\ref{v:proper} \textup{(ii)}. The rational
span of the lattice is a vector space over $E$, so $[E:k]$ divides $n$. If $E\ne k$ then $[E:\Q]=\nabs$.
All refined blocks are singletons, and $H_1=A$. Translations on its finite-volume quotient have zero
entropy, contradicting the entropy bound. Thus almost every component is $m_Y$. The finite covering of
Lemma~\ref{v:cover} \textup{(iii)} gives convergence on the base, and
Theorem~\ref{v:lift} \textup{(i)} gives the assertion for the tuple.
\end{proof}

\section{Short multipliers and the mass of diagonal tubes}\label{v:tubes}
Fix a subsequence along which $\omega_i$ converges weakly to $\omega$.
We denote weak convergence by $\Rightarrow$. The ball estimate
\eqref{v:ball} controls the limiting measure. To exclude mass on
diagonal fixed sets, we also need estimates for $\omega_i$ on
neighborhoods that shrink with $i$. Proposition~\ref{tubes} gives
such an estimate for neighborhoods defined by restrictions on
specified matrix entries.

\subsection{The field generated by short multipliers}
The relevant entries depend on a partition of the real embeddings. The
partition will be fixed after passing to a subsequence, although the field
that defines it may vary. In subscripts for matrix entries we also use
$j,k$ for embedding~indices.

\Needspace{11\baselineskip}
\begin{lem}\label{slow}
After extraction there are intermediate fields $k\subseteq F\subsetneq K$ with $d=[F:\Q]$ and
$m=[K:F]\ge2$ fixed, and a constant $\gamma>0$, with the following properties.
\begin{enumerate}
\item Every multiplier outside $F$ satisfies
\begin{equation}\label{shortorder}
 \alpha'\in\mathcal O\setminus F\ \Longrightarrow\
                     \|\sigma\alpha'\|\ge\Delta^\gamma .
\end{equation}
\item
The order $\mathcal O\cap F$ has discriminant $\Delta^{o(1)}$ and contains a primitive generator $\alpha$
of $F/\Q$ with $\|\sigma\alpha\|=\Delta^{o(1)}$.
\item The blocks of embeddings agreeing on $F$ have size $m$ and do not depend on the sequence~index.
\end{enumerate}
\end{lem}
\begin{proof}
\textup{(i)}
Take limits of the logarithms of the successive minima of $\sigma\mathcal O$ divided by $\log\Delta$.
They are nonnegative by the norm bound and their sum is $1/2$ by Minkowski's second theorem. Say the
first $d$ limits vanish. Choose $d$ independent elements of lengths $\Delta^{o(1)}$ realizing these
minima. Their rational span contains the fixed integral basis of $k$ and is closed under products since
the products still have length $\Delta^{o(1)}$ and cannot increase the rank. This gives the field $F$,
and the next minimum gives \eqref{shortorder}. In particular $d<\nabs$, so $F\ne K$.

\proofpart{ii}
The determinant of the chosen elements in the $d$ embeddings of $F$ bounds the covolume of
$\mathcal O\cap F$ from above by $\Delta^{o(1)}$. A bounded integer combination separating the
embeddings exists by avoiding the finitely many equality hyperplanes in a fixed grid larger than
their number in each direction. For $F=\Q$ take $\alpha=1$.

\proofpart{iii}
Each embedding of $F$ has $m$ extensions to $K$. Pass to a subsequence on which the partition of
the ordered embeddings is constant.
\end{proof}

\subsection{Admissible cuts and the tube bound}
Call the classes of embeddings of $K$ with the same restriction to $F$
the \emph{$F$-blocks}. In this and the next sections, a cut $S$ is a nonempty
proper subset of the embedding indices. It is \emph{admissible} if some
$F$-block meets both $S$ and its complement. We say that $j,k$ are across the
cut if exactly one lies in $S$.

Recall the diagonal $a(b)$ for $b\in\mathfrak a$ from
Section~\ref{v:subdivide}. For an identity neighborhood $O\subset G$ we
consider displacements that lie in $O$ after conjugation by both $a(tb)$
and its inverse. We call the resulting neighborhood of $x$ a tube.
\begin{prop}\label{tubes}
Use the fields and the partition of Lemma~\ref{slow}.
\begin{enumerate}
\item There is a constant $c_*>0$ such that for each compact $\Omega\subset X$
there is an identity neighborhood $O$ with the following property.
Uniformly for $x\in\Omega$, admissible cuts $S$ and $b\in\mathfrak a$ with
$|b_j-b_k|\ge1$ across the cut, we have
\begin{equation}\label{goodtube}
 \omega_i\big(x(a(tb)Oa(-tb)\cap a(-tb)Oa(tb))\big)
              \ll e^{-t}\Delta^{o(1)},\qquad 0\le t\le c_*\log\Delta .
\end{equation}
\item
One can choose $T_-\to\infty$, $T_+/T_-\to\infty$, $T_+=o(\log\Delta)$, with
$\log(2+\|\sigma\alpha\|)=o(T_-)$, independently of the compact set. For each fixed compact
set the left side of \eqref{goodtube} is at most $e^{-t/3}$ throughout $T_-\le t\le T_+$
for all sufficiently large $i$, using the neighborhood $O$ of part \textup{(i)}.
\end{enumerate}
\end{prop}

The proof has three steps. A vector and a dual vector turn the matrix
constraint into a thin interval for a partial trace. A Fourier estimate
bounds the number of possible products. Unfolding in the ordinary vector
then gives the measure bound.

\subsection{A partial trace from a pair of vectors}
For a cut $S$ let $P_S$ be the diagonal matrix with entries $1$ on $S$
and $0$ on its complement. We fix $b$ as in Proposition~\ref{tubes}
\textup{(i)}.
\begin{lem}\label{v5:cutpair}
For a compact set of centers in Proposition~\ref{tubes}, choose the identity neighborhood $O$
sufficiently small. Each center $x$ admits a lattice vector $v_0$ and a dual vector $y_0$ such that
every packet point $xh$ in the tube gives an ordinary vector $v=v_0h$ and a dual vector
$y=y_0h^{-\mathsf T}$ in fixed bounded boxes away from the coordinate planes. Their componentwise
product is $\sigma z$ for some $z\in\mathcal O^\vee$ and satisfies, with $P_S$ the coordinate projector,
\[
 \sum_{j\in S}v_jy_j=v_0 hP_Sh^{-1}y_0^{\mathsf T}
                  =v_0P_S y_0^{\mathsf T}+O(e^{-t}).
\]
\end{lem}
\begin{proof}
A full lattice is Zariski dense, so one can choose both vectors off all coordinate planes.
Continue them in local frames and take a finite subcover of the compact set of centers.
For each entry across the cut the two conjugations in \eqref{goodtube} bound $|h_{jk}|$ by
$O(e^{-t|b_j-b_k|})=O(e^{-t})$ in either direction across the cut.
The smaller of the two conjugation bounds also controls every entry
of $h-1$ by the size of $O$. Thus $h$ and $h^{-1}$ are uniformly close
to the identity. The commutator $hP_S-P_Sh$ is supported on entries
across the cut, so the identity
$hP_Sh^{-1}-P_S=(hP_S-P_Sh)h^{-1}$ proves the error bound.

At a packet point with parameter $t'$, the pair corresponds to $w\in M(t')$ and
$\ell\in M(t')^\vee$. The real scales cancel, giving $z=w\ell$. Every $a\in\mathcal O$ preserves
$M(t')$, so $\Tr_{K/\Q}(az)=\Tr_{K/\Q}((aw)\ell)\in\Z$. This proves $z\in\mathcal O^\vee$.
\end{proof}

\subsection{The finite Fourier transforms}
We use the rational primes $p$ and the local data from
Proposition~\ref{v5:limits} \textup{(iv)}. Call $p$ bad if $p\in S_0$
and good otherwise. Put $L_p=\beta_p^{-1}M_p$ and let $N$ denote
the absolute field norm $N_{K/\Q}$ or its extension to $K_p$.
For a prime $\p$ over $p$ write $f_\p$ for its residue degree over
$\F_p$. Use the trace character on $K_p$ and the self-dual additive measure
$dx$. Write $v_p^0=\vol(R_p)=p^{-v_p(D)/2}$ and
$\rho_p=\prod_{\p\mid p}(1-p^{-f_\p})$. The multiplicative Haar measure
giving $R_p^\times$ mass one is
\[
             d^\times x=\frac{dx}{v_p^0\rho_p |N x|_p}.
\]
Here $L_p^\vee$ is the $\Z_p$-trace dual. For $p\in S_0$ and a fixed valuation $k_p\ge0$, define
\[
 f_p(z)=\int_{\substack{x\in L_p\cap K_p^\times\\v_p(Nx)=k_p}}
                          \one_{L_p^\vee}(z/x)\,d^\times x .
\]
For $p\notin S_0$ put $f_p=\one_{R_p^\vee}$. Denote Fourier transform for
the trace pairing by $f_p\mapsto\wh f_p$. For $\xi\in K$ we need two measures
of its denominators, one relative to $M$ and one relative to $R$. Define
\[
  j(\xi)=[M:\{w\in M:\xi w\in M\}],\qquad
  \mathfrak b_K(\xi)=\{x\in R:\xi x\in R\}.
\]

\begin{lem}\label{fourierpair}
For the functions just defined we have
\begin{enumerate}
\item Each $f_p$ is Schwartz--Bruhat. For $p\in S_0$,
\[
 \wh f_p(\xi)=\frac1{v_p^0\rho_p}
     \Pr_{x\in L_p}\{v_p(Nx)=k_p,\ \xi x\in L_p\}.
\]
At $p\notin S_0$, $\wh f_p(\xi)=(v_p^0)^{-1}\one_{R_p}(\xi)$.
\item For $B\ge1$ sum over valuation tuples with $A_{\rm exc}=\prod_{p\in S_0}p^{k_p}\le B$. Then
\begin{equation}\label{fourierbound}
 0\le\sum_{A_{\rm exc}\le B}\prod_p\wh f_p(\xi)\le
      H\left(\prod_{p\in S_0}\rho_p^{-1}\right)
                       \frac{\one_{\N\mathfrak b_K(\xi)\le B}}{j(\xi)},
 \qquad j(\xi)\ge\N\mathfrak b_K(\xi).
\end{equation}
\end{enumerate}
\end{lem}
\begin{proof}
\textup{(i)} The integration domain at $p\in S_0$ is compact open away from zero in each
factor. The lattices $x L_p^\vee$ have a common open sublattice and bounded union, proving
local constancy and compact support.
For $p\in S_0$ substitute $z=xy$ in the inner Fourier integral. The Jacobian $|Nx|_p$ cancels the
corresponding factor in the denominator of $d^\times x$. Integrating in $y$ gives
$\vol(L_p^\vee)\one_{L_p}(\xi x)$, and $\vol(L_p)\vol(L_p^\vee)=1$. At a good prime the formula follows
directly by duality.

\proofpart{ii}
Let $D_p$ be the $p$-part of $\N\mathfrak b_K(\xi)$ and put
\[
         J_p=\{x\in L_p:\xi x\in L_p\}.
\]
Whenever the local event at a bad prime occurs, both $x$ and $\xi x$ are integral, so $D_p\mid p^{k_p}$.
We may assume $\xi$ is integral at every good prime, since otherwise the product of transforms vanishes.
At such primes $L_p=R_p$ and $J_p=L_p$. Thus a nonzero summand requires $\N\mathfrak b_K(\xi)\mid A_{\rm exc}$.
Under the product of the additive probabilities on the $L_p$ for $p\in S_0$, distinct valuation tuples
specify disjoint events. Summing over the tuples and then dropping the restriction on $A_{\rm exc}$ bounds their
total probability by
\[
      \prod_{p\in S_0}[L_p:J_p]^{-1}
      =\prod_p [L_p:J_p]^{-1}=j(\xi)^{-1}.
\]
The last equality follows by localizing the lattice in the definition of $j(\xi)$ and scaling by
$\beta_p^{-1}$. The remaining volume factor is $\prod_p(v_p^0)^{-1}=H$.

To compare the two indices, project $L_p$ onto the product of the field factors where $\xi$ has negative
valuation. Write $L'_p$ for the image lattice and $\xi'$ for the projected multiplier. If there are no
such factors then $D_p=1$. Otherwise the projection sends Haar probability on $L_p$ to Haar probability
on $L'_p$, and the image of $J_p$ is contained in $L'_p\cap(\xi')^{-1}L'_p$. Hence
\[
 [L_p:J_p]^{-1}
 \le \frac{\vol(L'_p\cap(\xi')^{-1}L'_p)}{\vol(L'_p)}
 \le \frac{\vol((\xi')^{-1}L'_p)}{\vol(L'_p)}
 =D_p^{-1}.
\]
The last ratio is the absolute value of the determinant of multiplication by $(\xi')^{-1}$ on the
projected factors. Multiplication over $p$ proves the claim for an arbitrary lattice $L_p$, including
those that do not split over the factors.
\end{proof}

\subsection{Counting products in a thin region}
Fix an admissible cut $S$ and write $c_S$ for its indicator vector in $\R^{\nabs}$. Take
\[
              \lambda=\frac{\gamma}{16(\nabs+1)},\qquad
              B=\Delta^\lambda,\qquad B^{-1}\le\epsilon\le1 .
\]
Fix $C>0$. For $u\in\R$ choose a nonnegative smooth majorant $\Phi$ of
$\|z\|\le C$, $|c_S\cdot z-u|\le\epsilon$. Take a product of a fixed bump
on $c_S^\perp$ and a translated, rescaled bump on the remaining line.
In this subsection the exponent $N$ in Fourier decay estimates is an integer.

\begin{prop}\label{v5:thin}
With the preceding choices, for every admissible cut $S$ and every real $u$,
\begin{equation}\label{thinpoisson}
            \sum_{A_{\rm exc}\le B}\sum_{z\in K}\Phi(\sigma z)\prod_p f_p(z)
                         \ll_{C,{\nabs}} H\epsilon\,\Delta^{o(1)} .
\end{equation}
\end{prop}
\begin{proof}
\proofstep{Passage to the dual sum}
Separation of the two factors, scaling by $\epsilon$ in the $c_S$ direction and rapid decay
of the fixed transforms give, for every fixed $N$,
\[
 |\wh\Phi(\xi)|\ll_{C,N,{\nabs}}\epsilon
     (1+\|\operatorname{proj}_{c_S^\perp}\xi\|
                      +\epsilon\|\xi\|)^{-N}.
\]
The translation by $u$ contributes only a phase, so the bound is uniform in $u$.
Use adelic additive Poisson summation with trace character, so the rational lattice has covolume one. All
the finite transforms are nonnegative. We sum them over the valuation tuples \emph{before} estimating the
frequencies. By Lemma~\ref{fourierpair} \textup{(ii)}, after division by $H\epsilon\prod_{p\in S_0}\rho_p^{-1}$ it
suffices to bound
\[
    \sum_{\substack{\xi\in K\\\N\mathfrak b_K(\xi)\le B}}
      \frac{(1+\|\operatorname{proj}_{c_S^\perp}\sigma\xi\|
                       +\epsilon\|\sigma\xi\|)^{-N}}{j(\xi)} .
\]
The product of the unit losses is $\Delta^{o(1)}$. Take $N=2\nabs+4$.

\proofstep{Frequencies in the intermediate field}
For $\xi\in F$, projection on $c_S^\perp$ has length $\gg_{\nabs}\|\sigma\xi\|$, since $c_S$ is not block
constant and the possible partitions and cuts are finite. Writing $\mathfrak b$ for its
denominator ideal in $\OO_F$, one has $\mathfrak b_K(\xi)=\mathfrak b R$ and
\[
                   j(\xi)\ge(\N\mathfrak b)^m .
\]
The lattice $\mathfrak b^{-1}$ in the $d$ real embeddings has minimum at least $(\N\mathfrak b)^{-1/d}$
in sup norm by the field norm. Packing and dyadic summation therefore bound the sum of the decaying
numerator at a given denominator by $O_{\nabs}(\N\mathfrak b)$. The entire contribution from $F$ is
\[
   \ll_{\nabs}\sum_{\N\mathfrak b\le B}(\N\mathfrak b)^{1-m}
             \ll_{\nabs}(1+\log B)^d .
\]
Indeed $m\ge2$ and the number of ideals of norm $l$ is bounded by the ordinary $d$-fold divisor function.
This estimate is uniform even as $F$ varies.

\proofstep{Frequencies outside the intermediate field}
For $\xi\notin F$ we have $j(\xi)\xi\in\mathcal O$, since the index annihilates the quotient defining it.
Thus $\|\sigma\xi\|\le\Delta^{\gamma/2}$ implies $j(\xi)\ge\Delta^{\gamma/2}$ by \eqref{shortorder}. All
the frequencies under consideration lie in the union of $a^{-1}R$ for integers $1\le a\le B$, taking
$a=\N\mathfrak b_K(\xi)$. A ball of radius $Y\ge1$ contains $O_{\nabs}(B^{\nabs+1}Y^{\nabs})$ such points
by the norm bound and packing. Hence the contribution from $\|\sigma\xi\|\le\Delta^{\gamma/2}$ and from its complement are respectively
\[
 \ll_{\nabs}\Delta^{-\gamma/2} B^{\nabs+1}\epsilon^{-\nabs},
 \qquad
 \ll_{\nabs} B^{\nabs+1}\epsilon^{-N}\Delta^{-(N-{\nabs})\gamma/2}
\]
by dyadic summation. Using $\epsilon^{-1}\le B=\Delta^\lambda$ and $N=2\nabs+4$, the respective exponents
of $\Delta$ are bounded above by
\[
 -\frac{\gamma}{2}+(2\nabs+1)\lambda<-\frac{3\gamma}{8},
 \qquad
 -\frac{(\nabs+4)\gamma}{2}+(3\nabs+5)\lambda<0 .
\]
Both bounds are uniform in the allowed thickness and the translate $u$. This proves \eqref{thinpoisson}.
\end{proof}

\subsection{Unfolding and the choice of time scales}
The product estimate controls pairs after imposing a bound at the
exceptional primes. The moment estimate of Proposition~\ref{v5:limits}
allows us to remove this restriction.

\begin{proof}[Proof of Proposition~\ref{tubes}]
\textup{(i)} \emph{Truncation at the exceptional primes.} Choose the pairs of Lemma~\ref{v5:cutpair} and use $B=\Delta^\lambda$ as in
Proposition~\ref{v5:thin}.
Take $c_*=\lambda/(2n)$. First discard parameters for which an ordinary vector in the fixed ball has
$A_{\rm exc}(w,t')>B$. By Proposition~\ref{v5:limits} \textup{(iv)} and Markov's inequality, their probability is
\[
             \ll B^{-1/(2n)}\Delta^{o(1)}
                    \le e^{-t}\Delta^{o(1)} .
\]
For the remaining parameters, Lemma~\ref{v5:cutpair} supplies nonzero $w,z$ with
$\ell=z/w\in M(t')^\vee$. Sum over all such pairs with $w$ in the specified lattice,
its real vector in the fixed chart box, $A_{\rm exc}(w,t')\le B$, and $\sigma z$ in the bounded box
and cut interval of that lemma. Drop the other archimedean restrictions on $\ell$.

\proofstep{Unfolding the ordinary vector}
The counting function, including the truncation on $w$, is unchanged by
multiplication by $U_M$ in the finite parameter. Such units preserve $M_p$,
its trace dual and the valuations. By \eqref{domination} the saturated average
is therefore bounded by
$\Delta^{o(1)}$ times its full average. In that average, unfold the sum over
$w\in K^\times$ by putting $s=t'/w$. The quotient by $K^\times$ disappears and the
remaining integral is over module-one ideles, with normalization $(H\kappa)^{-1}$.
For each fixed $z$, the finite variable and the two local constraints are
\[
        x=(s_p\beta_p)^{-1}\in L_p,\qquad
        z/x\in L_p^\vee.
\]
Indeed $M(t')_p=t'_p\beta_p L_p$ and duality gives the inverse scalar on
$L_p^\vee$, so the second condition is exactly $z/w\in M(t')_p^\vee$.
Inversion and scaling preserve multiplicative Haar measure. Hence at $S_0$ fixing
the valuation tuple gives precisely the factors $f_p(z)$. The module fixes the
product at infinity. The remaining $\nabs-1$ logarithms have bounded volume since
the ordinary vector ranges in a fixed box avoiding the coordinate planes.

Write $\fd_K$ for the absolute different and $v_\p$ for the integral
valuation at a prime $\p$ of $K$. Since $L_p=R_p$ at a good prime,
the constraints become $0\le v_\p(x)\le v_\p(z\fd_K)$ for each
$\p\mid p$. Each allowed valuation tuple has multiplicative mass one.
In particular $z\in R_p^\vee$ is necessary.
At a bad prime the same two lattice constraints imply $z\in\mathcal O_p^\vee$,
by pairing $a x$ with $z/x$ for all $a\in\mathcal O_p$. Thus for $z\ne0$ the
product of the good-prime multiplicities is at most $\Delta^{o(1)}$ since
$r_0 z\in R^\vee$ and $\N((r_0 z)\fd_K)\ll D r_0^{\nabs}$ on the box. Apply the divisor bound, retaining
just $\one_{R_p^\vee}$ at good places. Indeed $r_0R\subseteq\mathcal O$, so that
$(r_0 z)\fd_K$ is integral and bounds all the good-prime divisor choices.
We may now add $z=0$ in the nonnegative majorant \eqref{thinpoisson}. Use $\epsilon$ a fixed
multiple of $e^{-t}$, taking the trivial bound for bounded times if necessary. Since \eqref{thinpoisson}
already sums over the tuples and $\kappa^{-1}\le\Delta^{o(1)}$, the result is \eqref{goodtube}.
\proofpart{ii} \emph{A common range of times.}
The compact set used in Section~\ref{v:active} will be chosen only after fixing the scales.
Take an increasing compact exhaustion $(\Omega_h)_{h\ge1}$ of $X$ by sets whose interiors cover
$X$. Fix the neighborhood $O_h$ given by part \textup{(i)} for each $\Omega_h$. Write the bound
there as $\exp(-t+E_{i,h})$ with $E_{i,h}\ge0$ independent of $S,b,t$. For each fixed $h$,
$E_{i,h}=o(\log\Delta_i)$, including the constant in the bound. Choose $h_i\to\infty$ so
slowly that $\max_{h\le h_i}E_{i,h}=o(\log\Delta_i)$, and put
\[
 L_i=1+\log(2+\|\sigma\alpha\|)+\max_{h\le h_i}E_{i,h},\qquad
 T_-=(L_i^2\log\Delta_i)^{1/3},\quad T_+=(L_i(\log\Delta_i)^2)^{1/3}.
\]
By Lemma~\ref{slow} \textup{(ii)}, $L_i=o(\log\Delta_i)$. Thus $L_i=o(T_-)$,
$T_-=o(T_+)$ and eventually $T_+<c_*\log\Delta_i$. For any fixed compact set choose
$h$ containing it and keep $O_h$ fixed. Eventually $h\le h_i$, so $-t+E_{i,h}\le-t/3$
throughout the required range.
\end{proof}

\section{Activity in a single root direction}\label{v:plaque}
We work with the $A$-invariant packet measures
$\omega_i\Rightarrow\omega$ and the partition of Lemma~\ref{slow}.
Two distinct indices in the same $F$-block are called \emph{peers}.
Our goal for $m=[K:F]\ge3$ is to find, inside any set of uniformly
positive mass in a compact region, two points separated in a prescribed
root direction between peers. Proposition~\ref{v:separation}
\textup{(ii)} gives the precise statement.

The tube estimate of Proposition~\ref{tubes} controls all entries
across a cut at once. To study one entry at a time we condition on
transverse cells before passing to the limit. For the product structure
of conditional measures along noncommuting foliations of an invariant
system, see Einsiedler and Katok \cite[Theorems 8.4 and 8.5]{EK}.
We distinguish two cases in a root direction. In the inactive case,
two samples with sufficiently close transverse coordinates have small
root displacement. In the active case, a fresh draw in the same cell
is unlikely to have small displacement. Proposition~\ref{v5:restricted}
makes these estimates precise. Sections~\ref{v:product} and~\ref{v:active}
then relate different roots by composition and by the tube estimate.

For $j\ne k$ let $E_{jk}$ be the matrix unit in row $j$, column $k$. Put
\[
 u_{jk}(s)=1+sE_{jk},\qquad U_{jk}=\{u_{jk}(s):s\in\R\},\qquad
 \beta_{jk}(b)=b_k-b_j .
\]
Thus $a(-b)u_{jk}(s)a(b)=u_{jk}(e^{\beta_{jk}(b)}s)$. We also write
$u_\beta,U_\beta$ when $\beta=\beta_{jk}$.

A root chart $C$ has coordinates
\[
       (q,s)\longmapsto \psi_C(q)u_\beta(s),\qquad (q,s)\in Q_0\times B,
\]
where $Q_0\subset\R^p$ is a bounded open box and $B$ a bounded open interval.
We take the parametrization to be a diffeomorphism onto its image
on a neighborhood of the closed box, and choose a smooth lift there
to $G$. We use the same convention for product charts of higher
dimensional unipotent groups.
The coordinate $q$ is transverse to the root orbits. At integer depth
$h\ge0$ partition $Q_0$ by the cubes
\[
       w_C+2^{-h}(z+[0,1)^p),\qquad z\in\Z^p .
\]
The shift $w_C\in[0,1)^p$ may depend on $i$ but is the same at all depths,
so the partitions are nested.

For a transverse cell $Q$ let $C_Q=\{x\in C:q(x)\in Q\}$. The
\emph{record} of $x\in C_Q$ is the probability on $\overline B$ given by
\[
 P^C_{i,h}(x)=(s)_*\frac{\omega_i|_{C_Q}}{\omega_i(C_Q)}
                       \qquad\bigl(\omega_i(C_Q)>0\bigr).
\]
Use an arbitrary fixed probability on null cells, including when
$\omega_i(C)=0$. Let $\operatorname{Prob}(\overline B)$ denote the
space of Borel probabilities on $\overline B$ with the weak topology.
For $P\in\operatorname{Prob}(\overline B)$ write
$P(f)=\int f\,dP$. To \emph{redraw} in this cell, sample
$\tilde x=(\tilde q,\tilde s)$ from $\omega_i|_{C_Q}/\omega_i(C_Q)$
using fresh randomness. We use $\av$ for expectation with respect
to the law specified in each experiment, without normalizing a
restriction unless explicitly stated.

Let $T_-,T_+$ be the bounds from Proposition~\ref{tubes} \textup{(ii)}.
For positive sequences we write $r_i\prec s_i$ if $r_i/s_i\to0$, often
suppressing the index $i$ on the depths.

\subsection{A common choice of depths}
We choose the charts before selecting the two depths. The smaller
depth will be used to compare records, and the larger one to sample
points in the same transverse cell.

\begin{lem}\label{v5:charts}
For each root we may choose charts with the following properties.
\begin{enumerate}
\item The charts form a countable basis and their boundaries are null for $\omega$ and all $\omega_i$.
\item For any integers $a,h\ge1$ the family includes a finite collection with inner boxes of
combined $\omega$-mass greater than $1-2^{-h}$, such that the displacement interval $[-a,a]$
from each inner box stays in a compact subbox of its chart.
\end{enumerate}
\end{lem}
\begin{proof}
\textup{(i)} Take small product charts for the smooth root flow. Shrinking their boxes preserves
the chart property. In each coordinate at most countably many levels
have positive mass for any of our countably many measures. Choose
endpoints outside these levels. For each integer $d\ge1$ we may cover
$X$ by such charts of diameter and root interval length less than $1/d$
in a fixed compatible metric on $X$ and the usual metric on $\R$,
respectively. Taking a countable subcover at each $d$ gives a basis.

\proofpart{ii} Almost every point for $\omega$ has no nonidentity $U_\beta$ period.
Indeed a diagonal element contracting this root would conjugate such a period to
nontrivial periods tending to the identity along recurrent returns to a compact neighborhood,
contradicting local injectivity. At any free point the orbit map on a compact interval is an embedding.
It extends to a product neighborhood by taking a small transverse slice. Otherwise collisions on
successively smaller slices would contradict either injectivity on a slightly larger compact interval or
local injectivity at a limiting point.

For each pair of positive integers $a,h$, add
finitely many charts with inner boxes covering mass greater than $1-2^{-h}$ for $\omega$, such that the
full displacement range $[-a,a]$ from each inner box stays in a compact subbox of its chart. Indeed the
preceding construction gives an open cover of the free points by such inner boxes. Take a countable
subcover and then a finite part. For each $a$ the union over $h$
has full measure. As in \textup{(i)}, choose the boundaries of
the charts and their inner boxes null for $\omega$ and every $\omega_i$.
\end{proof}

Fix the charts of Lemma~\ref{v5:charts} for all roots. In each
chart $C$ take a countable dense family $(f_j)_{j\ge1}$ in the
unit ball of real continuous functions on $\overline B$.
On $\operatorname{Prob}(\overline B)$ use the metric
\[
 d_C(P,P')^2=\sum_{j\ge1}2^{-j}|P(f_j)-P'(f_j)|^2 .
\]
It induces the weak topology by uniform approximation and the
uniform bound on the tail. We use a coarse grid to compare records
of points that may be in different fine cells.

\begin{lem}\label{v5:depth}
One can choose the shifts and two integer depths with
\begin{equation}\label{v:plateau}
                 T_-\prec L_-\prec \ell\prec T_+
\end{equation}
such that the following hold in every fixed chart $C$. Put
$\rho_i=1/L_-$ and let $W_{i,C}$ be the set of points in $C$
within $\rho_i$ mesh units of a wall of the grid at depth $L_-$.
\begin{enumerate}
\item We have
\begin{equation}\label{v:mesh}
 \int_C d_C(P^C_{i,\ell}(x),P^C_{i,L_-}(x))^2\,d\omega_i(x)
                 +\omega_i(W_{i,C})=o(1).
\end{equation}
\item Let $x_i,y_i$ have marginals bounded by $K\omega_i$ for
fixed $K$. On an event $E_i$ suppose that $x_i,y_i\in C$ and
their transverse coordinates differ by at most $\delta_i\rho_i2^{-L_-}$
with $\delta_i\to0$. Then
\[
 \av\!\left[\one_{E_i}d_C(P^C_{i,\ell}(x_i),P^C_{i,\ell}(y_i))\right]=o(1).
\]
This holds also for joint laws of mass at most one.
\end{enumerate}
\end{lem}
\begin{proof}
\textup{(i)} For a fixed shift and a fixed $j$ put
$p_h(x)=P^C_{i,h}(x)(f_j)$. This is the conditional expectation of $f_j(s)$
on the grid at depth $h$. For $d\le e$, nesting gives
\[
 \int_C |p_e-p_d|^2\,d\omega_i
          =\int_C (p_e^2-p_d^2)\,d\omega_i .
\]
Summing over consecutive depth intervals costs at most one since
$|p_h|\le1$. Sum also over $j$ with weights $2^{-j}$. Thus the
sum of the integrated squared distances over these intervals is
at most one for every chart and every shift.

Choose shifts uniformly in $[0,1)^p$ in each chart. Average this
last estimate over shifts and sum over all charts with fixed
positive weights of sum one. Use the endpoints
\[
 h_j=\left\lfloor T_-(T_+/T_-)^{j/M_i}\right\rfloor,\qquad
                       0\le j\le M_i,
\]
where $M_i\to\infty$ and $M_i=o(\log(T_+/T_-))$. Among the
$M_i-2$ interior intervals choose one whose weighted mean cost is
at most $1/(M_i-2)$. Its endpoints $L_-,\ell$ satisfy
\eqref{v:plateau} since the ratio of successive endpoints tends
to infinity.

At depth $L_-$ the expected mass of $W_{i,C}$ is at most
$2p\rho_i$ by uniformity of the shift. Thus the weighted mean
of the full left side of \eqref{v:mesh} tends to zero. Choose
shifts with weighted sum at most twice this mean. Each chart
has a fixed positive weight, so \eqref{v:mesh} follows.

\proofpart{ii}
On $E_i\cap\{x_i\notin W_{i,C}\}$ the two coarse cells agree
for large $i$. The two coarse records are then identical. By
the triangle inequality, the contribution there is bounded by
the sum of the two mean distances from fine to coarse records.
Both are $o(1)$ by Cauchy--Schwarz, marginal domination and
\eqref{v:mesh}. The remaining contribution is at most
$2K\omega_i(W_{i,C})=o(1)$.
\end{proof}

\subsection{A fresh draw in a transverse cell}
For $x\sim\omega_i$ define its state by
\[
       \mathcal Z_i(x)=\bigl(x,(P^C_{i,\ell}(x))_C\bigr).
\]
A chart not containing $x$ contributes an isolated dummy symbol.
Thus the records lie in a countable product of compact metric
spaces. We call a cell at depth $\ell$ a fine cell.

\begin{lem}\label{v5:redraw}
After passage to a subsequence the states converge in law to
$\zeta=(x,(P^C)_C)$ with law $\mathbf P$. Fix a selected chart $C$
and redraw $\tilde x$ in the fine cell of $x$ under $\omega_i|_C$.
\begin{enumerate}
\item The marginal of $\tilde x$ is $\omega_i|_C$. In the limit,
almost surely on $x\in C$, if $P^C$ is a point mass then
$P^C=\delta_{s(x)}$.
\item Let $\Xi_i$ take values in a fixed Polish space and be
recorded before the fresh draw. If $\omega(C)>0$, in every
joint limit of
$(\mathcal Z_i(x),\Xi_i,\tilde s)$ under this restriction,
\[
                  \Law(\tilde s\mid\zeta,\Xi)=P^C .
\]
\end{enumerate}
\end{lem}
\begin{proof}
Tightness gives the subsequence. Since $\omega(\partial C)=0$,
restriction to $C$ commutes with passage to the limit, and the
limiting record is a probability precisely on $x\in C$, up to a
null set.

\proofpart{i}
For each cell $Q$ of positive mass, the restriction to $C_Q$
gives the pair measure
\[
        \frac{\omega_i|_{C_Q}\otimes\omega_i|_{C_Q}}
             {\omega_i(C_Q)} .
\]
Summing gives the claimed marginal. In each cell, both points
have the same record. We will deduce the point mass assertion
from \textup{(ii)}.

\proofpart{ii}
For bounded continuous $H$ and continuous $f$ on $\overline B$,
fresh randomness gives
\[
 \av\!\left[H(\mathcal Z_i(x),\Xi_i) f(\tilde s)\right]
  =\av\!\left[H(\mathcal Z_i(x),\Xi_i) P^C_{i,\ell}(x)(f)\right].
\]
Evaluation at $f$ is continuous on the space of probabilities.
Passing to the limit gives \textup{(ii)}.

To finish \textup{(i)}, assume $\omega(C)>0$ and take $\Xi_i$
constant. The pairs $(P^C,s)$ and $(P^C,\tilde s)$
have the same limiting law by the cell formula and the null chart
boundary. On a point mass record the fresh coordinate is its unique
atom by \textup{(ii)}, so the original coordinate is that atom as well.
\end{proof}

\subsection{Transporting a single draw}
For a chart $C$ write $s_C$ for its interval coordinate and $B_C$
for the interval. A draw made in one chart can be compared with a
record in another chart after applying a diagonal element. We only
need equality of the two records at the output.

\begin{lem}\label{v:motion}
Fix selected charts $D,C$ for a root $\beta$. Suppose $\|b_i\|=o(\ell)$ and
$e^{\beta(b_i)}=c$ is independent of $i$. Take any joint limit
$(\zeta,\zeta')$ of the states at $x$ and $y=xa(b_i)$ for
$x\sim\omega_i$. Denote the limiting base points by $x,y$ and the
records by $P^D,P'^{C}$, respectively. Restrict the pair law to $x\in D$ without
normalizing. It admits an extension by a coordinate $v$ and a state
$\tilde\zeta'$ with base point $\tilde y$ such that
\begin{enumerate}
\item Given the original two states, $v$ has law $P^D$. The
marginal of $\tilde\zeta'$ is dominated by $\mathbf P$.
\item On the event
\[
       y\in C,\qquad s_C(y)+c(v-s_D(x))\in B_C ,
\]
we have almost surely
\[
 \tilde y\in C,\qquad
 s_C(\tilde y)=s_C(y)+c(v-s_D(x)),\qquad
 \tilde P'^{C}=P'^{C}.
\]
\end{enumerate}
\end{lem}
\begin{proof}
\textup{(i)} Start with $\omega_i|_D$, redraw $\tilde x$ in the fine
cell of $x$ in $D$, and put $\tilde y=\tilde x a(b_i)$.
Take a further joint limit including $v=s_D(\tilde x)$ and the
state of $\tilde y$. The original pair retains the prescribed
restriction since $\omega(\partial D)=0$. By Lemma~\ref{v5:redraw}
\textup{(i)}, $\tilde x$ has marginal $\omega_i|_D$. Thus the
marginal of $\tilde y$ is at most $\omega_i$, giving tightness
and the claimed domination on states.
If $\omega(D)>0$, Lemma~\ref{v5:redraw}~\textup{(ii)} with the
state of $y$ as auxiliary data gives the law of $v$. Otherwise the
restriction has zero limiting mass.

\proofpart{ii} At the finite stage a displacement from $x$ to
$\tilde x$ is $u_\beta(v-s_D(x))+O_D(2^{-\ell})$ in chart lifts.
Conjugation gives a displacement from $y$ to $\tilde y$ of the form
\[
 u_\beta(c(v-s_D(x)))+O_D(2^{-\ell}e^{O(\|b_i\|)})
       =u_\beta(c(v-s_D(x)))+o(\rho_i2^{-L_-}).
\]
Exhaust the event in \textup{(ii)} by open conditions placing $x,y$
in relatively compact open subboxes of $D,C$ and the predicted
coordinate in a relatively compact open subinterval of $B_C$.
On each such condition the predicted point
$y^*=yu_\beta(c(v-s_D(x)))$ stays in a compact part of $C$.
For all large $i$ the point $\tilde y$ is in $C$ and differs in
chart coordinates from $y^*$ by $o(\rho_i2^{-L_-})$. In particular
its transverse coordinate is that close to the one at $y$.

By Lemma~\ref{v5:depth}~\textup{(ii)}, the integral on this open
condition of the $d_C$-distance between the two output records
tends to zero. The same holds for the distance from $\tilde y$
to $y^*$ in a bounded compatible metric on $X$. Extend $d_C$ by
giving the dummy symbol distance two from every probability.
Extended by zero off the open condition, both tests are nonnegative
and lower semicontinuous. Weak convergence gives zero integral
for each in the limit. Exhausting the event proves~\textup{(ii)}.
\end{proof}

\subsection{Activity and displacements}
Call $\beta$ \emph{active} at $\zeta$ if in some selected chart $D$
of this root containing $x$ we have $P^D\ne\delta_{s_D(x)}$.
Write $a_\beta(\zeta)$ for its indicator. This definition is measurable
since the family is countable. The next proof shows that a record
with an atom at the sampled coordinate rules out activity even in
a different chart.

We shall move a pair of points for times of order $R_i$. The depths $d_i$
and $D_i$ will control the errors in a root coordinate and in the transverse
coordinates, respectively. A shorter motion of length $r_i$ will isolate
one entry of a rectangular matrix. By interpolation between $\log L_-$
and $\log\ell$ choose integer scales with
\begin{equation}\label{v:scales}
       L_-\prec r_i\prec d_i\prec R_i\prec D_i\prec\ell .
\end{equation}
\begin{lem}\label{v5:activity}
For the limiting states and scales above we have
\begin{enumerate}
\item In every selected root chart $C$, almost surely on $\{x\in C\}$, the active case gives
$P^C(\{s\})=0$ and the inactive case gives $P^C=\delta_s$.
\item
We can realize the activities by measurable functions $g_{\beta,i}:X\to\{0,1\}$, also written $g_{jk,i}$
for $\beta=\beta_{jk}$, such that
\begin{align}
  (\mathcal Z_i(x),(g_{\beta,i}(x))_\beta)&\ \Rightarrow\
                  (\zeta,(a_\beta(\zeta))_\beta),\label{v:ind}\\
  \sup_{b\in\ker\beta,\ \|b\|\le CR_i}
   \|g_{\beta,i}(\,\cdot\,a(b))-g_{\beta,i}\|_{L^1(\omega_i)}
                        &\longrightarrow 0\qquad(C<\infty).\label{v:wall}
\end{align}
\end{enumerate}
\end{lem}
\begin{proof}
\textup{(i)} Inactivity gives the point mass by definition. Suppose
there is a positive probability of activity and of an atom at the
sampled coordinate in some chart. By countability there are two
fixed charts $C,D$ for $\beta$ and $\epsilon>0$ such that the
event $E$ defined by the following conditions has probability $p>0$.
\[
 \begin{gathered}
 x\in C\cap D,\qquad
 \operatorname{dist}(s_C(x),\partial B_C)>\epsilon,\qquad
 P^C(\{s_C(x)\})\ge\epsilon,\\
 P^D\{v:|v-s_D(x)|>\epsilon\}\ge\epsilon .
 \end{gathered}
\]
These conditions are Borel by integration of Borel functions
against the records. We impose them only on limiting states.

\proofstep{Returns under contraction}
Fix $b\in\mathfrak a$ with $\beta(b)=-\log 2$. Take a joint
subsequential limit of $(\mathcal Z_i(xa(hb)))_{h\in\Z}$.
Tightness follows from marginal tightness and countability.
The limiting process $(\zeta_h)_{h\in\Z}$ is stationary by diagonal
invariance and has common law $\mathbf P$. For arbitrarily large
positive integers $h$,
\[
         \Pr(\zeta_0\in E,\ \zeta_h\in E)\ge p^2/2 .
\]
Otherwise the second moment of
$N^{-1}\sum_{j=1}^N\one_E(\zeta_j)$ would have upper limit at
most $p^2/2$ by expanding the square, whereas its mean is $p$.

\proofstep{A displaced atom}
Fix such an $h$ with $d_h=2^{-h}\operatorname{diam}B_D<\epsilon$.
Apply Lemma~\ref{v:motion} to $(\zeta_0,\zeta_h)$ with $b_i=hb$.
By its part \textup{(i)}, both visits lie in $E$ and
$|v-s_D(x)|>\epsilon$ on a set of mass at least $\epsilon p^2/2$.
By the margin at $y$ and part \textup{(ii)}, the two records
in $C$ coincide and the displacement satisfies
\[
              0<|s_C(\tilde y)-s_C(y)|\le d_h.
\]
The common record assigns mass at least $\epsilon$ to $s_C(y)$.
Hence its mass in the punctured interval of radius $d_h$ about
$s_C(\tilde y)$ is at least $\epsilon$. The law of $\tilde\zeta'$
is dominated by $\mathbf P$, so
\[
  \epsilon^2p^2/2\le
  \int_{\{x\in C\}} P^C\{v:0<|v-s_C(x)|\le d_h\}\,d\mathbf P(\zeta).
\]
The right side tends to zero by bounded convergence, since the
punctured intervals decrease to the empty set. This proves \textup{(i)}.

\proofpart{ii}
First consider any sequence $b_i\in\ker\beta$ with
$\|b_i\|=o(\ell)$. In every joint limit of the states at $x$ and
$xa(b_i)$ the activities agree. Indeed, if $\beta$ is active at the first state,
choose a witnessing chart $D$. At the second point choose a chart
$C$ whose centered interval contains
$[-\operatorname{diam} B_D,\operatorname{diam} B_D]$, possible
almost surely by Lemma~\ref{v5:charts}~\textup{(ii)}. Work with
each fixed pair of charts in this countable family. If $\beta$ were inactive at
the second state on a set of positive mass with these choices,
Lemma~\ref{v:motion} with $c=1$ would give positive mass to a
translated draw with $s_C(\tilde y)\ne s_C(y)$ and record
$\delta_{s_C(y)}$ at $\tilde y$. By domination,
Lemma~\ref{v5:redraw}~\textup{(i)} forces this record to be
$\delta_{s_C(\tilde y)}$, a contradiction.
Using $-b_i$ interchanges the two states.

For each integer $h\ge1$ approximate every activity set by a $\mathbf P$-continuity set with symmetric
difference of measure at most $2^{-h}$, using regularity and neighborhoods with null boundary. Write
$g^{(h)}_{\beta,i}$ for the indicators pulled back by $\mathcal Z_i$. At fixed $h$ the augmented states
converge in law to the state with these approximate indicators. For each root the upper limit in
\eqref{v:wall} with $g^{(h)}_{\beta,i}$ and $C=h$ is at most $2^{1-h}$. Indeed take translations
approaching the supremum and pass to a joint limit. Both marginals
have law $\mathbf P$, and the preceding argument applies since
$hR_i=o(\ell)$ for fixed $h$. Disagreement of the approximations
costs at most $2^{-h}$ at either end.

Choose increasing $i_h$ such that for $i\ge i_h$ the approximate joint law is within $2^{-h}$ of its
limit in a metric for weak convergence and the wall errors are at most $3\cdot 2^{-h}$ for all roots with
$C=h$. Use level $h$ for $i_h\le i<i_{h+1}$. The limiting approximate indicators converge in probability
to the exact ones under $\mathbf P$. This proves \eqref{v:ind} and \eqref{v:wall} on the same sequence.
\end{proof}

\subsection{Displacements at inactive roots and returns at active roots}
Let $\mathbf P_*$ denote the joint law on the right of \eqref{v:ind}.
For a selected chart $C$ of root $\beta$, let $\mathcal L_i^C(\delta)$ be the mass
of draws with active label one and $|\tilde s-s|\le\delta$. We integrate
the original sample against $\omega_i|_C$ without dividing by $\omega_i(C)$,
so
\[
 \mathcal L_i^C(\delta)=\int_C g_{\beta,i}(x)
 P^C_{i,\ell}(x)\bigl([s(x)-\delta,s(x)+\delta]\bigr)\,d\omega_i(x).
\]

\begin{prop}\label{v5:restricted}
The following estimates concern two different sampling procedures.
\begin{enumerate}
\item For any pair $x_i,y_i$ and event $E_i$ satisfying the marginal and distance hypotheses of
Lemma~\ref{v5:depth} \textup{(ii)},
\begin{equation}\label{v:inactivepair}
  \av\!\left[\one_{E_i}(1-g_{\beta,i}(x_i))
                       |s(y_i)-s(x_i)|^2\right]=o(1).
\end{equation}
\item For a fresh draw in the same fine cell under $\omega_i|_C$,
\begin{equation}\label{v:activestrip}
                   \lim_{\delta\downarrow0}\limsup_i
                   \mathcal L_i^C(\delta)=0 .
\end{equation}
\end{enumerate}
\end{prop}
\begin{proof}
If a finite measure on samples is
bounded by $K\omega_i$ with fixed $K$, its image under the augmented state map is dominated by $K$ times
the unrestricted image. This domination persists in every weak limit, by testing against nonnegative
bounded continuous functions. Almost sure statements about either
state therefore remain valid after restrictions involving both
samples. We apply the fresh draw identity only before any
restriction depending on the new draw.

\proofpart{i}
Take a joint limit of the two augmented states restricted to $E_i$, without normalizing. Tightness
follows from domination, and both points remain in $C$ since its
boundary is null. The records agree by Lemma~\ref{v5:depth}
\textup{(ii)}. On inactivity at the first state the common record
is $\delta_{s(x)}$. By Lemma~\ref{v5:redraw}~\textup{(i)} at the
second state it must also equal $\delta_{s(y)}$. Thus the limiting
integrand vanishes. It is bounded and continuous away from the
chart boundaries, which proves \eqref{v:inactivepair}.

\proofpart{ii}
If $\omega(C)=0$, then $\mathcal L_i^C(\delta)\le\omega_i(C)\to0$.
Otherwise the joint law of the augmented state and the fresh coordinate
under $\omega_i|_C$ converges to
$\mathbf P_*|_{\{x\in C\}}$ followed by a draw from $P^C$, by Lemma~\ref{v5:redraw}
\textup{(ii)} with the activity labels as auxiliary information. We may include
$s(x)$ by continuity inside $C$ and the null boundary condition. For fixed $\delta$ the closed strip
$|\tilde s-s|\le\delta$ with active label one therefore gives
\[
 \limsup_i \mathcal L_i^C(\delta)\le
   \int_{\{x\in C\}} a_\beta(\zeta) P^C([s-\delta,s+\delta])\,d\mathbf P .
\]
By Lemma~\ref{v5:activity} \textup{(i)}, the integrand decreases to zero almost surely as
$\delta\downarrow0$. Bounded convergence proves \eqref{v:activestrip}. This argument does not
require that the root be active almost surely.
\end{proof}

For a cut $S$ call an entry $jk$ \emph{crossing} if $j\in S$ and $k\notin S$.
Let $U_S$ be the group of matrices that agree with the identity outside the
crossing entries. We call its elements rectangular matrices for $S$.
The next lemma reduces a displacement in $U_S$ to a single entry.
\begin{lem}\label{v:rectangular}
Suppose two samples $x_i,y_i$ have laws dominated by a fixed multiple of $\omega_i$ and $y_i=x_i h_i$,
where $h_i$ is within $O(e^{-c_0 d_i})$ of a bounded rectangular matrix for some fixed $c_0>0$. For every
crossing entry $jk$ from $S$ to its complement,
\[
              \av\big[(1-g_{jk,i}(x_i))|(h_i)_{jk}|^2\big]\to0 .
\]
The conclusion also holds for bounded subprobabilities.
\end{lem}
\begin{proof}
Choose $b$ with $b_j=b_k=0$, other entries on $S$ equal to 1 and other entries off $S$ equal to $-1$,
then subtract the mean. Move both samples by $a(r_i b)$. By \eqref{v:wall} the indicator at the first
point changes with probability $o(1)$. The new displacement differs from $u_{jk}((h_i)_{jk})$ by
\[
                O(e^{-r_i}+e^{O(r_i)-c_0d_i})=o(\rho_i2^{-L_-}).
\]
Write $X_i,Y_i$ for the moved points. Their marginals have the same domination bound by invariance. Given
$\epsilon>0$, choose finitely many inner boxes with margin for the whole bounded range of $(h_i)_{jk}$
and missed $\omega$-mass below $\epsilon$. By the null boundaries they miss $O(\epsilon)$ of the first
moved marginal for large $i$. Assign $X_i$ to the first available box. On each such event $Y_i$ belongs
to its extended chart, the transverse error is $o(\rho_i2^{-L_-})$ and
\[
                     s(Y_i)-s(X_i)=(h_i)_{jk}+o(1)
\]
uniformly by the displayed displacement bound. Equation~\eqref{v:inactivepair} makes the contribution
weighted by $1-g_{jk,i}(X_i)$ tend to zero on each event. The missed mass contributes $O(\epsilon)$ by
boundedness. Let $\epsilon$ decrease to zero and use the wall comparison to return to $x_i$.
\end{proof}

\section{Transitivity from successive root displacements}\label{v:product}
We prove transitivity of activity for any three distinct indices,
denoted for now by $1,2,3$. If $13$ is inactive, the displacements of two
samples in a common square satisfy a linear relation up to a small
mean square error. Its coefficient is the $12$ coordinate of the
first sample. We show this for arbitrary couplings with
controlled marginals. A step in direction $12$ followed by a step
in direction $23$ violates the slope condition by the product of
the two step sizes.

\begin{prop}\label{v:three}
For each ordered triple of distinct indices $j,k,h$,
\begin{equation}\label{v:defect}
           \int g_{jk,i}g_{kh,i}(1-g_{jh,i})\,d\omega_i=o(1).
\end{equation}
\end{prop}

\subsection{Two conditional distributions in a square}
Fix an ordered triple as in Proposition~\ref{v:three} and denote its
indices by $1,2,3$ in that order. On the corresponding unipotent
subgroup we use the coordinates
\[
\begin{aligned}
 H(u,v,z)&=1+uE_{12}+vE_{23}+zE_{13},\\
 H(u,v,z)^{-1}H(u',v',z')&=H(u'-u,v'-v,z'-z-u(v'-v)).
\end{aligned}
\]
Let $a_0$ be a positive diagonal of determinant one whose displacement action is
\[
          a_0^{-1} H(u,v,z)a_0=H(u,2v,2z).
\]
For example, take entries $1,1,2$ and all remaining entries one, then
normalize the determinant. In the \emph{unrestricted} experiment choose
$x_0\sim\omega_i$ and, independently, an integer $l$ uniformly from
$[R_i/2,R_i]$. Call $x_0$ the input and $x=x_0a_0^l$ the output.

Fix an input chart $C$ with coordinates $x_0=\psi(q)H(u,v,z)$, bounded
coordinate box, $\omega(C)>0$ and $\omega(\partial C)=0$. Write $\av_C$
for expectation conditional on $x_0\in C$, including the choice of $l$.
Use half-open dyadic cells with the following labels.
\[
 \begin{array}{@{}l@{\quad}ccc@{}}
   \toprule
   \text{Label}&Q&U&B_l\\
   \midrule
   \text{Coordinate}&q&u&(v,z)\\
   \text{Depth}&D_i&d_i&l\\
   \bottomrule
 \end{array}
\]
Fix the shifts before sampling $x_0$ and $l$. In particular the partitions
for $Q,U$ do not vary with $l$. Use one translation for all square grids,
including depths beyond $R_i$, so that $B_{l+j}$ refines $B_l$.

At fixed $l$ call $(Q,B_l)$ the \emph{parent} and $(Q,B_l,U)$ the
\emph{child}. Translate the lower corner of $B_l$ to the origin and
multiply by $2^l$ to obtain $(V,Z)\in[0,1)^2$.

With $x_0,l$ fixed, draw an independent point from the chart law
conditional on its having the same parent as $x_0$. Denote its rescaled
coordinates by $(V',Z')$ and expectation over this draw by $\av_{\rm par}$.
Define the mean square error
\[
  D_{\rm par}(x_0,l)
     =\av_{\rm par}\left[((Z'-Z)-u(V'-V))^2\right],
\]
and define $D_{\rm ch}$ by drawing in the same child instead. Both tests
use the slope $u$ of the original~point.

\begin{lem}\label{square:prediction}
For every deterministic sequence of grid shifts as above,
\begin{equation}\label{v:parentchild}
        \av_C |D_{\rm par}(x_0,l)-D_{\rm ch}(x_0,l)|\longrightarrow0 .
\end{equation}
\end{lem}
\begin{proof}
We compare the information about $U$ at two resolutions. Let
$h_l=\mathsf H(U\mid Q,B_l)$ denote conditional entropy under the
normalized input chart law, using natural logarithms. Fix an integer
$j\ge1$. At a fixed level $l$, write $\pi_{\rm par}$ and
$\pi_{\rm ch}$ for the conditional laws of $B_{l+j}$ given $(Q,B_l)$
and $(Q,B_l,U)$, respectively. Both are evaluated at the labels of the
same input. The mean of their total variation distance
$\frac12\|\pi_{\rm ch}-\pi_{\rm par}\|_1$ is at most
\[
                        \big((h_l-h_{l+j})/2\big)^{1/2}.
\]
Indeed, writing $D(p\|q)=\sum_{a:p_a>0}p_a\log(p_a/q_a)$, the chain rule
and the fact that $B_{l+j}$ determines $B_l$ give
\[
 \av_C[D(\pi_{\rm ch}\|\pi_{\rm par})\mid l]
   =\mathsf H(U\mid Q,B_l)-\mathsf H(U\mid Q,B_l,B_{l+j})
   =h_l-h_{l+j}.
\]
Apply Pinsker's inequality and Cauchy--Schwarz. For finite
probability vectors Pinsker follows by grouping the coordinates where the first probability is larger and
using that binary relative entropy in the first variable has second derivative at least four.

Fix the original point in evaluating the test defining $D_{\rm par}$. As a function of $(V',Z')$ it is
uniformly bounded and Lipschitz on the square, with constants depending only on $C$. Replacing it by one
value per subsquare costs $O_C(2^{-j})$ under either prediction. The difference of the remaining two
means is bounded pointwise by a constant times the total variation distance, even though the test depends
on the original point. Hence
\[
 \av_C\bigl[|D_{\rm par}-D_{\rm ch}|\mid l\bigr]
      \ll_C 2^{-j}+\sqrt{h_l-h_{l+j}} .
\]
Since $0\le h_l\le \mathsf H(U)\ll_C 1+d_i$, summing $h_l-h_{l+j}$ over the time range leaves at most $j$ initial
terms after cancellation. The averaged bound is $O_C(2^{-j}+\sqrt{j(1+d_i)/R_i})$. Take
$j=\lfloor\sqrt{R_i/(1+d_i)}\rfloor$ and use \eqref{v:scales} to obtain \eqref{v:parentchild}.
\end{proof}

\subsection{Successive draws in two root directions}
We first transfer the prediction for a conditionally independent
draw to pairs which may be dependent. We then construct the pair
by composing two root displacements.

\begin{proof}[Proof of Proposition~\ref{v:three}]

\proofstep{The line determined by inactivity of $13$}
For a redraw in the child, take both samples to the output at the same time $l$. Their relative
displacement, using the chart lifts, is
\[
 H\big(u'-u,V'-V,Z'-Z-u(V'-V)\big)
                      +O(2^{-D_i}e^{C_1 R_i})
\]
entrywise. Indeed the transverse error before motion is $O(2^{-D_i})$,
and $2^{-D_i}e^{C_1 R_i}=o(2^{-d_i})$ by \eqref{v:scales}. The first
argument is at most $2^{-d_i}$ in absolute value. Dropping it leaves a
bounded element of $U_{\{1,2\}}$. Given $l$, both inputs have marginal
$\omega_i|_C/\omega_i(C)$, so each output marginal is bounded above by
$2\omega_i/\omega(C)$ for large $i$. Apply Lemma~\ref{v:rectangular}
to the $13$ entry and then integrate out the child redraw. Replacing
that entry by $Z'-Z-u(V'-V)$ costs $o(1)$ in the square, uniformly.
Since $g_{13,i}(x)$ is fixed before the redraw, we obtain
\[
                 \av_C(1-g_{13,i}(x))D_{\rm ch}(x_0,l)=o(1).
\]
Since the weight lies in $[0,1]$, Lemma~\ref{square:prediction} gives
\begin{equation}\label{v:slope}
                 \av_C(1-g_{13,i}(x))D_{\rm par}(x_0,l)=o(1).
\end{equation}

\proofstep{Pairs in the same parent}
Let $\pi_i$ be a subprobability on $(l,x_0,y_0)$ with both inputs
in $C$ and in the same parent. Suppose both marginals $(l,x_0)$
and $(l,y_0)$ are bounded by a fixed multiple of the input chart
law with uniform time. Use $(V_y,Z_y)$ for the rescaled coordinates
of $y_0$. We claim
\begin{equation}\label{v:coupledslope}
 \int (1-g_{13,i}(x))\,|Z_y-Z-u(V_y-V)|^2\,d\pi_i=o(1).
\end{equation}
Partition the unit square into $J^2$ equal squares. Under the
original chart law, given $l$ and the parent, the probability of
landing in a square of conditional mass below $\kappa$ is at most
$J^2\kappa$. The same exceptional set for $y_0$ has $\pi_i$-mass
$O(J^2\kappa)$ by the second marginal bound. Otherwise average
the squared expression over the part of the parent in the square
of $y_0$. Its value at $y_0$ is at most
$\kappa^{-1}D_{\rm par}(x_0,l)+O_C(J^{-1})$ by the uniform
Lipschitz bound. Thus \eqref{v:slope} and the first marginal bound
give an upper limit $O_C(J^2\kappa+J^{-1})$ for the integral,
with the domination constant fixed. Let $\kappa$ tend to zero
and then $J$ to infinity.

\proofstep{Choosing a common parent}
Return to the unrestricted experiment. By diagonal invariance, conditional
on any $l$ the output $x$ has law $\omega_i$. Thus the integral in
\eqref{v:defect} equals the probability of the event
\[
         E_i=\{g_{12,i}(x)=g_{23,i}(x)=1,\quad g_{13,i}(x)=0\}.
\]
Suppose this probability stays bounded below by a positive constant on
a subsequence. We recover the input from the output by $x_0=xa_0^{-l}$.
We now choose the chart and grids for \eqref{v:coupledslope}.

Choose a fixed input chart $C$ with an inner box such that $E_i$ and membership of $x_0$ in the box have
joint probability bounded below on a subsequence. This is possible by tightness and a finite cover by
inner boxes with null limiting boundaries. Fix $\rho>0$ small. Averaging a translation of the transverse
grid and a common translation of all the square grids costs $O(\rho)$ in probability for requiring $x_0$
to be at least $\rho$ mesh units from the walls of $Q$ and $B_l$. The average here includes the
unrestricted random time. For each $i$ fix one pair of translations retaining a positive lower bound.
These choices satisfy the nesting and fixed-label requirements of \eqref{v:parentchild}.

Choose two fixed output charts $C_{12},C_{23}$ from the bases of Lemma~\ref{v5:charts}
with interval lengths less than $\eta$, requiring $x$ to belong to both. Here $\eta>0$
is chosen sufficiently small in terms of the preceding input box and
$\rho$. We can keep a positive lower bound along a subsequence by using finite covers of a compact set of
large mass for the two roots and selecting one pair. Denote the event with all these requirements by
$A_i$. All choices of charts and grids have now been made.

\proofstep{Two successive displacements}
At the output redraw $x'$ from the fine cell of $x$ in $C_{12}$.
Then redraw $x''$ from the fine cell of $x'$ in $C_{23}$, with
fresh randomness. Each kernel acts as the identity outside its
chart and preserves $\omega_i$ by Lemma~\ref{v5:redraw}~\textup{(i)}.
For each fixed $l$ the unrestricted marginals of $x,x',x''$
are therefore all $\omega_i$.

Put $F_i=\{(l,x)\in A_i,\ (l,x')\in A_i\}$.
Given $l$ and the fine cell in $C_{12}$, the two points $x,x'$
are independent with the same conditional law. Outside $C_{12}$
the event is empty. Thus, writing $p_i$ for the conditional
probability of $A_i$ with value zero outside this chart,
\[
                \Pr(F_i)=\av p_i^2\ge\Pr(A_i)^2 .
\]
On $F_i$ let $s$ be the $12$ interval difference from $x$ to $x'$
and $t$ the $23$ interval difference from $x'$ to $x''$.
Both are bounded in absolute value by $\eta$. For $\delta>0$,
\[
 \Pr(F_i\cap\{\min(|s|,|t|)\le\delta\})
       \le\mathcal L_i^{C_{12}}(\delta)+\mathcal L_i^{C_{23}}(\delta).
\]
Indeed, for the first step retain just membership of $x$ in
$C_{12}$ and $g_{12,i}(x)=1$. For the second retain membership
of $x'$ in $C_{23}$ and $g_{23,i}(x')=1$, using its unrestricted
marginal. By \eqref{v:activestrip} we can fix $\delta>0$ so that
\[
            \mathcal A_i=F_i\cap\{|s|>\delta,\ |t|>\delta\}
\]
has probability bounded below along the subsequence.

\proofstep{The product of the step sizes}
On $\mathcal A_i$ the displacement from $x$ to $x''$ is
\[
    u_{12}(s)u_{23}(t)+O(2^{-\ell})
                 =H(s,t,st)+O(2^{-\ell}).
\]
Return to the input by $a_0^{-l}$. The displacement now equals
$H(s,2^{-l}t,2^{-l}st)$ up to
$O(2^{-\ell}e^{O(R_i)})=o(2^{-D_i})$. Right multiplication at
$x_0$ gives the coordinates of $y_0=x''a_0^{-l}$ as
\[
         (q,\ u+s,\ v+2^{-l}t,\ z+2^{-l}(u+s)t)
                           +o(2^{-D_i}).
\]
Here $\eta$ was chosen within the input box margin, with
$\eta<1$ and $\eta(2+\sup_C|u|)<\rho/4$. The coordinate errors
are uniform by smoothness on the compact inner box. The changes
in $q$ and $(v,z)$ are less than $\rho 2^{-D_i}$ and $\rho 2^{-l}$
respectively, so $y_0$ lies in $C$ in the same parent as $x_0$.

Let $\pi_i$ be the image of the restriction to $\mathcal A_i$
under $(l,x,x',x'')\mapsto(l,x_0,y_0)$, without normalizing.
Before restriction, $x_0$ and $y_0$ each have law $\omega_i$
for every $l$, by the marginal identities above and diagonal
invariance. After restriction both points lie in $C$. Hence
both marginals including $l$ are bounded by the product of
uniform time and $\omega_i|_C$. This proves the hypotheses of
\eqref{v:coupledslope} without any independence claim on
$\mathcal A_i$. But $g_{13,i}(x)=0$ there and
\[
                     Z_y-Z-u(V_y-V)=st+o(1)
\]
uniformly on this event, since $2^l o(2^{-D_i})=o(1)$.
The absolute value is at least $\delta^2/2$ for large $i$,
contradicting \eqref{v:coupledslope}.
\end{proof}

\section{Activity along segments and the selected cuts}\label{v:active}
We first show that each admissible cut has a crossing root which
is active on a positive proportion of a long segment. Transitivity then gives
positive length in each prescribed root direction within a block.
A third index in the block allows us to pass from positive length
to full length.

\subsection{Activity across a cut}
Recall that a cut $S$ is admissible if it splits at least one $F$-block.
Use the two-level logarithm $b_S\in\mathfrak a$ given by
\[
                (b_S)_j=|S|/\nabs-\one_{j\in S}.
\]
Write $b=b_S$, $S_t x=xa(tb)$ and
\[
           A_{S,i}(x)=\sum_{j\in S,\ k\notin S}g_{jk,i}(x).
\]
This counts the active labels crossing the cut at $x$. The initial law
$\xi_i$ in the next proposition may concentrate on any set of uniformly
positive $\omega_i$-measure.

\begin{prop}\label{v5:segments}
For every admissible cut $S$, every $\tau>0$ and every sequence of probability measures
$\xi_i\le C\omega_i$ with $C$ fixed,
\begin{equation}\label{segments}
 \liminf_i\frac{1}{R_i}\int_0^{\tau R_i}
      \int A_{S,i}(xa(tb))\,d\xi_i(x)\,dt>0 .
\end{equation}
\end{prop}
\begin{proof}
Suppose the averages in \eqref{segments} tend to zero on a subsequence. We
count sets of orbits that stay close throughout the segment. The
key point is that at a typical block start
two samples from the same part have small displacement. This
allows a single child to carry almost all the mass on average.

\proofstep{Block starts}
Let $C_0 e^{C_1 M}$, with $C_0\ge1$, be the bound in
Lemma~\ref{v5:meshcover} for a block of length $M$ in direction
$b$. Choose $\theta>0$ small and then an integer $M$ large so that
$\theta C_1+\log(2C_0)/M<1/12$. Keep both fixed as $i\to\infty$.
Choose even integers $N_i$ with $T=N_iM\sim\tau R_i$ and
$T\le\tau R_i$. Averaging the
starting time over $[0,M]$ gives
\[
 \frac1M\int_0^M\frac1{N_i}\sum_{j=0}^{N_i-1}
      \int A_{S,i}(S_{jM+u}x)\,d\xi_i(x)\,du=o(1).
\]
Choose $u_i$ for which the inner average is at most this mean
and put $\nu_i=(S_{u_i})_*\xi_i$. Thus the mean activity at the
block starts tends to zero for $\nu_i$. By invariance,
$(S_t)_*\nu_i\le C\omega_i$ for every $t$.

By tightness take a compact set $\Omega$ of mass at least $99/100$
for all these laws. Choose $0<r\le r_{\rm loc}$ with
$U(r)\subset O$ for the neighborhood of Proposition~\ref{tubes}
on $\Omega$. In finitely many bounded frames partition $\Omega$
into $\exp(O_\Omega(d_i))=\exp(o(T))$ Borel sets of lifted diameter
$O_\Omega(2^{-2d_i})$. Retain these initial lifts at all times.
For any two points in one initial set, every noncrossing entry
of $h_{xy}(t)-1$ is $O_\Omega(2^{-2d_i})$ for all $t\ge0$,
since only the crossing entries expand.

\proofstep{One distinguished child}
At the start of each block all pair displacements in a current part
$B$ lie in $U(r)$. This holds initially for large $i$.
Fix $\delta_M>0$ small enough that
\[
 h_1,h_2\in U(\delta_M),\quad 0\le t\le M
 \quad\Longrightarrow\quad
 a(-tb)h_1^{-1}h_2a(tb)\in U(r).
\]
For $t_j=jM$ and $\nu_i(B)>0$, let $\pi_{j,B}$ be the product of
two copies of the normalized restriction of $\nu_i$ to $B$. Put
\[
 p_{j,B}=\pi_{j,B}\{(x,y):h_{xy}(t_j)\notin U(\delta_M)\}.
\]
By averaging choose a center $x_B\in B$ such that the child
$\{y\in B:h_{x_B y}(t_j)\in U(\delta_M)\}$ misses at most
$2p_{j,B}\nu_i(B)$ of the mass of $B$. All displacements in this
child stay in $U(r)$ throughout the block by the cocycle identity.
Subdivide the remainder by Lemma~\ref{v5:meshcover} into at most
$C_0 e^{C_1 M}$ children with the same property. Call these
children exceptional.
Ignore null parts. This constructs the partitions inductively.

\proofstep{Total mass in exceptional children}
After making all subdivisions, form the subprobability on $(j,x,y)$
that gives $\{j\}\times B\times B$ the measure
$\nu_i(B)\pi_{j,B}/N_i$ for each part at the start of block $j$.
At fixed $j$ the sum over $B$ restores the marginal
$\nu_i|_\Omega$ in each coordinate before the time average.
Thus both moved points $S_{t_j}x,S_{t_j}y$ have marginals bounded
by $C\omega_i$, regardless of the preceding subdivisions.

Their displacement $h=h_{xy}(t_j)$ lies in $U(r)$ and differs from
a bounded element of $U_S$ by $O_\Omega(2^{-2d_i})$.
For every crossing entry $ak$, Lemma~\ref{v:rectangular} gives
\[
 \av|h_{ak}|^2
 \le \av[(1-g_{ak,i}(S_{t_j}x))|h_{ak}|^2]
              + r^2\av A_{S,i}(S_{t_j}x)=o(1)
\]
under this subprobability, using the choice of $u_i$ in the last
term. The other entries of $h-1$ are uniformly small. For fixed $M$
we obtain
\begin{equation}\label{v:crossmean}
 \frac1{N_i}\sum_{j,B}\nu_i(B)p_{j,B}
     \le \delta_M^{-2}\av\|h-1\|_\infty^2=o(1).
\end{equation}
By the bound $2p_{j,B}\nu_i(B)$ on exceptional mass, the integral
over $\Omega$ of the fraction of exceptional choices is at most
twice the left side of \eqref{v:crossmean}.

\proofstep{The tube at the midpoint}
For all large $i$ a set of $\nu_i$-mass at least $1/2$ starts
in $\Omega$, has midpoint in $\Omega$ and makes at most
$\theta N_i$ exceptional choices, by Markov's inequality.
Counting the binary patterns and the exceptional children gives
at most
\[
     \exp(o(T))\,2^{N_i}(C_0e^{C_1 M})^{\theta N_i}
                       \le e^{T/12}
\]
final parts meeting this set. In each choose a retained point $x$.
For any other retained point $y$ in the same part, the two conjugates
of $h_{xy}(T/2)$ by $a(\pm(T/2)b)$ are $h_{xy}(0)$ and $h_{xy}(T)$,
both in $U(r)$. Hence $S_{T/2}y$ lies in the tube centered at
$S_{T/2}x\in\Omega$. Since $T_-\prec T/2\prec T_+$, the total
retained mass is at most $Ce^{T/12}e^{-T/6}=o(1)$ by
Proposition~\ref{tubes}~\textup{(ii)} and domination of the midpoint
law. This is a contradiction.
\end{proof}

\subsection{From cuts to directed paths}
To compare activity at different points of the same diagonal orbit,
fix $b_\beta\in\mathfrak a$ with $\beta(b_\beta)=1$ for each root $\beta$.
Using one random $x$ for all the roots, put
\[
              G_{\beta,i}(t)=g_{\beta,i}(xa(R_i t b_\beta)),
                     \qquad x\sim\omega_i.
\]
Write $G_{jk,i}=G_{\beta_{jk},i}$. These are random functions on $\R$
with values in $\{0,1\}$. The next lemma translates the segment estimate
and transitivity into properties of these functions. In part \textup{(ii)}
the defect $\mathcal D_i(R)$ measures the total failure of composition
along paths of length two. Expectations are over $x\sim\omega_i$.

A sequence of nonnegative random variables $Z_i$ is \emph{bounded away from zero in probability}
if for each $\eta>0$ there is $c>0$ such that $\Pr(Z_i<c)<\eta$ for all large $i$.

\Needspace{13\baselineskip}
\begin{lem}\label{v5:cuts}
Let $G_{\beta,i}$ be the functions obtained from a common $x\sim\omega_i$.
\begin{enumerate}
\item For fixed $v\in\mathfrak a$, $\tau>0$ and an admissible cut $S$, the random variable
\begin{equation}\label{cut}
 \sum_{j\in S,k\notin S}\int_0^\tau
             G_{jk,i}(\beta_{jk}(v+t b_S))\,dt
\end{equation}
is bounded away from zero in probability.
\item For $R>0$ let $\mathcal D_i(R)$ be the sum over all ordered triples of distinct indices $j,k,l$ of the
integrals over $[-R,R]^2$ of
\begin{equation}\label{defects}
          G_{jk,i}(s)G_{kl,i}(t)(1-G_{jl,i}(s+t)).
\end{equation}
For every fixed $R>0$, $\av\mathcal D_i(R)=o(1)$.
\end{enumerate}
\end{lem}
\begin{proof}
For $v$ in any fixed bounded subset of $\mathfrak a$, the $L^1(\omega_i)$ error in replacing
$G_{\beta,i}(\beta(v))$ by $g_{\beta,i}(xa(R_i v))$ is uniformly $o(1)$, by \eqref{v:wall} since
$v-\beta(v)b_\beta$ lies on the wall $\ker\beta$.

\proofpart{i} Denote the sum in \eqref{cut} by $Z_i(x)$ and put
\[
  Y_i(x)=\frac1{R_i}\int_0^{\tau R_i}
             A_{S,i}(xa(R_i v)a(t b_S))\,dt .
\]
The uniform wall comparison integrated over $[0,\tau]$ gives $\|Z_i-Y_i\|_{L^1(\omega_i)}=o(1)$. If the
assertion failed, along a subsequence there would be $\epsilon_i\downarrow0$ and $\eta>0$ with
$\omega_i(E_i)\ge\eta$ for $E_i=\{Z_i<\epsilon_i\}$. Push $\omega_i|_{E_i}/\omega_i(E_i)$ forward by
$a(R_i v)$ to obtain $\xi_i\le\eta^{-1}\omega_i$. The expression in \eqref{segments} is then at most
$\epsilon_i+\eta^{-1}\|Z_i-Y_i\|_1$, which tends to zero and contradicts Proposition~\ref{v5:segments}
on this subsequence.

\proofpart{ii} For $(s,t)\in[-R,R]^2$, take the vector with entries $0,s,s+t$ at $j,k,l$
and all other entries zero. Subtract its mean from every entry to obtain $v\in\mathfrak a$.
The three root values are $s,t,s+t$. Replacing the
three labels by their values at $xa(R_i v)$ costs $o(1)$ in mean uniformly on the square, since the
product error is bounded by the sum of the three errors. Invariance and Proposition~\ref{v:three} give the
assertion after integration.
\end{proof}

\begin{lem}\label{v5:paths}
For any distinct peers $j,k$ and bounded open interval $I$ of positive length,
\begin{equation}\label{v:positiveinterval}
                  \int_I G_{jk,i}(t)\,dt
       \quad\text{is bounded away from zero in probability.}
\end{equation}
\end{lem}
\begin{proof}
\proofstep{Finding a directed path}
Choose $v$ and $\rho>0$ so that the closed interval of radius $\nabs\rho$ about $\beta_{jk}(v)$ lies in
$I$. For every root $\beta$ put $I_\beta=(\beta(v)-\rho,\beta(v)+\rho)$. Take $0<\tau<\rho$. Every cut
$S$ with $j\in S$, $k\notin S$ splits their block and is admissible. Its outgoing roots all satisfy
$\beta(b_S)=1$. Thus each term of \eqref{cut} is at most $\int_{I_\beta}G_{\beta,i}$. Given an
exceptional probability $\eta>0$, choose $0<c\le1$ so small that, outside probability $\eta$ for large
$i$, Lemma~\ref{v5:cuts} \textup{(i)} bounds the sums in \eqref{cut} for all these cuts below by $\nabs^2 c$. Draw the edge for
$\beta$ when $\int_{I_\beta}G_{\beta,i}\ge c$. Every such cut then has an outgoing edge. The set
reachable from $j$ must contain $k$, since otherwise that set would have no outgoing edge.

\proofstep{Controlling composition along the path}
Fix a realization with this property. Select a simple path $j=j_0,j_1,\ldots,j_d=k$, possibly leaving the
block. For $1\le h\le d$ write
\[
 \beta_h=\beta_{j_{h-1}j_h},\quad t_h\in I_{\beta_h},\quad
 s_h=\sum_{a=1}^h t_a,\quad
 B_h=G_{\beta_h,i}(t_h),\quad H_h=G_{j j_h,i}(s_h).
\]
We have $s_d\in I$ by telescoping the centers and $d\le\nabs-1$. Since $H_1=B_1$, the first failure of a
composition gives the pointwise inequality
\[
             \prod_{h=1}^d B_h
              \le H_d+\sum_{h=2}^d H_{h-1}B_h(1-H_h).
\]
Integrate over the product of the $d$ intervals. With $t_2,\ldots,t_d$ fixed the integral of $H_d$ in
$t_1$ is bounded by $\int_I G_{jk,i}$. In the $h$-th error term fix all variables except $t_1,t_h$. The
change to $(s_{h-1},t_h)$ has Jacobian one. Since $j,j_{h-1},j_h$ are distinct, the integral
is bounded by $\mathcal D_i(R)$ for fixed $R$ bounding all partial sums and arguments.
Proposition~\ref{v:three} applies to every such triple, including those meeting different blocks.
Each unused variable contributes $2\rho$. Thus
\[
 c^d\le (2\rho)^{d-1}\int_I G_{jk,i}
                +(d-1)(2\rho)^{d-2}\mathcal D_i(R),
\]
with zero error for $d=1$. This deterministic bound is uniform over the finitely many possible paths, so
choosing the path after seeing the labels creates no conditioning cost. We have $c^d\ge c^{\nabs-1}$.
By Lemma~\ref{v5:cuts} \textup{(ii)} and Markov's inequality, the error is at most $c^{\nabs-1}/2$
outside an event of probability at most $\eta$ for all large $i$. The finitely many possible values of
$(2\rho)^{d-1}$ now give a fixed positive lower bound in \eqref{v:positiveinterval} outside probability
$2\eta$.
\end{proof}

\subsection{From positive length to full length}
To propagate activity from a pair of indices we use two successive
translations through a third index. The following lemma is deterministic.
Let $G_{ab,i}\colon\R\to\{0,1\}$ be any measurable functions indexed by
ordered pairs of distinct indices, with $\mathcal D_i(R)$ defined as in
Lemma~\ref{v5:cuts} \textup{(ii)}.

\begin{lem}\label{v:circle}
Fix distinct $j,k,l$ and a bounded open interval $I$. Write $G=G_{jk,i}$ and $J_+=(1,2)$, $J_-=(-2,-1)$.
Suppose for some $0<c\le1$ that
\[
     \int_I G\ge c,\qquad
     \int_{J_\pm}G_{lj,i}\ge c,\qquad \int_{J_\pm}G_{jl,i}\ge c
\]
for both signs. Then for a constant $C_I$ depending only on $I$,
\begin{equation}\label{v:twostep}
             \int_I (1-G)\le C_I c^{-4}\mathcal D_i(C_I/c).
\end{equation}
\end{lem}
\begin{proof}

\proofstep{Finding positive and negative translations with small loss}
Set $M_0=1+\lceil 8/c+\operatorname{diam} I\rceil$ and $R=10+4M_0+2\sup_{t\in I}|t|$. For a displacement
$h$ measure the loss in the forward direction by
\[
                   F(h)=\int_{-R}^R G(t)(1-G(t+h))\,dt .
\]
This function is continuous by local $L^1$ continuity under translation. For either choice of sign let
$A,B$ be the sets in $J_\pm$ where $G_{lj,i}$ and $G_{jl,i}$ respectively are one. Then
\[
                \int_{A\times B} F(u+v)\,du\,dv\le \mathcal D_i(2R).
\]
Indeed if $G(t)=1$ but $G(t+u+v)=0$, either $G_{lk,i}(u+t)=0$ or the composition of $jl$ and $lk$ fails
at $v,u+t$. For the first failure integrate out $v$, and for the second change variables to $u+t$ and
integrate out $u$. Both unused intervals have length at most one, and the two defects occur in distinct
summands of $\mathcal D_i(2R)$.

Call $h$ good when $F(h)\le 2\mathcal D_i(2R)/c^2$. At least half the product measure on $A\times B$
gives good sums, including when $\mathcal D_i(2R)=0$. The density of the sum of the two length measures
is at most $\min(|A|,|B|)$. Consequently the compact set $E$ of good shifts in $[2,4]$ has length at
least $c/2$, and there is a good shift $-p$ with $2\le p\le4$.

\proofstep{Representing arbitrary displacements}
We use Kneser's sumset inequality on the circle (see \cite{Tao}). If $U,V$ are compact
subsets of a circle of positive normalized length, then
$|U+V|\ge\min(1,|U|+|V|)$ in normalized length. To see this, the continuous function
$t\mapsto|U\cap(V+t)|$ attains its mean $|U||V|$ by connectedness. Replace the pair by $U\cup(V+t)$ and
$V\cap(U-t)$ at such a $t$. The sum of their measures is preserved, the second measure becomes their
former product and the new sumset lies in the old one. If $|U+V|=b<1$, at every stage the first measure
is at most $b$ because the second set is nonempty. Iteration therefore sends the second measure to zero,
giving $|U|+|V|\le b$.

Project $E$ to $\R/p\Z$. It loses no length since $p\ge2$, apart from a possible identification of
endpoints. Since $M_0|E|>p$ in ordinary length, the $M_0$-fold sum covers the circle by the inequality
and compactness. Every $h\in I-I$ can therefore be written
\[
                h=u_1+\cdots+u_{M_0}-k'p,\qquad
                 u_a\in E,\quad 0\le k'\le 3M_0,\quad k'\in\Z.
\]
The bounds on $k'$ follow from $2M_0\le\sum u_a\le4M_0$ and $|h|<M_0$.

\proofstep{Summing the losses}
Starting anywhere in $I$, first add the positive shifts and then take
the $k'$ negative steps. Every intermediate point belongs to
$[-R,R]$. A loss from one to zero requires such a loss at some step. Integrating over the starting
position and using the definition of good shifts gives
\[
             \int_I G(t)(1-G(t+h))\,dt\le 8M_0 \mathcal D_i(2R)/c^2 .
\]
Integrate over $h\in I-I$. The left side after integration is at least $(\int_I G)(\int_I(1-G))$. Since
$M_0,R\ll_I c^{-1}$, this proves \eqref{v:twostep}.
\end{proof}

\subsection{Separation inside sets of positive mass}
We work on the subsequence chosen in Section~\ref{v:plaque}.
The separation estimate below is uniform over all sets of given
minimum mass. In Section~\ref{blow} we will choose the sets and
the root direction after a further passage to a subsequence.

\begin{prop}\label{v:separation}
Assume $m\ge3$ and fix distinct peers $j,k$.
\begin{enumerate}
\item We have $\int(1-g_{jk,i})\,d\omega_i\to0$.
\item Fix a compact set $\Omega\subset X$, a mass bound $c>0$
and $\epsilon>0$. There exist $\delta>0$ and $C_0<\infty$ such
that for all sufficiently large $i$, every Borel set $E\subset\Omega$
with $\omega_i(E)\ge c$ contains distinct points $x,y$ for which some
$h\in G$ and $v\in\R$ satisfy
\begin{equation}\label{v:twopoints}
 y=xh,\qquad \|h-u_{jk}(v)\|_\infty\le C_0\,2^{-\ell},\qquad
                 \delta<|v|<\epsilon .
\end{equation}
\end{enumerate}
\end{prop}
\begin{proof}
\textup{(i)} Fix a bounded open interval $I$ of positive length.
Since $m\ge3$, choose $l$ distinct from $j,k$ in their block.
Given $\eta>0$, apply Lemma~\ref{v5:paths}
to the five pair-interval choices of Lemma~\ref{v:circle}, with exceptional probability $\eta/5$ each.
Taking the minimum of the five lower bounds and $1$ gives a common $c>0$ outside probability $\eta$.
On that event use \eqref{v:twostep}, and on its complement bound the integral by $|I|$.
Since $\av\mathcal D_i(C_I/c)\to0$ by Lemma~\ref{v5:cuts} \textup{(ii)},
\[
           \limsup_i \av\int_I(1-G_{jk,i})\le |I|\eta .
\]
Let $\eta\to0$. At every $t$ the expectation of $G_{jk,i}(t)$ is
$\int g_{jk,i}\,d\omega_i$ by $A$-invariance. The last display gives
$|I|\int (1-g_{jk,i})\,d\omega_i\to0$, as claimed.

\proofpart{ii}
Cover $\Omega$ by $N$ selected $U_{jk}$ charts with interval
lengths less than $\epsilon$. For a set $E$ as in the statement
some chart $C$ has $\omega_i(E\cap C)\ge c/N$. Redraw in the
fine cell under $\omega_i|_C$. By the cell formula in the proof of
Lemma~\ref{v5:redraw} and Cauchy--Schwarz, the mass of pairs in
$E\times E$ is
\[
 \sum_{Q:\,\omega_i(C_Q)>0}
       \frac{\omega_i(E\cap C_Q)^2}{\omega_i(C_Q)}
 \ \ge\ \frac{\omega_i(E\cap C)^2}{\omega_i(C)}
 \ \ge\ (c/N)^2 .
\]
Without restricting either point to $E$, the mass of pairs with
$|\tilde s-s|\le\delta$ in this chart is at most
\[
         \int (1-g_{jk,i})\,d\omega_i+\mathcal L_i^C(\delta).
\]
By \textup{(i)} and \eqref{v:activestrip}, choose $\delta>0$
so that this bound is less than $(c/N)^2$ in all $N$ charts for
all sufficiently large $i$. Thus we can take $x,y\in E$ in one
cell with $\delta<|v|<\epsilon$ for $v=s(y)-s(x)$. Their transverse
coordinates differ by $O_C(2^{-\ell})$. Smoothness in the chart
lifts gives a displacement $h=u_{jk}(v)+O_C(2^{-\ell})$ from
$x$ to $y$. The maximum over the finite cover gives~\eqref{v:twopoints}.
\end{proof}

\section{The obstruction to mass on diagonal fixed sets}\label{blow}
Consider the exceptional components of Proposition~\ref{v:proper}
\textup{(ii)}. Fix a diagonal element $a\in A$ as in that proposition,
nonscalar on at least one $k$-block, and suppose that
$\Fix(a)=\{x\in X:xa=x\}$ is nonempty. We will show that positive mass
on this set forces one specific off-diagonal entry to tend to zero for
all sufficiently small block diagonal displacements between points of
a set of uniformly positive mass.

Write
\[
 H_F(\R)=\prod_{\tau:F\hookrightarrow\R}\GL_m(\R)
                      \ \subset\ \GL_{\nabs}(\R)
\]
for the group preserving each $F$-block. Its intersection with $G$ gives
the block diagonal displacements on $X$. The fields can vary, but the
partition defining $H_F(\R)$ is fixed on our subsequence. We obtain the
restriction on displacements for every $m\ge2$. When $m\ge3$,
Proposition~\ref{v:separation} will exclude it here.
Section~\ref{two} treats $m=2$ by counting pairs.

\subsection{Stabilizers near the fixed set}
For $x=\Gamma g$ write $\Gamma_x=g^{-1}\Gamma g$ for its stabilizer
under right translation.

\begin{lem}\label{v5:stabilizer}
Fix $a$ as in Proposition~\ref{v:proper} \textup{(ii)}.
\begin{enumerate}
\item For all sufficiently large $i$, $a\notin\Gamma_x$ at every point $x$ of the saturated packet.
\item Each $x_0\in\Fix(a)$ has a lifted chart $g$ and a single integral matrix $\gamma$ such that,
throughout the chart, $B(x)=g(x)^{-1}\gamma g(x)$ is the unique element of $\Gamma_x$ in a fixed
neighborhood of $a$.
\end{enumerate}
\end{lem}
\begin{proof}
\textup{(i)} A packet lattice consists of the images of a module
$M(t)$ under the embeddings, with fixed nonzero coordinate factors
for this lattice. Its multiplier order is $\mathcal O$, since
$M(t)$ differs from $M$ locally by scalar multiplication.
If $a\in\Gamma_x$, choose $0\ne w\in M(t)$ and let $w'$ correspond
to its image under $a$. The coordinate factors cancel, so
$\sigma_j(w'/w)=a_j$ for every $j$. Thus $a$ acts on the whole
module by multiplication by $w'/w$. This is a unit of $\mathcal O$
outside $k$ since $a$ is nonscalar on a $k$-block. Its conjugates
are bounded independently of $i$, contradicting \eqref{v:height}
for large $i$.

\proofpart{ii} Choose a local lift $g$ and put $\gamma=g(x_0)ag(x_0)^{-1}\in\Gamma$.
By discreteness, a neighborhood of $\gamma$ contains no other element of $\Gamma$.
Shrink the chart and choose a neighborhood $V$ of $a$ so that $g(x)Vg(x)^{-1}$ lies
in that neighborhood of $\gamma$ for every $x$ in the chart. Shrink the chart once more
so that $g(x)^{-1}\gamma g(x)\in V$.
\end{proof}

\Needspace{13\baselineskip}
\subsection{A vanishing entry in a block}
Write $a_j$ for the diagonal entries of $a$. If $a$ is scalar
on every $F$-block, it commutes with every block displacement.
In that case we use the commutator $aB(x)-B(x)a$ to detect a
single matrix entry of the displacement.

\begin{lem}\label{line}
Suppose $\omega(\Fix(a))>0$. After passing to a subsequence there
are distinct peers $p,j$, a constant $c>0$, an open identity
neighborhood $O_1$ and Borel subsets $E_i^*$ of the saturated
packets with $\omega_i(E_i^*)\ge c$. The sets lie in a fixed
compact part of a chart with lift $g$, and the following hold.
\begin{enumerate}
\item For $x,y\in E_i^*$ and $y=xh$ with $h\in O_1$,
we have $h=g(x)^{-1}g(y)$.
\item There are numbers $\eta_i\to0$ such that
\begin{equation}\label{loss}
  x,y\in E_i^*,\quad y=xh,\quad h\in H_F(\R)\cap O_1
                 \quad\Longrightarrow\quad |h_{pj}|\le\eta_i .
\end{equation}
\end{enumerate}
\end{lem}
\Needspace{8\baselineskip}
\begin{proof}
\textup{(i)} Choose a compact subset $K_0\subset\Fix(a)$ of positive $\omega$-mass
inside a chart as in Lemma~\ref{v5:stabilizer}~\textup{(ii)}.
There $B(x)=g(x)^{-1}\gamma g(x)$ for a single $\gamma$, and
$B=a$ on $K_0$. Take decreasing open neighborhoods of $K_0$
whose closures lie in a fixed compact part of the chart and
shrink to $K_0$. Each neighborhood has $\omega_i$-mass at least
$\omega(K_0)/2$ for all sufficiently large $i$. Passing through
the neighborhoods sufficiently slowly and intersecting them with
the saturated packets gives Borel sets $V_i$ of at least this mass
with
\[
                 e_i=\sup_{x\in V_i}\|B(x)-a\|_\infty\to0 .
\]
Fix a relatively compact open identity neighborhood $O_1$ so small that
$x,y\in V_i$ and $y=xh$ with $h\in O_1$ imply $g(y)=g(x)h$.
This follows by lifting short paths inside the chart, using the compact
margin. This proves \textup{(i)} for any $E_i^*\subset V_i$.

\proofpart{ii}
For $x,y\in V_i$ with $y=xh$ and $h\in O_1$ the lift identity
gives $B(x)h=hB(y)$.

\proofstep{A nonscalar block}
If $a_p\ne a_j$ for some peers $p,j$, the $pj$ entry of
$ah-ha=(a-B(x))h+h(B(y)-a)$ gives
$|a_p-a_j|\,|h_{pj}|\ll_{O_1}e_i$. Take $E_i^*=V_i$.

\proofstep{Scalar blocks}
Suppose $a$ is scalar on each $F$-block. Write
$D(x)=aB(x)-B(x)a$. For all large $i$ this matrix is nonzero
on $V_i$. Indeed $B(x)$ is conjugate to $a$ because $\gamma$
is obtained at a fixed point. If $B(x)$ commutes with $a$, it
preserves every eigenspace of $a$. On the $\lambda$-eigenspace
its restriction is diagonalizable, has spectrum in that of $a$,
and is within $O(e_i)$ of $\lambda$ times the identity. For large
$i$ the restriction is therefore scalar with value $\lambda$.
This gives $B(x)=a$, contrary to Lemma~\ref{v5:stabilizer}~\textup{(i)}.

\proofstep{Separating two entries}
Only entries $jk$ with $a_j\ne a_k$ can be nonzero in $D(x)$.
For any two distinct such positions $\alpha,\beta$ and fixed
$0<\epsilon<1$, let
\[
 W_i=\{x\in V_i:D_\alpha(x)D_\beta(x)\ne0,\quad
        \epsilon\le |D_\alpha(x)/D_\beta(x)|\le \epsilon^{-1}\}.
\]
We claim $\omega_i(W_i)\to0$. Choose $b\in A$ so that conjugation
$D\mapsto b^{-1}Db$ multiplies the absolute ratio by a factor
greater than $\epsilon^{-2}$. This is possible because the weights
$b_k/b_j$ of distinct positions are distinct characters of $A$.

Fix a positive integer $H$ and any $h\in\{1,\ldots,H\}$. If both endpoints
$x,xb^h$ lie in $V_i$, then $b^{-h}B(x)b^h$ belongs to $\Gamma_{xb^h}$ and is uniformly
within $O_{b,H}(e_i)$ of $a$. Uniqueness in the fixed chart implies
$B(xb^h)=b^{-h}B(x)b^h$ for large $i$. The same identity holds for
$D$ since $a$ and $b$ commute. Hence $x$ and $xb^h$ cannot both lie
in $W_i$. The sets $W_i b^h$, $0\le h\le H$, are pairwise disjoint.
Invariance gives $\limsup_i\omega_i(W_i)\le1/(H+1)$. Letting
$H\to\infty$ after taking this upper limit proves the claim.

\proofstep{Reading off a displacement}
There are finitely many pairs of positions. Let $\epsilon_i\downarrow0$
slowly enough that the union of the corresponding exceptional sets
still has mass $o(1)$. Off this union a largest entry in absolute value
exceeds every other nonzero entry by a factor greater than
$\epsilon_i^{-1}$. After extraction fix a position $jk$ attaining
the maximum on sets $E_i^*\subset V_i$ of uniformly positive mass.
Choose a peer $p$ of $j$, possible since $m\ge2$.
For $x,y\in E_i^*$ and $h$ as in \eqref{loss}, the identities
$ah=ha$ and $B(x)h=hB(y)$ give $D(x)h=hD(y)$. The $pk$ entry reads
\[
 h_{pj}D_{jk}(y)
       =\sum_r D_{pr}(x)h_{rk}-\sum_{r\ne j} h_{pr}D_{rk}(y).
\]
Since $p\ne j$, neither sum contains the largest entry of its
respective matrix $D$. Also $D(x)=hD(y)h^{-1}$, with $h$ and
$h^{-1}$ uniformly bounded on $O_1$. Consequently
\[
       |h_{pj}|\,|D_{jk}(y)|\ll_{O_1}\epsilon_i\|D(y)\|_\infty .
\]
Dividing by $|D_{jk}(y)|=\|D(y)\|_\infty>0$ proves \eqref{loss}.
\end{proof}

\Needspace{17\baselineskip}
\subsection{Recognizing exact block displacements}
To apply \eqref{loss}, we need exact membership in $H_F(\R)$. We will
detect it by comparing two integral matrices. Let $\alpha=\alpha_i$ be
the short generator of Lemma~\ref{slow}. For a packet point $x$
choose an oriented lattice frame $g(x)$ and let $C_i$ and $A_i(x)$
be the matrices of multiplication by $\alpha$ in the embedding
coordinates and in the chosen row frame, respectively. Thus
\begin{equation}\label{v:shortmatrix}
       A_i(x)=g(x)C_i g(x)^{-1},\qquad
                       C_i=\diag(\sigma_j\alpha).
\end{equation}

\begin{lem}\label{v5:snap}
Let $x,y$ be packet points with the chosen frames and put $h=g(x)^{-1}g(y)$.
\begin{enumerate}
\item The matrix $A_i(x)$ is integral and satisfies
$\|A_i(x)\|\ll_{\nabs}\|g(x)\|\,\|g(x)^{-1}\|\,\|C_i\|$.
\item We have $A_i(x)=A_i(y)$ if and only if $h\in H_F(\R)$.
\item Suppose both frames lie in a fixed compact set.
If $h$ is within $\epsilon_i$ of a block diagonal matrix and
$\epsilon_i\|C_i\|\to0$, then $h\in H_F(\R)$ for all sufficiently
large $i$.
\end{enumerate}
\end{lem}
\begin{proof}
\textup{(i)} Since $\alpha\in\mathcal O$, multiplication by $\alpha$
preserves the module at every packet point. Hence each row of
$g(x)C_i$ is an integral linear combination of the rows of $g(x)$.
The norm bound follows from \eqref{v:shortmatrix}.

\proofpart{ii} Conjugating the equality by the two frames gives $hC_i=C_i h$.
The eigenspaces of $C_i$ are exactly the $F$-blocks because $\alpha$ separates the embeddings
of $F$. Thus its centralizer is $H_F(\R)$.

\proofpart{iii} Every block diagonal matrix commutes with $C_i$, so the frame bound gives
\begin{equation}\label{v:integralsnap}
   \|A_i(y)-A_i(x)\|
      =\|g(x)(hC_i-C_i h)g(y)^{-1}\|
      \ll \epsilon_i\|C_i\|=o(1).
\end{equation}
By integrality, the difference vanishes for large $i$. Now apply part \textup{(ii)}.
\end{proof}

\subsection{Exclusion of fixed sets for blocks of size at least three}
We combine the geometric conclusion of Proposition~\ref{v:separation}
with the integrality statement of Lemma~\ref{v5:snap}.

\begin{prop}\label{big}
For $m\ge3$, $\omega(\Fix(a))=0$.
\end{prop}
\begin{proof}
Suppose $\omega(\Fix(a))>0$. On the subsequence of
Section~\ref{v:plaque} apply Lemma~\ref{line} and pass to the
further subsequence it supplies. Fix a compact part $\Omega$ of
its chart containing the sets $E_i^*$, with $\omega_i(E_i^*)\ge c$.
Choose $\epsilon>0$ so that $u_{pj}([-\epsilon,\epsilon])\subset O_1$.
Apply Proposition~\ref{v:separation}~\textup{(ii)} with $\Omega,c$
and $\epsilon$ to $E_i^*$. It gives $x_i,y_i\in E_i^*$ and $h_i$
such that
\[
 y_i=x_i h_i,\qquad
 h_i=u_{pj}(v_i)+O(2^{-\ell}),\qquad \delta<|v_i|<\epsilon
\]
for some fixed $\delta>0$. For all large $i$, $h_i\in O_1$ by compactness of
$u_{pj}([-\epsilon,\epsilon])$. By Lemma~\ref{line}~\textup{(i)}
we have $h_i=g(x_i)^{-1}g(y_i)$ in the chosen chart.

Since $p,j$ are peers, $u_{pj}(v_i)$ is block diagonal.
Proposition~\ref{tubes}~\textup{(ii)} gives $\log(2+\|C_i\|)=o(T_-)$,
while Lemma~\ref{v5:depth} gives $T_-\prec\ell$. Thus
$2^{-\ell}\|C_i\|\to0$. Lemma~\ref{v5:snap}~\textup{(iii)} now
gives $h_i\in H_F(\R)$, so we can apply \eqref{loss}. Comparing
the $pj$ entries yields
\[
       \delta<|v_i|\le |(h_i)_{pj}|+O(2^{-\ell})
                     \le\eta_i+O(2^{-\ell})\longrightarrow0 ,
\]
a contradiction.
\end{proof}

\Needspace{32\baselineskip}
\section{Quadratic blocks and the proof of the criterion}\label{two}
Assume that $m=[K:F]=2$ in Lemma~\ref{slow}. In the absence of a
third index the argument of Section~\ref{v:active} yields only
positive length. We therefore estimate the probability that two
independent lattices remain close throughout a segment. From this
estimate we deduce asymptotic invariance under a root group for
tests whose supports may move into the cusp. Applying the invariance
estimate to the sets of Lemma~\ref{line} excludes the remaining
exceptional components.

Fix an ordered pair of peers $p,j$. Let $b\in\mathfrak a$ have
$b_p=-1/2$, $b_j=1/2$ and all other entries zero. Write
\[
    S_s x=xa(sb),\qquad
    \mathcal H=H_F(\R)\cap G,\qquad u(s)=1+sE_{pj}.
\]
In $\mathcal H$ the only entry expanded by $h\mapsto a(-tb)ha(tb)$
for $t>0$ is $pj$. This is the coordinate we will subdivide.

\subsection{Enlarging the lattice over the intermediate field}
Let $\OO_F$ be the ring of integers of $F$ and $D_F=|\disc F|$.
By the discriminant-index formula and Lemma~\ref{slow} \textup{(ii)},
$D_F[\OO_F:\mathcal O\cap F]^2=\Delta^{o(1)}$. The absolute degree
$\nabs=[K:\Q]$ is fixed, so $[F:\Q]=\nabs/2$.
Write $\bar z$ for the conjugate of $z\in K$ over $F$. Put
\[
       M'=\OO_F M,\qquad \mathcal B=\mathcal O(M'),\qquad h_*=[M':M].
\]
Here $\mathcal O(J)=\{\xi\in K:\xi J\subseteq J\}$ for any full
module $J$. We distinguish the absolute discriminant $\Delta'$ of the multiplier
order $\mathcal B$ from its relative discriminant ideal $\mathfrak D$.
Their notation, including the absolute norm $L$ of this ideal, is
\[
  \Delta'=|\disc\mathcal B|,\qquad
  \mathfrak D=\operatorname{disc}_{\OO_F}(\mathcal B),\qquad
  L=\N\mathfrak D=|\OO_F/\mathfrak D|.
\]
The full invertible $\mathcal B$-packet is the law of the normalized
lattice obtained from $\mathcal B$ by Haar probability on the group $C_K^1$
of idele classes of absolute module one. In the following lemma $t'$ denotes an idele
representative as in Lemma~\ref{v5:dom}.

\begin{lem}\label{v5:enlarge}
Suppose $[K:F]=2$ and $D_F[\OO_F:\mathcal O\cap F]^2=\Delta^{o(1)}$.
\begin{enumerate}
\item We have $h_*=\Delta^{o(1)}$, $h_*\mathcal B\subseteq\mathcal O\subseteq\mathcal B$,
$\Delta'=\Delta^{1+o(1)}$ and $L=\Delta'/D_F^2=\Delta^{1+o(1)}$.
\item The module $M'$ is locally principal over $\mathcal B$.
\item Replacing $M(t')$ by $M'(t')=K\cap t'_f\wh M'$ and multiplying the real normalization
by $h_*^{1/\nabs}$ gives a law dominated by $\Delta^{o(1)}$ times the full invertible
$\mathcal B$-packet.
\end{enumerate}
\end{lem}
\begin{proof}
\textup{(i)} The hypothesis gives $D_F=\Delta^{o(1)}$ and $q_F=[\OO_F:\mathcal O\cap F]=\Delta^{o(1)}$.
Since $q_F M'\subseteq M$, we have $h_*\le q_F^{\nabs}$. Each multiplier of $M$ preserves
$\OO_F M$, and $h_*\mathcal B M\subseteq h_* M'\subseteq M$. Thus
$[\mathcal B:\mathcal O]\le h_*^{\nabs}$. The index formula for discriminants gives
$\Delta'=\Delta/[\mathcal B:\mathcal O]^2$, and transitivity of discriminants gives
$\Delta'=D_F^2L$.

\proofpart{ii} Work at any finite place of $F$, with valuation ring $A_0$, uniformizer $\pi$
and maximal order $B_0$ of the quadratic algebra. Divide a full $A_0$-lattice by a generator
of its $B_0$-span. The resulting lattice lies in $B_0$ and contains a unit. In a field
this follows from the span condition. In the split algebra the two nonunit-coordinate
conditions define two proper additive subgroups, whose union cannot cover the lattice.
Divide by a unit in the lattice so that the lattice contains $1$. Its image in the free
rank-one module $B_0/A_0$ is $\pi^c(B_0/A_0)$ for some $c\ge0$. The lattice is therefore
$A_0+\pi^cB_0$, a ring and hence its own multiplier order. Undoing the scalings proves
local principality.

\proofpart{iii} The equality $M'(t')=\OO_F M(t')$ holds after completion at every finite place.
The index is $h_*$ because multiplication by $t'_f$ preserves local indices. On the
packet this operation sends a real lattice $\Lambda$ to
$h_*^{1/\nabs}\OO_F\Lambda$, using componentwise multiplication in the fixed embeddings.
It is therefore independent of the packet representative and commutes with $H_F(\R)$
whenever both lattices are in the packet. The map is measurable. Indeed the span before
rescaling is generated by products of a fixed integral basis of $\OO_F$ with a local
frame of $\Lambda$. One can select a basis by enumerating integer combinations and
testing the determinant and the integrality of the coordinates of all generators.
The index divides the covolume by $h_*$, giving precisely the stated~rescaling.

Every element of $U_M$ preserves the enlargement. Apply Lemma~\ref{v5:dom} \textup{(ii)}
to the pullback of a nonnegative test. By part \textup{(ii)} the full idele orbit of $M'$
is the invertible $\mathcal B$-packet.
\end{proof}

\subsection{The pair estimate}
Our estimate is motivated by the uniform Linnik lemma of
Wieser and Yang \cite[Theorem 1.8 and Example 1.9]{WY}. We give a direct
proof for arbitrary orders over $\OO_F$. Part \textup{(i)} is uniform in
$F$. Part \textup{(ii)} is the form needed for our sequence.

\begin{prop}\label{pairrel}
In part \textup{(i)} pair the embeddings of $K$ over $F$ and define
$\mathcal H$ and $b$ using any one of the ordered pairs, as above.
Let $O\subset G$ be a sufficiently small fixed neighborhood of the
identity. For $t\ge0$ consider the event that two independent lattice
samples $x,y$ from the same law satisfy $y=xh_0$ for some
\[
         h_0\in\mathcal H\cap\bigcap_{|s|\le t}a(sb)Oa(-sb).
\]
\begin{enumerate}
\item For any totally real quadratic extension $K/F$ of fixed absolute
degree $\nabs$ and any $\OO_F$-order $\mathcal B$ in $K$, this event
under the full invertible $\mathcal B$-packet has, for each $\epsilon>0$,
probability at most
\begin{equation}\label{v:sharp-pair}
 C_{\nabs,O,\epsilon}(\Delta')^\epsilon
            \left((\Delta')^{-1/2}+D_F^{-3/2} e^{-2t}\right).
\end{equation}
\item For the enlarged law of Lemma~\ref{v5:enlarge} \textup{(iii)}, the
probability is $\ll\Delta^{o(1)}(\Delta^{-1/2}+e^{-2t})$.
\end{enumerate}
\end{prop}

\subsection{Local classes of two lattices}
\label{quadratic:local}
We group pairs of ideals by an invariant of the map between them.
Write $N_{K/F}$ for the relative field norm. For $u,v\in K^\times$
with $N_{K/F}u\ne N_{K/F}v$ put
\[
 T_0(z)=uz+v\bar z,\qquad
 d_0'=N_{K/F}u-N_{K/F}v,\qquad
 \lambda=\frac{N_{K/F}v}{d_0'} .
\]
The denominator is the determinant of $T_0$
over $F$, as seen by extending scalars to the two embeddings over $F$.
The numerator is the norm of the coefficient of the conjugate-linear
part. We will count pairs at fixed $\lambda$ and then sum over $\lambda$.

Fix a finite place $\mathfrak l$ of $F$. In the local count let
$A_0=\OO_{F,\mathfrak l}$ be the valuation ring, $\pi$ a uniformizer,
$P=|A_0/\pi A_0|$, and $B_0$ the maximal order in the quadratic algebra
$K\otimes_F F_\mathfrak l$. Write $N$ for its norm to $F_\mathfrak l$.
Normalize $v_\mathfrak l$ by $v_\mathfrak l(\pi)=1$. Choose an
$A_0$-basis $1,\eta$ of $B_0$ and put $B_c=A_0+\pi^cB_0=A_0[\omega]$
with $\omega=\pi^c\eta$ for $c\ge0$. Define
$\delta=\omega-\bar\omega$, $d=v_\mathfrak l(\delta^2)$ and
\[
 r=d+v_\mathfrak l(1+\lambda),\qquad s=d+v_\mathfrak l(\lambda).
\]

Let $C_c$ be the number of pairs of lattices $(aB_c,bB_c)$ with
$T_0(aB_c)=bB_c$, modulo simultaneous multiplication by
$F_\mathfrak l^\times$. Both $a$ and $b$ are invertible in the local
algebra. We compute $C_c$ using the tree of lattice classes.
For the use of this tree in Linnik's lemma see
\cite[Appendix A]{Duke} and \cite[Remarks 1.12--1.13]{WY}. For the relation to optimal embeddings compare
\cite[\S3]{AAC}. We count lattices of a prescribed multiplier order at both ends. The distance
calculation below includes dyadic ramification.

\Needspace{20\baselineskip}
\begin{lem}\label{localpair}
Write $\mathcal B_{\mathfrak l}=B_c$ for the completed order.
\begin{enumerate}
\item We have
$d=v_\mathfrak l(\mathfrak D)\ge 2c$. If $r<0$ or $s<0$, then $C_c=0$.
\item For $r,s\ge0$, put
\[
 \phi_P(e)=\begin{cases}1&e=0,\\(P-1)P^{e-1}&e>0,\end{cases}
 \qquad l=|r-s|.
\]
For $s<2c$ in every algebra, and also for $s=2c$ in a ramified field, $C_c=0$ if $s$ is odd and
$C_c=\phi_P(s/2)$ if $s$ is even. The remaining values are
\[
\begin{array}{@{}lcc@{}}
\toprule
 \text{Local case} & c=0 & c>0\\
\midrule
 \text{unramified field},\ s\ge 2c      & 1   & (P+1)P^{c-1}\\
 \text{ramified field},\ s>2c            & 2   & 2P^c\\
 \text{split},\ s\ge 2c                  & l+1 & ((l+1)(P-1)-2)P^{c-1}\\
\bottomrule
\end{array}
\]
The split row excludes the combination $P=2$, $l=0$.
\item For $r,s\ge0$,
\[
 C_c\le 2(r+s+1)P^{\min(c,\lfloor s/2\rfloor)} .
\]
At a maximal place unramified in $K/F$ with $r=s=0$ the count is one.
\end{enumerate}
\end{lem}

\begin{proof}
\textup{(i)} The description of a local order follows from the rank-one quotient
$B_0/A_0$ as in Lemma~\ref{v5:enlarge} \textup{(ii)}. Taking the discriminant
of $1,\pi^c\eta$ gives $d=2c+v_\mathfrak l((\eta-\bar\eta)^2)$.
Given a pair counted by $C_c$, the map in the two generators has coefficients
$u'=ua/b$ and $v'=v\bar a/b$. Its determinant $d'=Nu'-Nv'$ is a unit, and
$Nv'=\lambda d'$, $Nu'=(1+\lambda)d'$. The images of $1$ and $\omega$ lie in
$B_c$. Subtracting $\bar\omega$ times the first image from the second gives
$\delta u'\in B_c$, and subtracting the second from $\omega$ times the first gives
$\delta v'\in B_c$. Taking norms gives $r,s\ge0$.

\proofpart{ii}
We describe the tree and the two sets of vertices whose intersection
gives $C_c$. The vertices are homothety classes over $F_\mathfrak l$
of full $A_0$-lattices in the quadratic algebra. Neighbors admit representatives of index
$P$ one in the other. There are $P+1$ such neighbors, obtained by taking the lines modulo $\pi$. Relative
to any vertex, a second vertex has representatives of elementary divisors $1,\pi^j$ in the first. For
$j>0$ just one neighbor of the second vertex has exponent $j-1$ and the others
have exponent $j+1$. Indeed take the two lattices to be $A_0^2$ and
$A_0 e_1+A_0\pi^j e_2$. Among the index-$P$ sublattices of the latter, only
$A_0\pi e_1+A_0\pi^j e_2$ lies in $\pi A_0^2$. Dividing that sublattice by $\pi$
decreases the exponent by one. All other sublattices are primitive of index $P^{j+1}$
in the first lattice. This proves the tree property and the distance formula.
Every invertible $F_\mathfrak l$-linear map acts by an isometry.

Let $\mathcal S$ denote the set of classes $[a B_0]$, with $a$ invertible in the quadratic algebra. This
is a vertex in an unramified field, the two ends of an edge in a ramified field, and a doubly infinite
geodesic in the split case, by the maximal-order valuations. The classes $[a B_c]$ are exactly the
vertices at distance $c$ from $\mathcal S$. Indeed every lattice has such a presentation for some
exponent by the proof of Lemma~\ref{v5:enlarge} \textup{(ii)}. The path $B_0,B_1,\ldots,B_c$ is geodesic, and its
first step leaves $\mathcal S$ since the line spanned by 1 modulo $\pi B_0$ contains a unit. The other
vertices of $\mathcal S$ neighboring $[B_0]$ correspond to nonunit lines. Multiplication by $a$ preserves
$\mathcal S$. Since the image lattice determines its preimage, $C_c$ counts vertices at distance $c$ from
both $\mathcal S$ and $T_0\mathcal S$.

\proofstep{A quadratic field}
Use the single vertex or the midpoint of the edge as center. The required radii are $c$ and $c+1/2$
respectively. Write $D_*$ for the distance between the two centers. We claim
\[
 D_*=
   \begin{cases}
     \max(0,2c-s) &\text{unramified},\\
     \max(0,2c+1-s)&\text{ramified}.
   \end{cases}
\]
Multiply the map on the left by a field element so that $u,v$ are integral and at least one is a unit.
This preserves $D_*$ and $\lambda$. Write $w=v_\mathfrak l(Nu-Nv)$ for the new determinant valuation. If
only one coefficient is a unit, the map preserves the maximal order and its maximal ideal by reduction,
so the claim follows with $w=0$. Assume both are units, and put $d_*=d-2c$. Now $s=2c+d_*-w$.

In the unramified case $T_0 B_0$ contains a unit. Otherwise $T_0(1)$ and $T_0(\eta)$ would both lie in
the maximal ideal, whereas $T_0(\eta)-\bar\eta T_0(1)=(\eta-\bar\eta)u$ is a unit. Thus its elementary
divisors have exponents $0,w$. In the ramified case we may take $\eta$ to be a field uniformizer, with valuation
$v_K(\eta)=1$, so $v_K(\eta-\bar\eta)=d_*$. For $a=1,\eta$ the lattice $a^{-1}T_0(a B_0)$ has determinant
valuation $w$ and minimum field valuation
\[
           h_a=\min\{v_K(u+v\bar a/a),\,d_*\}.
\]
In fact its two generators are $u+v\bar a/a$ and $\bar\eta(u+v\bar a/a)+(\eta-\bar\eta)u$. Dividing by
$\eta^{h_a}$ leaves a lattice containing a unit, of index $P^{w-h_a}$ in $B_0$.
Its $B_0$-span is therefore $B_0$ and the normalization in
Lemma~\ref{v5:enlarge} \textup{(ii)} uses only a unit. Its distance from
$\mathcal S$ is exactly $w-h_a$. The scalings by $a^{-1}$ and $\eta^{-h_a}$
preserve $\mathcal S$, so the same distance holds for the image endpoint.

The two expressions inside $v_K$ for $a=1,\eta$ differ by an element of valuation
$d_*-1$. If $h_1=h_\eta$, their common minimum is at most $d_*-1$.
Adjacent vertices outside an edge have distances from it differing by one, by
uniqueness of paths. Thus equal distances force the image edge to coincide with the
original edge, so $w=h_1$ and $D_*=0$. If the minima differ, the smaller is
$d_*-1$ by the ultrametric equality and the larger is $d_*$ by truncation.
The distance between edge midpoints is the larger endpoint distance to the original
edge, hence $D_*=w-d_*+1$. This proves the claim.

Coincident centers give the whole sphere, of the cardinality in the table. For distinct centers, equal
distances require a vertex projecting to the midpoint of their joining segment. If that midpoint is not a
vertex there is no solution. Otherwise the required depth away from the segment is the radius minus
$D_*/2$, namely $s/2$. There is one vertex at depth zero, and $P-1$ choices for the first step of a
positive depth, followed by $P$ choices per step. This gives the field~formulas.

\proofstep{The split algebra}
Use $v_0=v_\mathfrak l$ on scalars. In the two factors of the split
algebra write $u=(u_1,u_2)$ and $v=(v_1,v_2)$. In column coordinates
the images of the standard basis under $T_0$ have slopes
$x=v_2/u_1$ and $y=u_2/v_1$. For $z\in F_\mathfrak l$ put
\[
 W(z,j)=[A_0(1,z)+A_0(0,\pi^j)]\quad(j\in\Z).
\]
Then $\mathcal S$ consists of the $W(0,j)$. The path $W(z,j)$ as $j$ increases follows $\mathcal S$
through $j=v_0(z)$, then departs without backtracking. Put $j_0=v_0(y-x)$. The image geodesic consists of
the two rays $W(x,j)$ and $W(y,j)$ for $j\ge j_0$. Indeed these are the classes generated by $(1,x)$ and
$\pi^i(1,y)$ for $i\ge0$, and the reversed choices. Directly
\[
                j_0-v_0(x)=2c-s,\qquad j_0-v_0(y)=2c-r.
\]
If $s<2c$, then $r=s$ and the geodesics are disjoint at distance $2c-s$. The same midpoint argument as
for vertex centers gives the first formula. Otherwise $\min(r,s)=2c$, and the geodesics share a segment
of length $l$. A vertex at equal distance from two intersecting geodesics projects to the same vertex on
their common segment, by uniqueness of paths. For $c=0$ this gives $l+1$ possibilities. For $c>0$ count
directions leaving the union at vertices of the segment. At each of the $l+1$ vertices there are $P-1$
directions off the original geodesic, and in total two belong to the continuing rays of the image
geodesic, even when $l=0$. This gives the last entry of the table.
If $P=2$ and $l=0$ in this row, then $r=s=2c=d$, so both $\lambda$ and $1+\lambda$
are units. Their residues in $\F_2$ cannot both be nonzero.

\proofpart{iii} In the range $s<2c$ the formula gives at most $P^{\lfloor s/2\rfloor}$.
For $s\ge2c$ the ramified boundary value and both field rows are at most $2P^c$,
and the split row is at most $(l+1)P^c$. Use $l\le r+s$. At a maximal unramified
place with $r=s=0$, the first and last rows with $c=0$ both give one.
\end{proof}

\subsection{Summation over the pair invariant}
We combine the local counts of Lemma~\ref{localpair} with a volume
estimate at the real places. The diagonal contribution is treated
separately.

\begin{proof}[Proof of Proposition~\ref{pairrel}]
\textup{(i)} We first normalize the measure and separate the pairs
related by a diagonal displacement. For the other pairs we fix
$\lambda$ and bound two quantities separately, the number of orbits of
ideal pairs with a map between them, and the real volume for each orbit.

\proofstep{The volume of the packet}
Represent a packet point by $(I',x)$, with $I'$ an invertible fractional
$\mathcal B$-ideal and $x$ an invertible signed real diagonal matrix
satisfying $\prod_j|x_j|=\covol(\sigma I')^{-1}$. The pair represents
the row lattice $(\sigma I')^{\mathsf T}x$. Identify $(I',x)$ with
$(a I',\sigma(a)^{-1}x)$ for $a\in K^\times$, viewing $\sigma(a)$ as
a diagonal matrix. Take counting measure on ideal classes and signs,
and logarithmic measure on the real coordinates modulo units. We call
this the raw measure. Its total mass is
\[
                V_{\mathcal B}=(\Delta')^{1/2+o(1)} .
\]
Indeed finite ideles act transitively on invertible fractional ideals since such ideals are locally
principal. Conversely the local generators recover their finite idele class modulo
$\wh{\mathcal B}^{\,\times}$, and the module condition imposes the displayed product for the real scales.
Recall that $R=\OO_K$, $D=|\disc K|$, $H=\sqrt D$ and
$\kappa=\Res_{s=1}\zeta_K(s)$. In the normalization with maximal compact
units the idele class volume is $H\kappa$. Replacing $\wh R^\times$ by
$\wh{\mathcal B}^{\,\times}$ multiplies it by
\[
 [\wh R^\times:\wh{\mathcal B}^{\,\times}]
                 =[R:\mathcal B](\Delta')^{o(1)} .
\]
Indeed at each rational prime $p$ dividing $[R:\mathcal B]$, the
proportion of units in either completed order is the proportion of
units in its reduction modulo $p$. Passing to the semisimple quotient
leaves that proportion unchanged. This quotient is a product of at
most $\nabs$ finite fields of cardinalities at least $p$, so both
proportions lie between $(1-p^{-1})^{\nabs}$ and one. Their ratio
and its inverse contribute at most $(\Delta')^{o(1)}$ in total.
Now $\Delta'=D[R:\mathcal B]^2$, and
$\kappa,\kappa^{-1}\le(\Delta')^{o(1)}$. Indeed, taking $J=R$ and $Q=\sqrt D$
in the residue comparison of Proposition~\ref{v5:euler} \textup{(ii)}
gives $\kappa^{-1}\ll_{\nabs}\log(2D)$. Its proof uses only the absolute
degree of $K$. The residue upper bound is recalled below.
Both estimates are uniform in $F$. Normalizations on the real signs and logarithms affect only bounded dimensional
factors. The normalized measure pushes to the required packet.

\proofstep{The diagonal contribution and the invariant $\lambda$}
A block displacement $h$ from $(I',x)$ to $(J',y)$ gives a bijection of the two lattices. Transport
through the real scalings and extend on rational spans to $T_0:K\to K$. This map is $F$-linear because
$x,y,h$ commute with multiplication by $F$. Every $F$-linear map is uniquely $T_0(z)=uz+v\bar z$.
Indeed, evaluating at $1$ and any $z\in K\setminus F$ determines $u,v$ since $z-\bar z\ne0$.
Let $M(T_0)$ be its matrix on rows in embedding coordinates. Then
$h=x^{-1}M(T_0)y$. If $\sigma_1,\sigma_2$ are the extensions of
$\tau:F\hookrightarrow\R$ and $u_a=\sigma_a(u)$, $v_a=\sigma_a(v)$,
the corresponding block is
\[
         M(T_0)_\tau=\begin{pmatrix}u_1&v_2\\ v_1&u_2\end{pmatrix},
         \qquad \det M(T_0)_\tau=\tau(N_{K/F}u-N_{K/F}v).
\]
The near-identity condition implies $u\ne0$. If $v=0$, the two points differ by a bounded diagonal
displacement, since $T_0$ is multiplication. The probability of this event is
$O_{\nabs}(V_{\mathcal B}^{-1})$. Indeed, given the first point, the image of a bounded log box modulo
the unit lattice has volume at most the volume of the box. There is no additional multiplicity. An
equality of scaled ideal lattices identifies the ideals by a diagonal map, and the ratio on any one
nonzero element shows that the map is a field multiplication.

Suppose $uv\ne0$. The product of the two off-diagonal entries of a block,
divided by its determinant, is unchanged by the scalings on either side.
It equals $\tau(\lambda)$ for the invariant of Section~\ref{quadratic:local}.
In the block containing $p,j$, the conditions at times $t$ and $-t$
each bound one of the two off-diagonal entries by $O(e^{-t})$. The
determinants of all blocks stay bounded away from zero since $O$ is small.
Consequently
\begin{equation}\label{lam}
          |\tau\lambda|\ll e^{-2t}\quad\text{at the flowing pair},
                 \qquad |\tau\lambda|\ll1\quad\text{elsewhere}.
\end{equation}
Lemma~\ref{localpair} \textup{(i)} gives $(\lambda)\mathfrak D$ and $(1+\lambda)\mathfrak D$ integral. Their norms are
$O_{\nabs}(Le^{-2t})$ and $O_{\nabs}(L)$ respectively.

\proofstep{The number of ideal pairs and maps at fixed $\lambda$}
At fixed $\lambda\ne0,-1$ all $T_0$ form at most one orbit under $T_0\mapsto b T_0 a^{-1}$ for
$a,b\in K^\times$. Indeed $N_{K/F}(v/u)=\lambda/(1+\lambda)$, and Hilbert 90 identifies the ratios by
$a/\bar a$. The remaining common stabilizer is simultaneous multiplication by $F^\times$. For one
representative $T_0$, a list of local classes of pairs as in Lemma~\ref{localpair} gives at most $h_F$
global pairs modulo $F^\times$, where $h_F$ is the class number of $F$. To see this, two pairs with that
list differ locally by simultaneous scalars from $F_\mathfrak l^\times$, chosen equal to one almost
everywhere. Thus the pairs form at most one orbit under the finite ideles of $F$, and $\wh{\OO}_F^\times$
fixes both ideals. Modulo principal scalars this costs at most $h_F$.

We next multiply the local bounds. Write $r_{\mathfrak l},s_{\mathfrak l}$
for the exponents denoted by $r,s$ in Lemma~\ref{localpair}. These are
the valuations of $(1+\lambda)\mathfrak D$ and $(\lambda)\mathfrak D$,
respectively. Outside the primes dividing these ideals or $\mathfrak D$
the local count is one. The product of the factors
$2(r_{\mathfrak l}+s_{\mathfrak l}+1)$ over the remaining primes is
$(\Delta')^{o(1)}$ by the divisor bound, grouping primes over each
rational prime and using the norm estimates after \eqref{lam}.

It remains to account for the powers of the residue sizes. Write
$\mathfrak f$ for the ideal of $\OO_F$ with local exponents $c$, so that
$\mathcal B=\OO_F+\mathfrak f\OO_K$ and $\mathfrak f^2\mid\mathfrak D$. Put
$\mathfrak g=\gcd(\mathfrak D,(\lambda)\mathfrak D)$. The ideal $\gcd(\mathfrak f^2,\mathfrak g)$ is a
square whenever there is a solution, since its exponent $\min(2c,s)$ must be even by the lemma. Write it
as $\mathfrak b^2$. Thus the number of triples $(I',J',T_0)$ at this $\lambda$ modulo the two $K^\times$ actions is
\begin{equation}\label{classcount}
                 \le h_F(\Delta')^{o(1)}\N\mathfrak b
                      \le h_F(\Delta')^{o(1)}(\N\mathfrak g)^{1/2}.
\end{equation}

\proofstep{The real volume of one orbit of triples}
To unfold the pair integral, majorize the event by the sum over all admissible maps between the chosen
ideals. For fixed ideal-class representatives $I',J'$ the raw integral is over two real domains modulo
$\mathcal B^\times$ in each variable. The group $U=(\mathcal B^\times)^2$ permutes the maps by
$T_0\mapsto bT_0a^{-1}$ for $(a,b)\in U$, with the real scales transformed by
$(\sigma(a)^{-1},\sigma(b)^{-1})$. The displacement matrix is unchanged under this simultaneous change.
Each orbit of maps has stabilizer $\OO_F^\times$ embedded diagonally, since the two coefficients are
nonzero and $\mathcal B\cap F=\OO_F$. Summing over that orbit and translating the integration domains
tiles a fundamental domain modulo this stabilizer. This is an identity of nonnegative integrals. Changing
the ideal representatives now identifies the terms exactly with the triple orbits counted in \eqref{classcount}.

Write $X_j=\log|x_j|$, $Y_j=\log|y_j|$. The diagonal bounds give $Y_j-X_j+\log|\sigma_j u|=O(1)$ for all
$j$. Thus the $\nabs-1$ independent differences have bounded volume. Within a pair $j,k$ over $\tau$, the
off-diagonal bounds imply
\[
 -\log|\sigma_j (u/v)|-O(1)\ \le\ X_k-X_j\
                         \le\ \log|\sigma_k (u/v)|+O(1).
\]
Indeed the $jk$ entry is $x_j^{-1}\sigma_k(v)y_k$. The interval has length at most
$O(1)+\log|(1+\tau\lambda)/\tau\lambda|$, ignoring the further shrinking in the flowing pair. Each
$|\tau\lambda|\gg_{\nabs} L^{-1}$ because the absolute product is at least $L^{-1}$ and all other factors
are bounded. The remaining pair means $(X_j+X_k)/2$ have fixed sum and are taken modulo the logarithmic
unit lattice of $F$. Write $\operatorname{Reg}_F$ for its covolume in
the usual regulator normalization, with $\operatorname{Reg}_{\Q}=1$.
Thus each triple costs
\[
          O_{\nabs}\big(\operatorname{Reg}_F(1+\log\Delta')^{[F:\Q]}\big)
\]
in raw volume. All coordinate changes have bounded dimensional Jacobians,
and accounting for signs costs at most a dimensional factor, for instance by restricting the stabilizer
to its totally positive units.

Put $\kappa_F=\Res_{s=1}\zeta_F(s)$. By the class number formula, the
class number from \eqref{classcount} and the regulator from the real
volume contribute
\[
          h_F\operatorname{Reg}_F\ll_{\nabs}\sqrt{D_F}\,\kappa_F
                               \ll_{\nabs}\sqrt{D_F}(1+\log D_F)^{\nabs}.
\]
For the last inequality, the completed logarithmic derivative as in Section~\ref{v:eulerpart} gives
$\frac{d}{dh}\log(h\zeta_F(1+h))\ge-C_{\nabs}\log(2D_F)$ for $0<h<1/2$, by positivity of the zero sum.
Integrate from zero to $h=1/(3\log(2D_F))$ and use $\zeta_F(1+h)\le\zeta_\Q(1+h)^{[F:\Q]}$.

\proofstep{Summing over $\lambda$}
Finally fix $\mathfrak g\mid\mathfrak D$. The possible $\lambda$ lie in $\mathfrak g\mathfrak D^{-1}$.
Every nonzero difference there has absolute field norm at least $\N\mathfrak g/L$. Subdividing the box
\eqref{lam} along one side into boxes of smaller product of side lengths bounds their number by
\[
                    O_{\nabs}(1+Le^{-2t}/\N\mathfrak g).
\]
If a nonzero $\lambda$ occurs, the same norm inequality gives
$\N\mathfrak g\ll_{\nabs} Le^{-2t}$, so the term $1$ can be absorbed.
There are $(\Delta')^{o(1)}$ divisors of $\mathfrak D$. Multiplying the
bound for the number of invariants by \eqref{classcount} and the real
volume per orbit, then dividing by $V_{\mathcal B}^2$, bounds the off-diagonal
probability $P_{\rm off}$ by
\[
 \begin{aligned}
 P_{\rm off}&\ll_{\nabs,O}\frac{(\Delta')^{o(1)}h_F\operatorname{Reg}_F}{V_{\mathcal B}^2}
     \sum_{\mathfrak g\mid\mathfrak D}
          \frac{Le^{-2t}}{\N\mathfrak g}(\N\mathfrak g)^{1/2}\\
 &\ll_{\nabs,O}(\Delta')^{o(1)}\frac{\sqrt{D_F}\,L}{\Delta'}e^{-2t}
        =(\Delta')^{o(1)}D_F^{-3/2}e^{-2t}.
 \end{aligned}
\]
Adding the diagonal contribution proves \eqref{v:sharp-pair}.

\proofpart{ii} Lemma~\ref{v5:enlarge} \textup{(iii)} bounds the product law by $\Delta^{o(1)}$
times the full product law. Apply part \textup{(i)} and use $\Delta'=\Delta^{1+o(1)}$
and $D_F\ge1$.
\end{proof}

\subsection{Short vectors and a choice of lattice bases}
To turn the pair estimate into an invariance statement, we first choose
bases with controlled entries on a set of asymptotically full mass.
Here and below $\lambda_1(x)$ is the Euclidean length of a shortest
nonzero vector in the lattice $x$.

From this point on we also allow $n=2$, $F=k$ and $\Delta\to\infty$.
In that case $M'=M$ since $M$ is an $\ok$-module. We use the saturated
law $\omega_i$ of Lemma~\ref{v:cover} and a fixed integral generator
of $k/\Q$ in \eqref{v:shortmatrix}. We use no tightness assumption
on $\omega_i$.

\begin{lem}\label{v5:frames}
Let $M',\mathcal B$ be as in Lemma~\ref{v5:enlarge}.
\begin{enumerate}
\item Under the full invertible $\mathcal B$-packet, the probability of $\lambda_1\le r$ is at most
$(\Delta')^{o(1)}r^{\nabs}$ for $0<r\le1$.
\item There are $L_i=\Delta^{o(1)}$ tending to infinity such that the sets
$G_i=\{x:\lambda_1(x)\ge L_i^{-1}\}$ satisfy $\omega_i(G_i)=1-o(1)$. On $G_i$ one can choose
measurable oriented row bases $g(x)$ with $\|g(x)\|+\|g(x)^{-1}\|\le\Delta^{o(1)}$.
\end{enumerate}
\end{lem}
\begin{proof}
\textup{(i)} Unfold the count of nonzero vectors of length at most $r$ using the pairs
$(I',x)$ in the proof of Proposition~\ref{pairrel} \textup{(i)}. A vector labelled by
$z\in I'\setminus\{0\}$ gives an integral invertible
$\mathcal B$-ideal $\mathfrak j=z(I')^{-1}$, and
\[
       \prod_j |x_j\sigma_j z|
          =[\mathcal B:\mathfrak j]/\sqrt{\Delta'} .
\]
The triples $(I',x,z)$ modulo field multiplication become $(\mathfrak j^{-1},\sigma(z)x,1)$, with no
remaining unit quotient. For $[\mathcal B:\mathfrak j]\le X_0=r^{\nabs}\sqrt{\Delta'}$ the real volume
for this ideal is $O_{\nabs}((1+\log\Delta')^{\nabs-1})$ by the simplex of nonnegative numbers
$\log(r/|x_j\sigma_j z|)$ with fixed sum. Larger indices contribute~nothing.

We claim that the number of these ideals is at most
$X_0(\Delta')^{o(1)}$ if $X_0\ge1$ and zero otherwise. For a rational
prime $l$ let $\mathcal B_l=\mathcal B\otimes_\Z\Z_l$ and give it
additive Haar probability. A principal integral ideal of index $l^a$
with a nonzero-divisor generator has a set of generators of
additive mass $l^{-a}\rho_l$ in $\mathcal B_l$, where $\rho_l$ is the unit proportion. These sets are
disjoint. Thus the sum of reciprocal indices locally is at most $\rho_l^{-1}\le (1-1/l)^{-\nabs}$.
Multiply over $l\le X_0$, using the elementary Mertens bound, and use local principality and uniqueness
from the localizations. Division by $V_{\mathcal B}$ proves the preliminary estimate.

\proofpart{ii} Apply Lemma~\ref{v5:enlarge} \textup{(iii)}. Since the enlarged lattice
contains the original one rescaled by $h_*^{1/\nabs}$, for each fixed $\epsilon>0$ we have
\[
 \omega_i\{\lambda_1<\Delta^{-\epsilon}\}
 \le \Delta^{o(1)}(\Delta')^{o(1)}(h_*^{1/\nabs}\Delta^{-\epsilon})^{\nabs}=o(1)
\]
by part \textup{(i)}. Letting $\epsilon$ decrease sufficiently slowly gives the stated $L_i$.
On $G_i$ choose measurable row bases
$g(x)$ with entries and inverse entries $\Delta^{o(1)}$. To see the bound, successive minima give $\nabs$
independent rows of length $O_{\nabs}(L_i^{\nabs-1})$. A basis of the containing lattice can be taken of
comparable size by triangular reduction in these coordinates. More explicitly, the containing lattice in
the new coordinates contains $\Z^{\nabs}$, so its successive last-coordinate projections in the
coordinate flag have positive generators at most one, and earlier coordinates of the lifts can be reduced
modulo one. Use the determinant for the inverse and a measurable choice from countably many local frames.
\end{proof}

\subsection{From the pair estimate to invariance under a root group}
Recall that $\mathcal H=H_F(\R)\cap G$ and $u(s)=1+sE_{pj}$. We need a
uniform estimate for varying Borel tests. Their supports need not lie
in a common compact set.

\begin{prop}\label{v:quadrans}
Let $m=2$ and let $p,j$ be any ordered pair of peers.
\begin{enumerate}
\item Suppose the Borel functions $f_i:X\to[-1,1]$ have a common
modulus of continuity along $\mathcal H$, in the sense that
\begin{equation}\label{v:modulus}
  \lim_{\delta\downarrow0}\ \sup_i
     \sup_{\substack{x\in X,\ h\in \mathcal H\\\|h-1\|\le\delta}}
                 |f_i(xh)-f_i(x)|=0.
\end{equation}
Then for every fixed $B>0$, we have
\begin{equation}\label{v:trans}
 \sup_{|s|\le B}
   \left|\int\big(f_i(xu(s))-f_i(x)\big)\,d\omega_i(x)\right|
                         \longrightarrow0 .
\end{equation}
\item The same estimate holds for Borel tests $f_i:Y\to[-1,1]$ if
\eqref{v:modulus} holds for $x\in Y$ and $h\in\mathcal H$ near $1$.
\end{enumerate}
\end{prop}
\begin{proof}
\textup{(i)} We partition the packet first by a choice of frame and
then by successive subdivisions of the expanding coordinate. The pair
estimate will bound the probability of agreement of two independent
labels. This in turn will force most subdivisions to have almost uniform
conditional probabilities.

\proofstep{Choosing a frame in each cell}
Intersect $G_i$ of Lemma~\ref{v5:frames} \textup{(ii)} with the saturated packet,
retaining the notation $G_i$. This does not change its $\omega_i$-measure. In
particular every frame used below is a frame of a packet lattice. Put
$\nu_i=\omega_i|_{G_i}/\omega_i(G_i)$ and choose
$\mathcal R_i=\Delta^{o(1)}$ bounding the norms of the selected frames and their inverses on $G_i$.
Meshing the entries at scale $1/(\mathcal R_i\log\Delta)$ costs $\Delta^{o(1)}$ cells and gives
$\|g(x)^{-1}g(y)-1\|=O_{\nabs}(1/\log\Delta)$ in each cell. Include in the label $C$ the integral matrix
$g(x)C_i g(x)^{-1}$ of \eqref{v:shortmatrix}. Its entries are
$O_{\nabs}(\mathcal R_i^2\|C_i\|)=\Delta^{o(1)}$, so the refined partition still has $\Delta^{o(1)}$
labels. The centralizer calculation in
Lemma~\ref{v5:snap} \textup{(ii)} puts the displacement exactly in $\mathcal H$ when these matrices agree. It therefore commutes with
multiplication by $\OO_F$ and carries the enlarged lattices onto one another, since the rescaling is common.

\proofstep{The expanding coordinate}
Choose one reference frame $g_C$ per nonempty cell. Factor
\[
     g_C^{-1}g(x)=u(s_x)d_x,\quad (d_x)_{pj}=0,\qquad
     s_x=\frac{(g_C^{-1}g(x))_{pj}}{(g_C^{-1}g(x))_{jj}} .
\]
In $\mathcal H$ the $pj$ entry is the only one expanded by conjugation by $a(-tb)$ for $t\ge0$.
Indeed the $jp$ entry contracts and all entries in the other blocks are fixed. Since $(d_x)_{pj}=0$,
$d_x(t)=a(-tb)d_xa(tb)$ is $1+o(1)$ uniformly for $t\ge0$.
The actual displacement at time $t$ between samples $x,y$ in the same cell is
\[
        d_x(t)^{-1}u(e^t(s_y-s_x))d_y(t).
\]
\proofstep{Recording successive digits}
Fix $W>2$ and an integer $J\ge2$. Beginning with $[-W/2,W/2)$,
subdivide each interval into $J$ equal half-open children. Let $D_a$
denote the index of the child containing $s_x$ at the $a$th subdivision.
For the number of digits and the observation times take
\[
   N_i=\left\lfloor\frac{\log\Delta}{5\log J}\right\rfloor,\qquad
   t_a=a\log J .
\]
All $s_x=o(1)$, so they lie in the starting interval. Subdivide each final interval into $K_W$ equal
parts, with $K_W$ fixed so that $W/K_W$ is sufficiently small for the neighborhood $O$ of
Proposition~\ref{pairrel} \textup{(i)}. Write $D_*$ for the final subdivision label,
$\mathcal L_i=(C,D_1,\ldots,D_{N_i},D_*)$ and $T=t_{N_i}$. If the full labels agree then
\[
        e^t|s_y-s_x|\le e^t W J^{-N_i}/K_W\le W/K_W
                    \qquad(0\le t\le T).
\]
Thus the actual displacements of both the original and the enlarged lattices lie in $\mathcal H\cap O$ throughout
$[0,T]$ for large $i$. At the midpoint the same displacement, conjugated through times in $[-T/2,T/2]$,
witnesses the event in Proposition~\ref{pairrel}.

\proofstep{Bounding the probability of identical labels}
Let $\mathcal E_i$ denote enlargement with its common rescaling on the packet, let
$\omega_i'=(\mathcal E_i)_*\omega_i$, and put $\Phi_i=S_{T/2}\circ\mathcal E_i$. Enlargement commutes
with $S_t$, so $\omega_i'$ is stationary. For two independent draws from $\nu_i$, before imposing
agreement of their labels, we~have
\[
  (\Phi_i\times\Phi_i)_*(\nu_i\otimes\nu_i)
        \le \omega_i(G_i)^{-2}\,(\omega_i'\otimes\omega_i').
\]
Apply this domination to the midpoint event, whose inverse image contains every label collision.
Proposition~\ref{pairrel} \textup{(ii)} at time $T/2$ gives
\[
 \begin{aligned}
 \sum_\ell \nu_i\{\mathcal L_i=\ell\}^2
 &\le \omega_i(G_i)^{-2}\Delta^{o(1)}
                \big(\Delta^{-1/2}+e^{-2(T/2)}\big)\\
 &\le J^{-N_i}\exp(o(N_i)).
 \end{aligned}
\]
Indeed $e^{-T}=J^{-N_i}\ge\Delta^{-1/5}$, $\omega_i(G_i)=1-o(1)$ and $\log\Delta=O_J(N_i)$ for fixed $J$.

\proofstep{The entropy deficit of the digits}
Using natural logarithms, Jensen's inequality gives
\[
 \mathsf H_{\nu_i}(\mathcal L_i)
 \ge -\log\sum_\ell \nu_i\{\mathcal L_i=\ell\}^2
 \ge N_i\log J-o(N_i).
\]
The entropy of $C$ is bounded by the logarithm of the number of cells, and the conditional entropy of
$D_*$ is at most $\log K_W$. Together these cost $o(N_i)$. The chain rule therefore gives
\[
  \sum_{a=0}^{N_i-1}
       \left(\log J-\mathsf H_{\nu_i}(D_{a+1}\mid C,D_1,\ldots,D_a)\right)
                              =o(N_i).
\]
Write $p_a$ for the conditional probability vector of the next digit and $U_J$ for the uniform vector on
$J$ symbols. The $a$-th summand equals $\av_{\nu_i}D(p_a\|U_J)$, where $D$ denotes relative entropy. By
Pinsker's inequality and Cauchy--Schwarz,
\[
 \frac1{N_i}\sum_{a=0}^{N_i-1}\av_{\nu_i}\|p_a-U_J\|_1
 \le\left(\frac{2}{N_i}\sum_{a=0}^{N_i-1}
                  \av_{\nu_i}D(p_a\|U_J)\right)^{1/2}=o(1).
\]

\proofstep{Testing a translation}
For $|s|\le B$ put $F_{i,s}(x)=f_i(xu(s))-f_i(x)$. Conjugation by $u(s)$ carries $\mathcal H$ into itself and is
uniformly Lipschitz near the identity for this range of $s$. Thus \eqref{v:modulus} gives a common
modulus for $F_{i,s}$. At time $t_a$, up to a uniform $o(1)$ in the test, the point $S_{t_a}x$ can be replaced by
\[
                        \Gamma g_C a(t_ab)u(J^a s_x).
\]
The omitted right factor is exactly $d_x(t_a)$. Given
$C,D_1,\ldots,D_a$, the variable $J^a s_x$ belongs to an interval of
length $W$ with $J$ children of length $W/J$. Let $\epsilon_B(v)$ be
the supremum of $|F_{i,s}(yu(w))-F_{i,s}(y)|$ over $i,y$, $|s|\le B$
and $|w|\le v$. The common modulus implies $\epsilon_B(v)\to0$ as
$v\downarrow0$.

Replace the conditional distribution in each child of positive weight
by normalized length. This changes the integral by at most
$\epsilon_B(W/J)$. Replacing the weights by $U_J$ then costs at most
$2\|p_a-U_J\|_1$, including children of zero original weight. The
resulting average over the parent interval has absolute value at most
$2B/W$, since the interval and its translate by $s$ have symmetric
difference of length at most $2|s|$.

Since $\omega_i(G_i)\to1$, the total variation distance between
$\nu_i$ and $\omega_i$ tends to zero. By stationarity of $\omega_i$,
\[
 \int F_{i,s}\,d\omega_i
   =\frac1{N_i}\sum_{a=0}^{N_i-1}\int F_{i,s}(S_{t_a}x)\,d\nu_i(x)+o(1)
\]
uniformly for $|s|\le B$. The preceding mean bound for the digit errors gives, for each fixed $W,J$,
\[
 \limsup_i\ \sup_{|s|\le B}\left|\int F_{i,s}\,d\omega_i\right|
                 \le \frac{2B}{W}+\epsilon_B(W/J).
\]
Let $J\to\infty$ at fixed $W$, then let $W\to\infty$. This proves \eqref{v:trans}.

\proofpart{ii} The measure $\omega_i$ is supported on $Y$,
and each reference frame represents a point of $Y$. The diagonal and root translations above
preserve $Y$, as do the factors $d_x(t)$, which belong to $\mathcal H$ near $1$ and thus to $H_0$.
All comparisons in \eqref{v:modulus} therefore take place inside $Y$.
\end{proof}

\subsection{Excluding fixed sets for quadratic blocks}
We apply the translation estimate to tests obtained by thickening the
sets in Lemma~\ref{line} along $\mathcal H$.

\begin{prop}\label{small}
For $m=2$ and $n\ge3$, $\omega(\Fix(a))=0$ for the elements of Proposition~\ref{v:proper} \textup{(ii)}.
\end{prop}
\begin{proof}
Suppose $\omega(\Fix(a))>0$. Choose $p,j,c,O_1,E_i^*$ as in
Lemma~\ref{line}. Use $u(s)=1+sE_{pj}$ for this ordered pair and take
$\eta_i$ from \eqref{loss}. By inner regularity choose compact $E_i\subset E_i^*$
with $\omega_i(E_i)\ge c/2$. Fix $B>0$ small enough that
$u([-2B,2B])\subset O_1$. Take $\delta>0$ so small that
$h_1^{-1}u(s)h_2\in O_1$ whenever $|s|\le2B$ and
$\|h_a-1\|\le\delta$ for $a=1,2$. Writing $t_+=\max(t,0)$, define
\[
 f_i(x)=\sup\big(\{(1-\|h-1\|/\delta)_+: h\in \mathcal H,\ xh\in E_i\}\cup\{0\}\big).
\]
For $0<\epsilon\le1$, the set $\{f_i\ge\epsilon\}$ is the product of $E_i$ and the compact set
$\{h^{-1}:h\in \mathcal H,\ \|h-1\|\le(1-\epsilon)\delta\}$, so $f_i$ is Borel. When $x$ is replaced by
$xg$ for $g\in \mathcal H$ near $1$, the witness $h$ is replaced by $g^{-1}h$. For $\|h-1\|\le\delta$ this
changes the weight by $O(\|g-1\|/\delta)$. Reversing the roles gives \eqref{v:modulus}.

Since $f_i=1$ on $E_i$, Proposition~\ref{v:quadrans} \textup{(i)} gives
$\int f_i(xu(s))\,d\omega_i(x)\ge c/2-o(1)$ uniformly for $|s|\le B$.

If $s_1,s_2\in[-B,B]$ satisfy $f_i(xu(s_a))>0$ for $a=1,2$, choose
$h_a\in \mathcal H$ within $\delta$ of 1 such that $xu(s_a)h_a\in E_i$.
Their displacement $h_1^{-1}u(s_2-s_1)h_2$ belongs to $\mathcal H\cap O_1$. By \eqref{loss},
\[
                  |s_2-s_1|\le\eta_i+O_B(\delta).
\]
For each $x$, the positive set of $s\mapsto f_i(xu(s))$ in $[-B,B]$ therefore has diameter
at most $\eta_i+O_B(\delta)$. Integrating first in $s$ gives
\[
 Bc-o(1)\le \int_X\int_{-B}^B f_i(xu(s))\,ds\,d\omega_i(x)
             \le \eta_i+O_B(\delta).
\]
Let $i\to\infty$ and then $\delta\downarrow0$ to contradict $Bc>0$.
\end{proof}

\subsection{The equidistribution criterion on the real quotient}\label{v:conclusion}
The two cases for the block size are now complete. We first identify
the limit of the centrally averaged measures and then return to the
original packets.

\begin{proof}[Proof of Theorem~\ref{v:main} \textup{(i)}]
Necessity is Proposition~\ref{v5:necessary}. For sufficiency assume
\eqref{v:height} and, when $r>0$, \eqref{v:tors}.

\proofstep{Identifying the limit on the base}
Starting with any subsequence, apply Proposition~\ref{v5:limits}
\textup{(i)} to obtain a weak limit $\omega$ of the saturated measures.
Pass to the subsequence of Lemma~\ref{slow}, keeping this limit.
Proposition~\ref{v:proper} \textup{(ii)} places almost every non-Haar
ergodic component on one of a countable family of fixed sets $\Fix(a)$.

Fix one such $a$. For $m\ge3$, Proposition~\ref{big} gives
$\omega(\Fix(a))=0$ by separating two points along a root direction.
For $m=2$, Proposition~\ref{small} gives the same conclusion by averaging
over root translations. The subsequences in these arguments may depend
on $a$, since the measure $\omega$ is already fixed. Countability now
gives measure zero for the union. Thus almost every component is $m_Y$
and $\omega=m_Y$. As the initial subsequence was arbitrary, the
saturated measures converge to $m_Y$.

\proofstep{Returning to the original packet}
Lemma~\ref{v:cover} \textup{(iii)} gives
$\lambda_{K_i,M_i}\to m_{P,0}$. This proves the assertion for $r=0$.
For $r>0$, Theorem~\ref{v:lift} \textup{(i)} and \eqref{v:tors} give
$\lambda_{K_i,M_i,\bx_i}\to m_{P,r}$. The lifting theorem used only
the convergence on the base as a hypothesis, so this completes the
proof of part \textup{(i)}. Parts \textup{(ii)} and \textup{(iii)}
are proved in Appendix~\ref{v:adelic}.
\end{proof}

\subsection{Relative degree two on the unmarked space}
This is the split real setting of the quadratic Duke problem. Compare the entropy and cusp arguments of
\cite[\S\S4--5]{Duke} over $\Q$ and the uniform pair estimate of \cite[Theorem 1.8]{WY}. We give the
deduction for the specified norm-one packets using the stronger class of tests in Proposition~\ref{v:quadrans}.

\begin{cor}\label{v:puretwo}
Allow $n=2$, $r=0$ in the setup of Section~\ref{v:intro}.
\begin{enumerate}
\item The norm-one laws on $X_{P,0}$ converge to Haar if and only if $\Delta\to\infty$,
equivalently \eqref{v:height}.
\item The same criterion holds at every fixed finite level and on the adelic $\SL_2$ quotient.
\end{enumerate}
\end{cor}
\begin{proof}[Proof of Corollary~\ref{v:puretwo} \textup{(i)}]
Necessity follows from the fixed-set argument of Proposition~\ref{v5:necessary} \textup{(i)},
which only uses $n\ge2$. The equivalence of \eqref{v:height} with growth of $\Delta$ follows from
Proposition~\ref{v5:indices} \textup{(iii)} with $n=2$.

For sufficiency take $F=k$ and let $\omega_i$ be the saturated law on
$Y$ from Section~\ref{v:center}. Here $\mathcal B=\mathcal O$ and $h_*=1$.
The covering and \eqref{domination} use \eqref{v:sizes}, Lemma~\ref{knot}
and the local norm indices, all valid for $n=2$. The residue comparison
in Section~\ref{v:eulerpart} holds in bounded absolute degree, including
degree two. Thus Lemma~\ref{v5:frames} and
Proposition~\ref{v:quadrans} apply before we know tightness. We prove
tightness directly because the local Fourier estimate used for
Proposition~\ref{pos} assumes $n>2$.

\proofstep{A line determined by short vectors}
There exists $\epsilon_0>0$ depending only on $k,P$ such that any two nonzero vectors of length below
$\epsilon_0$ in a lattice $x\in Y$ span the same $k$-line in its rational structure. Indeed if their
preimages in $P$ are independent over $k$, their determinant belongs to $\ip\setminus\{0\}$. The product
of the absolute block determinants after taking the real images is at least $b_P^{-1}\N\ip$, since the
product of the determinants of the group elements is one. For two such short vectors this product would
be at most $\epsilon_0^{2d_0}$. Choose $\epsilon_0$ so that
$\epsilon_0^{2d_0}<b_P^{-1}\N\ip$.

A nonzero vector has nonzero projection to every real block. Fix a
block $\tau$ and, whenever $\lambda_1(x)<\epsilon_0$, denote by
$\mathcal L(x)\in\mathbb P^1(\R)$ the row line in this block of a
shortest vector. This is a Borel choice independent of ties. For $h$ in a fixed
compact subset of $H_0$, once $\lambda_1(x)$ is sufficiently~small,
\[
                  \mathcal L(xh)=\mathcal L(x)h_\tau .
\]
In fact the image of the shortest vector is still shorter than $\epsilon_0$, as is a shortest vector at $xh$.

\proofstep{Excluding escape of mass}
If mass escapes, pass to a vaguely convergent subsequence with limiting mass $1-\rho<1$. By compactness
of the sets $\{\lambda_1\ge r\}$ in $Y$, there are $r_i\downarrow0$ so slowly that for each fixed $c>0$,
\[
                \omega_i\{\lambda_1\le c r_i\}\longrightarrow\rho.
\]
For instance choose a decreasing sequence of radii avoiding all atoms of the limiting length law at
positive rational multiples, diagonalize over those multiples, and use monotonicity. Let
$\chi:[0,\infty)\to[0,1]$ be continuous, one up to 1 and zero from 2 on. Push
$\chi(\lambda_1/r_i)\omega_i$ to the line in the chosen block, discarding finitely many initial indices.
Take any weak limit $\eta$ there. Its mass is $\rho$.

For any real continuous $\phi$ of absolute value at most one on the projective line the functions
\[
                  f_i(x)=\chi(\lambda_1(x)/r_i)\phi(\mathcal L(x))
\]
extended by zero satisfy \eqref{v:modulus} on $Y$. Indeed the shortest length changes by a factor
$1+O(\|h-1\|)$ and, whenever either cutoff is nonzero, the line transforms by the indicated block action.
For any fixed root translation in this block, the difference between the two cutoffs is supported in
$c_1 r_i\le\lambda_1\le c_2 r_i$ for fixed positive $c_1,c_2$, a set of vanishing mass. Thus
Proposition~\ref{v:quadrans} \textup{(ii)} makes $\eta$ invariant under both opposite unipotent groups. Invariance under one forces
a finite measure to be supported at its unique fixed line, since on the complement the action is by
translations of $\R$. The two fixed lines are different. This contradicts $\rho>0$.

\proofstep{Identifying the limiting probability}
Every limit on $Y$ is now a probability. Applying \eqref{v:trans} to fixed compactly supported continuous
tests gives invariance under all block root groups, which generate $G_k$. Together with the central
invariance this gives Haar probability on $Y$. Apply Lemma~\ref{v:cover} \textup{(iii)}
to get convergence on $X_{P,0}$. Part \textup{(ii)} follows in Appendix~\ref{v:adelic}.
\end{proof}

\appendix

\section{Adelic levels and the full packet}\label{v:adelic}
We identify the real packet as the projection of an adelic measure
and deduce Theorem~\ref{v:main} \textup{(ii)} and
Corollary~\ref{v:puretwo} \textup{(ii)} by passage to finite covers.
We then prove Theorem~\ref{v:main} \textup{(iii)} and determine the
additional condition on the determinant over a general ground field.

\subsection{Projection to the real quotient}
Return to the column convention of Section~\ref{v:results}. Write
$\A_{k,f}$ for the finite adeles of $k$. Let
\[
 \PP=\SL_n\ltimes(\mathbb G_a^n)^r,\qquad
 (g,z)(h,w)=(gh,z+gw),\qquad
 X^{\rm ad}=\PP(k)\backslash\PP(\A_k).
\]
For a compact open subgroup $L\subset\PP(\A_{k,f})$ the quotient at
level $L$ is $X^{\rm ad}/L$. Let $\operatorname{Aut}(\wh P)$ be the
group of finite adelic linear maps preserving $\wh P$ and let the
superscript $1$ denote determinant one. Our initial level is
\[
             K_0=\operatorname{Aut}^{1}(\wh P)\ltimes(\wh P)^r.
\]

Extend $\vartheta$ to $k^n\to K$ and use it to represent $T$ on $k^n$
by multiplication. Choose $y\in K^r$ representing $\bx$ modulo $M^r$.
With $c_j,B_\tau$ from \eqref{v:normal}, take $(g,\xi)$ given by
\[
  g_f=1,\qquad g_{\infty,\tau}^{-1}=\diag(c_j)_{j\mid\tau} B_\tau,
  \qquad \xi_\infty=0,\qquad \xi_f=-\vartheta^{-1}y .
\]
We keep this lift $y$ in the adelic representative. At level $K_0$ its
class modulo $M^r$ will suffice.

\begin{lem}\label{v5:adelic}
Let $(g,\xi)$ be associated with the lift $y$ of $\bx$ as above.
\begin{enumerate}
\item We have $g\in\SL_n(\A_k)$. For $t$ Haar on $[T]$, the law of $[(tg,t\xi)]$ on
$\PP(k)\backslash\PP(\A_k)$ is $A_k$-invariant.
\item The quotient at level $K_0$ identifies with $X_{P,r}$. Under this identification the law
in part \textup{(i)} projects to $\lambda_{K,M,\bx}$.
\end{enumerate}
\end{lem}
\begin{proof}
\textup{(i)} Equation~\eqref{v:normal} gives $\det g_{\infty,\tau}=1$ at every real place.
Changing $t$ by an element of $T(k)$ amounts to rational left multiplication. Right
translation by an element $a$ of $A_k$ replaces $t_\infty$ by $t_\infty g_\infty a g_\infty^{-1}$.
The conjugated factor belongs to $T(k_\infty)$ by the formula for $g_\infty^{-1}$, and the
real translation coordinate is zero. Haar invariance on $[T]$ proves the assertion.

\proofpart{ii} Strong approximation for $\SL_n$ and additive approximation give real
representatives at level $K_0$. Their residual rational left action is by
$\Gamma_P\ltimes P^r$. The map $(h,z)\mapsto(h^{-1}\sigma P,h^{-1}z\bmod h^{-1}\sigma P)$
therefore identifies this quotient with $X_{P,r}$.

To compute this map on the packet, choose $b\in(k^n)^r$ with
$b\equiv-t_f\xi_f\bmod(t_f\wh P)^r$ by additive approximation. Choose
$d\in\SL_n(k)$ with $dt_f\wh P=\wh P$ by strong approximation. Then
$(d,db)(tg,t\xi)$ has finite part in $K_0$ and real part
$(dt_\infty g_\infty,db)$. The inverse real linear part therefore
sends $\sigma P$ and $db$ to
\[
 g_\infty^{-1}t_\infty^{-1}\sigma(k^n\cap t_f\wh P),
       \qquad g_\infty^{-1}t_\infty^{-1}\sigma b ,
\]
respectively. For every $w\in k^n$ the embedding coordinates satisfy
\[
   g_\infty^{-1}t_\infty^{-1}\sigma(w)=d_t\,\sigma(\vartheta(w)).
\]
Also $\vartheta(b)\equiv t_f y\bmod(t_f\wh M)^r$. Thus the two images give
$\Lambda_t$ and $\bx_t$ as in Section~\ref{v:conventions}. A different
choice of $y$ changes the lifted marks only by lattice vectors at this
level.
\end{proof}

\subsection{Lifting through a finite cover}
We pass from the real quotient to principal congruence levels.
The argument applies to both the marked and the unmarked packets.

\begin{proof}[Proof of Theorem~\ref{v:main} \textup{(ii)} and Corollary~\ref{v:puretwo} \textup{(ii)}]
\proofstep{Ergodicity at principal congruence levels}
For a nonzero ideal $\mathfrak a\subset\ok$ let $K(\mathfrak a)$ be the
subgroup of $K_0$ whose linear part is the identity modulo $\mathfrak a$
and whose translation lies in $(\mathfrak a\wh P)^r$. Write
$\Gamma_P(\mathfrak a)$ for the corresponding congruence subgroup of
$\Gamma_P$. Strong approximation for $\SL_n$ and additive approximation
identify $X^{\rm ad}/K(\mathfrak a)$ with the real suspension over
$G_k/\Gamma_P(\mathfrak a)$ with fiber
$(k_\infty^n/\sigma(\mathfrak a P))^r$. This is a finite cover of
$X_{P,r}$.

Haar probability on this cover is $A_k$-ergodic. Indeed the Mautner
argument makes every $A_k$-invariant $L^2$ function invariant under all
real root groups, hence under $G_k$. The remaining fiber function is
invariant under $\Gamma_P(\mathfrak a)$. If $r>0$, every nonzero
Fourier index has an infinite orbit under integral shears in this
subgroup. Its Fourier coefficient is constant on that orbit and must
vanish by square summability. When $r=0$ the fiber is a point.

\proofstep{Sufficiency}
By Lemma~\ref{v5:adelic} \textup{(ii)}, the real convergence in
Section~\ref{two} gives convergence at level $K_0$. Properness of each
finite covering gives tightness upstairs. Each subsequential limit
projects to Haar measure and is dominated by the degree of the cover
times Haar probability upstairs, by the local argument in the proof
of Lemma~\ref{v:cover} \textup{(iii)}. Its density is $A_k$-invariant
by Lemma~\ref{v5:adelic} \textup{(i)} and hence constant by ergodicity.
This works for every fixed $\mathfrak a$ and every sequence of rational~lifts.

The projection to level $K_0$ is proper because $K_0$ is compact, so
the laws are tight on $X^{\rm ad}$ as well. The subgroups $K(\mathfrak a)$
form a neighborhood basis at the identity in the finite adelic group.
Averaging a continuous compactly supported test over these subgroups
approximates it uniformly by tests at finite levels. This proves
convergence on $X^{\rm ad}$ and hence at every fixed compact open~level.
\proofstep{Necessity}
Either obstruction in Proposition~\ref{v5:necessary} gives a closed
Haar-null set at level $K_0$
carrying an entire subsequence. For another fixed compact open level $L$, pull that set back to
$K_0\cap L$ and project to $L$. Both maps are proper finite coverings preserving the Haar measure class
on local sheets. The right finite adelic action is free before passing to levels, since a rational left
compensator with trivial real part is the identity. The projected obstruction is therefore closed and
Haar-null. This proves necessity at every such level and on the adelic quotient.
\end{proof}

\subsection{The full packet over the rationals}\label{v:classpacket}
We decompose the full packet into translates of norm-one packets
and apply the real criterion uniformly over the cosets.

\begin{proof}[Proof of Theorem~\ref{v:main} \textup{(iii)}]
\proofstep{Transport on a coset of the norm-one torus}
For $k=\Q$ use the formulas of Section~\ref{v:conventions} with the group
$C_K^1$ of idele classes of absolute module one in place of $[T]$. Fix
a representative $s$ of a coset $s[T]$. Put $M'=K\cap s_f\wh M$ and
take $\bx'\in(K/M')^r$ represented by $y'\in K^r$ satisfying
$y'\equiv s_f y\bmod(\wh M')^r$. At every finite place multiplication by
$s_f$ identifies the old module with the new one. In particular the
multiplier order and all row orders are~unchanged.

By the module condition on $s$, the ratio of the absolute
covolumes of $M'$ and $M$ is $|\prod_j s_{\infty,j}|$. After choosing the sign of a basis,
the real scales $c_j/s_{\infty,j}$ therefore satisfy \eqref{v:normal} for $M'$.

Consequently the law on $s[T]$ is the norm-one packet associated with
$(M',\bx')$ and these scales.

\proofstep{Uniformity in the coset}
Assume \eqref{v:height} and \eqref{v:tors}. Part \textup{(i)} gives
convergence along every sequence of cosets. For a fixed test this
convergence is uniform in the coset, since a
failure of uniformity would give a violating sequence. Integration over the cosets proves
convergence for the full packet and for arbitrary mixtures of its coset laws.

Conversely, when either condition fails, the unit or row used in Proposition~\ref{v5:necessary}
works simultaneously on every coset of the same subsequence. The full
laws on that subsequence are therefore supported on one closed null set.

In this argument the full law averages the transported tuple over the
finite units as well. Choosing one marked representative per ideal class
need not give this average.
\end{proof}

\smallskip\noindent\emph{Full ideal-class packets.}
Take $k=\Q$, $P=\Z^n$, $M=\OO_K$ and $r=0$.
The finite units act trivially on the unmarked lattice, and the map
\[
 C_K^1/\widehat{\OO}_K^{\,\times}\longrightarrow\operatorname{Cl}(K),
 \qquad [s]\longmapsto [K\cap s_f\widehat{\OO}_K]
\]
is onto, since one can adjust the absolute module at infinity.
For a principal ideal, division by a generator leaves a finite unit
and a real component of absolute module one. The generator is unique
up to a global unit, so the kernel is
$\OO_K^\times\backslash\{u\in(\R^\times)^n:\prod_j|u_j|=1\}$.
Thus the full law gives equal weight to each ideal class and uses
normalized invariant measure on its real orbit, including all signs.
For the relation between adelic torus orbits and packets of real
orbits, see also \cite[\S5]{ELMV}.

For a sequence of totally real fields $K_i$ of fixed degree $n\ge2$,
these packets equidistribute if and only if no field $E$ of degree
greater than one over $\Q$ embeds into $K_i$ for infinitely many $i$.
Indeed, Proposition~\ref{v5:examples} \textup{(i)} identifies this
condition with \eqref{v:height}. For $n\ge3$ apply
Theorem~\ref{v:main} \textup{(iii)}. For $n=2$ each coset above gives
a norm-one packet attached to a fractional ideal of $\OO_{K_i}$,
so its multiplier order is still $\OO_{K_i}$. Under \eqref{v:height},
Corollary~\ref{v:puretwo} \textup{(i)} gives convergence for every
sequence of cosets, hence uniformly for each fixed test function.
Averaging gives convergence of the full packets. If \eqref{v:height}
fails, the same unit as in the proof of Proposition~\ref{v5:necessary}
\textup{(i)} preserves every fractional ideal along an infinite
subsequence. The corresponding full packets are supported on a single
closed Haar-null fixed set.

\subsection{The determinant over the ground field}
For general $k$, the norm of an idele class determines the fiber in
which its coset is distributed. To keep this information, let
$\widetilde{\PP}=\GL_n\ltimes(\mathbb G_a^n)^r$ and let
$\widetilde{\PP}(\A_k)^1$ consist of the elements $(g,z)$ with
$|\det g|_{\A_k}=1$. Define
\[
 \widetilde X=\widetilde{\PP}(k)\backslash\widetilde{\PP}(\A_k)^1,\qquad
 \pi:\widetilde X\longrightarrow C_k^1,\qquad \pi[(g,z)]=[\det g].
\]
For $y\in C_k^1$, choose $\tilde g\in\widetilde{\PP}(\A_k)^1$ with
determinant class $y$. Write $m_y$ for the pushforward of Haar
probability on $X^{\rm ad}$ by $[h]\mapsto[h\tilde g]$.

\begin{lem}\label{v5:fibers}
For each $y\in C_k^1$ choose a lift as above.
\begin{enumerate}
\item The measure $m_y$ is independent of the lift and supported on $\pi^{-1}(y)$.
\item The measures $m_y$ depend weakly continuously on $y$. Their integral against Haar probability
on $C_k^1$ is Haar probability on $\widetilde X$.
\end{enumerate}
\end{lem}
\begin{proof}
\textup{(i)} The fiber over $1$ is the $\PP$ quotient, since a principal determinant can
be removed by rational left multiplication. Any element with principal determinant is
a product of a rational element and an element of $\PP(\A_k)$. Its right action on this
fiber is thus a rational conjugation followed by a right translation. Both preserve Haar
probability. Two lifts of $y$ differ by such a factor on the left.

\proofpart{ii} Local continuous lifts exist since $k^\times$ is discrete in the ideles and
$d\mapsto\diag(d,1,\ldots,1)$ lifts the determinant. Continuity follows by dominated
convergence on the fiber over $1$. Right translation by an element of determinant class
$z$ carries $m_y$ to $m_{yz}$ by part \textup{(i)}. The integral against Haar probability
on $C_k^1$ is therefore a right-invariant probability on $\widetilde X$.
\end{proof}

For each $i$ and each $s\in C_{K_i}^1$, choose an idele representative,
still denoted by $s$, and let
\[
    \lambda_{i,s}=\Law\bigl([(stg,st\xi)]\bigr)
               \quad\text{on }\widetilde X,\qquad t\ \text{Haar on }[T].
\]
Here $s$ acts by multiplication via $\vartheta$, and
$(g,\xi)$ is the representative of Lemma~\ref{v5:adelic}. Changing the
idele representative acts by rational left multiplication. Write
$[N_{K_i/k}s]$ for the class of its relative norm in $C_k^1$.
As in Theorem~\ref{v:main}, condition \eqref{v:tors} is vacuous if $r=0$.
\Needspace{16\baselineskip}
\begin{cor}\label{v:full}
Let $(K_i,M_i,\bx_i)$ be as in Theorem~\ref{v:main}.
\begin{enumerate}\item
Assume \eqref{v:height} and \eqref{v:tors}. For every $f\in C_c(\widetilde X)$,
\[
 \sup_{s\in C_{K_i}^1}
 \left|\int f\,d\lambda_{i,s}-\int f\,dm_{[N_{K_i/k}s]}\right|\longrightarrow0 .
\]
\item For the full law with $s$ Haar on $C_{K_i}^1$, convergence to Haar on $\widetilde X$ holds if and only if
\eqref{v:height}, \eqref{v:tors} and the following determinant condition all hold.
\begin{equation}\label{v:detcond}\tag{D}
 \begin{gathered}
 \text{No fixed nontrivial cyclic extension of $k$ admits a $k$-embedding}\\
 \text{into $K_i$ on an infinite subsequence.}
 \end{gathered}
\end{equation}
\item For maximal-order ideals \eqref{v:height} already implies \eqref{v:detcond}.
\end{enumerate}
\end{cor}
\begin{proof}
\textup{(i)} The determinant class is $[N_{K/k}s]$, since
$\det g=\det t=1$ and multiplication by $s$ has determinant $N_{K/k}s$.
Fix an arbitrary sequence of cosets and suppress the index $i$.

\proofstep{Moving to the fiber over $1$}
Choose idele lifts $d$ of these determinant classes in one compact set,
using local continuous sections and compactness of $C_k^1$. Put
$D_d=\diag(d,1,\ldots,1)$ and translate the packet on the right by
$(D_d^{-1},0)$. At
$t=1$ remove the principal determinant on the left by a rational linear map $a$. The new linear part
$a s g D_d^{-1}$ has determinant one. After a further left multiplication by an element of $\SL_n(k)$,
absorbed into $a$, its finite part $u_f$ preserves $\wh P$ by strong approximation. The torus is now
conjugated by $a$ and is described by
\[
      \vartheta'=\vartheta a^{-1},\qquad
      M'=\vartheta' P,\qquad
      \wh M'=s_f\vartheta(D_{d,f}^{-1}\wh P).
\]
The last equality follows by applying $\vartheta'$ to $u_f\wh P$. The inverse real part is
$D_{d,\infty}g_\infty^{-1}s_\infty^{-1}a^{-1}$, the required diagonal rescaling of $\sigma\vartheta'$
with determinant one.

\proofstep{Transporting the chosen lift of the tuple}
Right translation by $(u_f^{-1},0)$ at the finite places removes the
finite linear factor at $t=1$. Recall that $y\in K^r$ represents $\bx$
in the original adelic law. At $t=1$ the resulting finite
translation is $-(\vartheta')^{-1}s_f y$. Choose $y'\in K^r$ with
$y'\equiv s_f y\bmod (\wh M')^r$ by additive approximation. Use the actual lift $y$
here, since $s_f\wh M$ and $\wh M'$ may differ. Right translation at the finite
places by
\[
              (1,(\vartheta')^{-1}(s_f y-y'))\in K_0
\]
now gives the representative with finite mark $-(\vartheta')^{-1}y'$ at $t=1$.
The archimedean translation is still zero. Both right translations work for the
entire packet since the remaining parameter acts on the left through the conjugated
torus.

\proofstep{Comparing the two multiplier orders and the row orders}
For an integer $b\ge1$ independent of the index, compactness of the lifts gives
\[
                  b s_f\wh M\subseteq\wh M'\subseteq b^{-1}s_f\wh M .
\]
For each row let $q,q'$ be its orders for $y\bmod M$ and $y'\bmod M'$.
The first inclusion gives $q'\mid bq$, the second gives $q\mid bq'$.
Also, if $\alpha\in\mathcal O(M')$, then
$b^2\alpha s_f\wh M\subseteq b\alpha\wh M'\subseteq b\wh M'\subseteq s_f\wh M$.
Hence $b^2\mathcal O(M')\subseteq\mathcal O(M)$. As multiplication by $b^2$
preserves the complement of $k$, both \eqref{v:height} and \eqref{v:tors}~persist.

Apply Theorem~\ref{v:main} \textup{(ii)} on the fiber over $1$. All right translations used
lie in fixed compact sets. From any subsequence we may therefore extract one on which these
translations converge. Undoing them gives the asserted comparison along this further subsequence,
by continuity of translates of $f$ in the uniform norm and Lemma~\ref{v5:fibers}.
This proves convergence along every sequence of cosets, hence uniformity in $s$.

\proofpart{ii} Let $B_i=N_{K_i/k}C_{K_i}^1\subset C_k^1$. The full
law projects to Haar probability on $B_i$. Under \eqref{v:height} and
\eqref{v:tors}, the uniform estimate in part \textup{(i)} permits us
to integrate over $s$. By Lemma~\ref{v5:fibers} \textup{(ii)}, convergence
of the determinant laws to Haar on $C_k^1$ then suffices. Conversely this
convergence is necessary by projection.

For a continuous character of $C_k^1$, its integral over $B_i$ is one
if it annihilates $B_i$ and zero otherwise. Density of finite linear
combinations of characters reduces convergence to the requirement that
no fixed nontrivial character annihilate infinitely many $B_i$.
Lemma~\ref{knot} \textup{(ii)} identifies the annihilator of $B_i$ with
the character group of the largest abelian subextension in $K_i/k$.
A nontrivial character cuts out a
cyclic extension of $k$, and each such extension has a faithful character. This proves the equivalence
with \eqref{v:detcond}.

It remains to prove necessity of \eqref{v:height} and \eqref{v:tors}
without assuming either one. Pass to the level
$\operatorname{Aut}(\wh P)\ltimes(\wh P)^r$. To a representative
$(h,z)$ associate the lattice and tuple
\[
 \Lambda=h_\infty^{-1}\sigma(k^n\cap h_f\wh P),\qquad
 h_\infty^{-1}(z_\infty+\sigma w)\bmod\Lambda^r,\qquad
 w\equiv-z_f\bmod(h_f\wh P)^r,\quad w\in(k^n)^r .
\]
Additive approximation gives $w$, unique modulo $(k^n\cap h_f\wh P)^r$. Rational left multiplication and the indicated right
level preserve these data. Locally one can hold $h_f\wh P$ and the
coset of $w$ fixed, so the map is continuous. On the packet the
finite lattice corresponds under $\vartheta$ to $(st)_f\wh M$, and
$\vartheta(w)\equiv(st)_f y\bmod ((st)_f\wh M)^r$.

If \eqref{v:tors} fails, a fixed nonzero row vanishes on the entire
transported tuple along a subsequence. If \eqref{v:height} fails,
the fixed unit of Proposition~\ref{v5:necessary} \textup{(i)}
preserves $(st)_f\wh M$ for every $s,t$, so the same noncentral real
diagonal matrix fixes every resulting lattice along a subsequence.
Both conditions on the lattice and tuple are closed. In each local
real chart the first is null by varying $z_\infty$, and the second
is null by the proper centralizer argument of that proposition,
varying the determinant-one part of $h_\infty$. Thus neither
subsequence can converge to Haar.

\proofpart{iii} If \eqref{v:detcond} fails, a fixed nontrivial cyclic extension of $k$ embeds in
infinitely many $K_i$. For maximal-order ideals this contradicts \eqref{v:height} by
Proposition~\ref{v5:examples} \textup{(i)}.
\end{proof}

\Needspace{10\baselineskip}
\section{A uniform bound for one marked point}\label{v:singleappendix}
We prove Proposition~\ref{v:approach}~\textup{(ii)}. The estimate
\eqref{v:tuple} for a single point contains the error $L(y)^{-d_0}$.
For a nonzero point of small order we remove this term by counting
vectors in the larger module $M+\ok y$. To obtain a bound that
tends to zero with the radius even when $\Delta$ is fixed, we
average over finite norm-one units. The required estimate for a
unit orbit is Proposition~\ref{v:traceorbit} below.

Throughout this appendix $K/k$ is totally real of degree $n\ge3$.
We use the transport of Section~\ref{v:conventions} and the distance
$\delta_t$ of Section~\ref{v:zero}. In particular $\mathcal O$ is the
multiplier order of $M$, $\Delta=|\disc\mathcal O|$ and
$b_P=\covol(\sigma P)$. All compact groups in this appendix carry
Haar probability. We identify $k_\infty^n$ with $\R^{\nabs}$ as in
Section~\ref{v:results}, and put $\T=\R/\Z$.

\subsection{Moving a point on a fixed torus}\label{v:oneplace}
Fix $t$ and a point $y\in K/M$. Set $\Lambda=b_P^{-1/\nabs}\Lambda_t$
and let $\lambda_1(\Lambda)$ denote its shortest nonzero vector length.
We shall vary the finite component of $t$ by elements of the compact group
\[
       V_M=\{u\in\widehat{\mathcal O}^{\,\times}: N_{K/k}u=1\}.
\]
Here $\widehat{\mathcal O}=\prod_{v\ \mathrm{finite}}\mathcal O_v$,
where $\mathcal O_v=\mathcal O\otimes_{\ok}\ok_v$.
For $u\in V_M$ write $tu=(t_\infty,t_fu)$ and put
$z_{tu}=b_P^{-1/\nabs}y_{tu}\bmod\Lambda$.

\begin{lem}\label{v5:transport}
Let $u\in V_M$.
\begin{enumerate}
\item Inserting $u$ in the finite component of $t$ preserves the lattice $\Lambda$.
\item The transported point has the same additive order as the original point, both at $t$
and at $tu$. The transport at $t$ factors through the isomorphisms
\[
 K/M\simeq \A_{K,f}/\widehat M
       \xrightarrow{\ \times t_f\ }\A_{K,f}/t_f\widehat M
       \simeq K/M(t)
\]
followed by the real embedding and rescaling into the normalized fiber.
\end{enumerate}
\end{lem}
\begin{proof}
\textup{(i)} We have $t_fu\wh M=t_f\wh M$, hence $M(tu)=M(t)$. The real scaling is unchanged.

\proofpart{ii} The outer identifications follow by additive approximation. Multiplication by $u$
is an automorphism of $\A_{K,f}/\wh M$ since $u\wh M=\wh M$.
The final map has kernel $M(t)$ on $K$ by the definition of $\Lambda_t$, so it is injective
on $K/M(t)$ and preserves orders.
\end{proof}

We identify each local summand with its image in the fiber at the fixed
parameter $t$ via the isomorphisms of Lemma~\ref{v5:transport}.

\begin{lem}\label{v:dualbasis}
Let $\Lambda^\vee$ be the Euclidean dual of $\Lambda$.
\begin{enumerate}
\item There is a basis of $\Lambda^\vee$ whose vectors have length $O_{\nabs}(1/\lambda_1(\Lambda))$.
\item For every point of prime power order, some vector of this basis pairs with the point
to give a circle element of the same order.
\end{enumerate}
\end{lem}
\begin{proof}
\textup{(i)}
Choose independent $v_1,\ldots,v_{\nabs}\in\Lambda$ with product of lengths $O_{\nabs}(1)$ by Minkowski's
second theorem. Their absolute determinant $D_1$ is a bounded positive integer since $\Lambda$ is
unimodular. The cofactor vectors $w_i$ with $\langle w_i,v_j\rangle=D_1\one_{i=j}$ belong to
$\Lambda^\vee$ by integrality of determinants and satisfy $\|w_i\|\ll_{\nabs}1/\lambda_1(\Lambda)$.
Evaluation on the $v_j$ identifies $\Lambda^\vee$ with a subgroup
between $D_1\Z^{\nabs}$ and $\Z^{\nabs}$. Since $D_1$ is bounded,
there are only finitely many such subgroups in fixed dimension.
Choose a basis for each of them. Its inverse image consists of
bounded linear combinations of the $w_i/D_1$, which gives the
asserted length bound.

\proofpart{ii}
A basis of the dual identifies the torus with a product of circles by evaluation.
The order of a torsion point is the least common multiple of the coordinate orders, which
equals their maximum for a point of prime power order.
\end{proof}

\Needspace{13\baselineskip}
\subsection{The contribution of one large prime}
We now work at a finite place $v$ of $k$ above a rational prime $l$.
Write $A=\mathcal O_v$ for the local multiplier order, $N$ for the local
relative norm and $H_v=\ker(N:A^\times\to\ok_v^\times)$. For $a\in A$ put
\[
              d(a)=na-\Tr_{K/k}a .
\]
This is the linear coefficient of $(1+Xa)^n/N(1+Xa)$.
Write $y_v$ for the component of $y$ in $(K\otimes_k k_v)/M_v$.
For large rational primes $l$ the following lemma supplies a
distribution on a grid of order $l$.

\begin{lem}\label{v:localalt}
Suppose $k_v/\Q_l$ is unramified, $l>2n+1$ and $d(a)y_v\ne0$ for some $a\in A$. Use the transport of
Lemma~\ref{v5:transport} at fixed $t$ to view the local summand in
$\R^{\nabs}/\Lambda$. The law of $u y_v$ for Haar $u\in H_v$ is a mixture
of laws with the following property. For each law there is a point $P_0$
of order $l$ such that, for every $w\in\Lambda^\vee$ with
$\langle w,P_0\rangle\ne0$ in $\T$, the distribution of the pairing with $w$
is supported on a translate of $l^{-1}\Z/\Z$ and assigns mass $O_n(1/l)$
to each grid point.
\end{lem}
\begin{proof}
Let $h\ge1$ be minimal with $l^h y_v=0$. Let $\mathfrak r$ be the preimage of the Jacobson radical of
$A/lA$. Then $\mathfrak r^n\subset l A$ since $A/lA$ has dimension $n$ over $\ok_v/l\ok_v$ and
each nonzero power of its radical strictly contains the next one
by Nakayama's lemma. Put
$H_1=H_v\cap(1+\mathfrak r)$. The group $H_1$ is pro-$l$, by the filtration by powers of $\mathfrak r$ with additive
residue quotients.

\smallskip
\noindent\emph{If $H_1$ moves the point.}
Its image acting on the finite orbit is an abelian $l$-group. Choose $u=1+d\in H_1$ of order $l$ in this image. In $A$,
\[
             (1+d)^l-1=l d\,c,\qquad c\in 1+\mathfrak r.
\]
Indeed $d^{l-1}\in l^2A$, and the intermediate binomial coefficients are divisible by $l$. Thus
$l d y_v=0$ and $d y_v\ne0$. Also $d^{n+1}y_v=0$ because $d^n\in lA$. On any coset of the cyclic action,
starting at $y'=u' y_v$ with $u'\in H_v$, the points have the form
\[
               (1+d)^j y'=y'+\sum_{a=1}^n\binom ja d^a y',
                    \qquad 0\le j<l .
\]
Take $P_0=dy'$ and use any dual vector detecting it. Subtract the first pairing and identify
$l^{-1}\Z/\Z$ with $\F_l$. The result is a nonconstant polynomial in $j$ of degree at most $n$, since its
linear binomial coefficient is nonzero and $n<l$. Each value occurs at most $n$ times. The uniform
distribution on the cyclic orbit gives the asserted law, and averaging over its starting point recovers
the $H_v$-orbit distribution.

\smallskip
\noindent\emph{If $H_1$ fixes the point.}
For $a\in A$ denote its class modulo $\mathfrak r$ by $\bar a$.
Write $\F_q=\ok_v/l\ok_v$ and $B=A/\mathfrak r=\prod_j \F_{q^{f_j}}$ with $s=\sum_j f_j$. The determinant
of multiplication on $A/lA$ and its trace factor through $B$ as
\[
           \Psi(b)=\prod_j N_j(b_j)^{m_j},\qquad
           T(b)=\sum_j m_j\Tr_j(b_j),
           \quad m_j\ge1,\quad \sum_j m_j f_j=n .
\]
Here $N_j,\Tr_j$ are finite field maps. Use a composition series of the regular module, in which every
simple factor of the reduced quotient occurs. The integral determinant and trace equal the relative norm
and trace by scalar extension. The image of $H_v$ is all of $\ker(\Psi:B^\times\to\F_q^\times)$. Lift to a
unit and correct its norm by a scalar in $1+l\ok_v$, possible by Hensel's lemma.

We first rule out $s=1$. In that case every unit is a scalar unit times an element of $H_1$. Indeed its
norm modulo $l$ is the $n$-th power of its residue, so Hensel's lemma gives a scalar $n$-th root of its
norm with that residue. Thus every unit acts on $y_v$ by a scalar. Adding a suitable scalar makes any
$a\in A$ a unit, so $a y_v=\rho(a)y_v$ for a unique $\rho(a)\bmod l^h$ by unramifiedness. This scalar
action is an $\ok_v$-algebra map. For units $b$ we have $Nb\equiv \rho(b)^n\bmod l^h$. Apply this to
$b=a+t$ for $n+1$ scalars $t$ with distinct residues avoiding the one forbidden residue. The Vandermonde
determinant is a unit. Comparing coefficients of $t^{n-1}$ gives $\Tr a\equiv n\rho(a)\bmod l^h$,
contrary to the~hypothesis.

Suppose $s\ge2$. Then $h=1$. Otherwise, for any $a\in A$ with $T(\bar a)=0$ one has
$N(1+l^{h-1}a)\equiv1\bmod l^h$. Correct by a scalar in $1+l^h\ok_v$. The resulting element of $H_1$
fixes $y_v$, so $a$ kills the nonzero point $l^{h-1}y_v$. The annihilator in $A/lA$ would contain the
trace hyperplane and hence equal it. But this hyperplane is not an ideal. On $B$ the trace form
$(x,y)\mapsto T(xy)$ is nondegenerate, since $l>n$ and each finite field trace form is perfect. No
nonzero ideal of $B$ lies in the kernel of $T$, and that kernel has dimension $s-1>0$. This is a contradiction.

Now $l y_v=0$. Every $a\in\mathfrak r$ kills $y_v$, by correcting $1+a$ by a scalar in $1+l\ok_v$ and
using $H_1$. Thus $a\mapsto a y_v$ factors additively through $B$. Take $P_0=y_v$ and use any dual vector
detecting it. On $B$ its pairing is a nonzero $\F_l$-linear functional divided by $l$. It is the trace
from $\F_q$ to $\F_l$ of a nonzero $\F_q$-linear functional, by the trace pairing. Each value in $\F_l$
therefore represents $q/l$ affine hyperplanes over $\F_q$.

On each such hyperplane the polynomial $\Psi-1$ is nonzero as a polynomial. After extension to an
algebraic closure it is a monomial in $s$ independent coordinates, with positive exponents, minus one. A
hyperplane of dimension $s-1>0$ has some nonconstant coordinate, so meets a coordinate plane. The
elementary polynomial zero bound thus gives at most $n q^{s-2}$ solutions on each hyperplane, by
induction in the number of variables. Meanwhile the norm kernel has at least
$\prod_j(q^{f_j}-1)/(q-1)\gg_n q^{s-1}$ elements. Each paired value has probability $O_n(1/l)$.
\end{proof}

\subsection{An orbit bound uniform in the primes}\label{v:allunits}
We measure how much of the order of $y$ is visible to the local unit
actions by the exponent of the image of the additive map $a\mapsto d(a)y$
on $\mathcal O$. Explicitly, put
\[
 E(y)=\min\{E\in\Z_{>0}: E(na-\Tr_{K/k}a)y=0
                                   \text{ for all }a\in\mathcal O\}.
\]
Write $q_y$ for the additive order of $y$, with $q_0=1$. The next proposition
relates $E(y)$ to two different quantities. Part \textup{(i)} bounds
$q_y/E(y)$ in terms of the discriminant. Part \textup{(ii)} bounds the
mass of a small ball in the orbit using $E(y)$ and the relative radius.
We use $\Lambda$, $V_M$ and $z_{tu}$ as in Section~\ref{v:oneplace}.

\begin{prop}\label{v:traceorbit}
Fix $y\in K/M$ and put $E=E(y)$.
\begin{enumerate}
\item The portion of the order not detected by trace differences satisfies
\begin{equation}\label{v:orddisc}
              (q_y/E)^{n-1}\ll_{k,n}\Delta .
\end{equation}
\item For $0<\eta<1$, every $t$, every center $z_*$ in its normalized fiber and $0<\epsilon\le1$,
\begin{equation}\label{v:allorbit}
 \Pr_{u\in V_M}\{\operatorname{dist}(z_{tu},z_*)\le\epsilon\lambda_1(\Lambda)\}
    \ll_{k,n,\eta}\epsilon^{1-\eta}+E^{-1/2}.
\end{equation}
This estimate is uniform even when $E$ is a power of a single fixed prime.
\end{enumerate}
\end{prop}

\begin{proof}
\textup{(i)} The map $a\mapsto (na-\Tr_{K/k}a)y$ is additive, so testing additive generators
suffices. Its image is killed by $q_y$, whence $E\mid q_y$ and $y'=Ey$ has order $q_y/E$.
For $v$ finite put $A=\mathcal O_v$ and let $J_v^0$ be the ideal of $A$
generated by $d(a)=na-\Tr_{K/k}a$, $a\in A$. This ideal kills $y'_v$ by continuity and commutativity. For
an $\ok_v$-basis $a_1=1,a_2,\ldots,a_n$ of $A$, the trace matrix satisfies
\[
              \big(\Tr_{K/k}(a_i a_j)\big)_{ij}
                       \equiv (n a_i a_j)_{ij}\pmod{J_v^0}.
\]
Such a basis exists since 1 is primitive. The matrix $(na_ia_j)_{ij}$ has rank at most one, so every two by two minor of the trace matrix annihilates $y'_v$. Let
$b_1\le\cdots\le b_n$ be the elementary divisor exponents of the trace matrix, and $s_v$ the exponent of
the annihilator of $y'_v$ over $\ok_v$. We have $b_1+b_2\ge s_v$ and $b_1\le v(n)$ from the top left
entry. Consequently
\[
      v(\operatorname{disc}_{\ok}\mathcal O)=\sum b_j
               \ge (n-1)s_v-(n-2)v(n).
\]
Take ideal norms and use $q_y/E\le\N\operatorname{Ann}_{\ok}(y')$ and the absolute discriminant formula.
This proves \eqref{v:orddisc}. It also shows that $y'$ vanishes locally wherever the trace matrix is unimodular.

\proofpart{ii}
\emph{Projection at a single prime.}
Use a short dual basis as in Lemma~\ref{v:dualbasis}. We will first specify a point to detect at each
selected prime and then choose a single bounded linear combination of this basis.

Write $A=\mathcal O_v$ at a finite place $v$. For each $l^e\Vert E$ with $e>0$,
choose one $v\mid l$ and one $a\in A$ for which $d(a)y_v$ has additive order $l^e$.
Indeed $\mathcal O$ is dense in its finite completion and $y$ has finite order. Hence
$e$ is the maximum of the order exponents of the local images at the places above $l$.
In particular $l^e J_v^0$ kills $y_v$, since its annihilator is an
ideal of $A$. Choose the cutoff $L_0\ge20$ depending only on $k,n$
so that every prime $l>L_0$ satisfies the hypotheses of
Lemma~\ref{v:localalt} and $l>n$. Put $j=1+v_l(n!)$, with
$v_l(l)=1$. If $e>j$, consider
\[
             g=\frac{(1+l^j a)^n}{N_{K/k}(1+l^j a)}
                  =1+d\in H_v,\qquad d\in l^j A,
\]
with $H_v$ the local norm-one group. We claim $d y_v$ has order $l^{e-j}$. Write
$N_{K/k}(1+Xa)=\sum_{b=0}^n c_b X^b$. Newton's identities give
\[
              b!\left(c_b-\binom nb a^b\right)\in J_v^0 .
\]
Indeed replace $\Tr(a^m)$ by $na^m$ modulo this ideal in the recurrence for $b c_b$, multiplying by
$(b-1)!$ to use the preceding identities. Since $l^e J_v^0$ kills $y_v$, the terms of degree at least two
in the numerator difference at $X=l^j$ give points killed by $l^{e-j-1}$, using $2j-v_l(n!)=j+1$. The
linear term gives $l^j d(a)y_v$ of order $l^{e-j}$. Division by the scalar unit preserves order.

For any $y''\in H_v y_v$ the same order holds for $d y''$. Select a dual basis vector detecting this full
order after transport. As $a'$ runs from $0$ to $l^{e-j}-1$, the pairings of $g^{a'}y''$ are uniform on a
translate of the grid $l^{-(e-j)}\Z/\Z$. Indeed all differences lie on that grid. For distinct exponents
with positive difference $l^b m$, $l\nmid m$, the difference before pairing is
\[
                         l^b (m+l c)\,d y''\qquad(c\in A).
\]
This follows by the binomial theorem, since $g^{l^b}-1=l^b d(1+l c_b')$ for some $c_b'\in A$, by
induction using $j\ge2$ when $l=2$. The lower power of $g$ in the difference also reduces to one modulo
$lA$. Under the selected pairing the first term has order $l^{e-j-b}$ and the correction has strictly
smaller order. This proves distinctness. To average in $H_v$ first take $y''$ with its original orbit law
and then apply an independent uniform power as above. The marginal law is unchanged.

For $e=1$ and $l>L_0$ use Lemma~\ref{v:localalt} at the selected place. After conditioning
on the mixture component, the pairing with any dual vector detecting $P_0$ is supported
on a translated grid of order $l$, with mass at most $C_n/l$ per point.

\proofstep{One short dual vector for many primes}
Write $R_l=l^{e-j}$ for $e>j$, and $R_l=l$ for $e=1$ when $l>L_0$. Put
$R_l=1$ otherwise. We call a prime with $R_l>1$ detected by a dual vector
if its pairing with the point specified above has order $R_l$.

Freeze the unselected places. At the selected places condition only on the
auxiliary choices in the preceding mixtures, including $y''$ in the case $e>j$.
The remaining local random variables are independent. For each $R_l>1$ we have a
point of order $R_l$ such that any dual vector detecting its full order gives the grid bound above. This
condition on the coefficients in our short dual basis excludes just one homogeneous hyperplane modulo
$l$. Indeed multiply the point by $R_l/l$ to obtain a nonzero point killed by $l$.
Here we use the product Haar law on $V_M$. By additive strong approximation the
torsion class is the sum of the transported local classes. Only finitely many are nonzero,
so fixing all other places merely translates each projected distribution.

Put
\[
       E_2=\prod_{l>L_0,\ l^2\Vert E}l^2,\qquad F_0=E/E_2 .
\]
For $l\le L_0$ simultaneously satisfy the required conditions by the Chinese remainder theorem. Take the
coefficient vector in these residue classes and add the product of the small primes times a vector of
independent integers uniform in $\{0,\ldots,19\}$. At each $l>L_0$ the chance of missing the condition is
at most $1/20$, by varying one coefficient. For $l^e\Vert F_0$ above the cutoff,
$\log R_l\ge(2/3)e\log l$. The small primes lose only a bounded amount of logarithmic size since $j$ is
fixed there. By taking the expectation of the log of the detected product, one choice gives a dual vector $w$ with
\[
  \|w\|\ll_{k,n}1/\lambda_1(\Lambda),\qquad
  \prod_{l\mid F_0\ \mathrm{detected}} R_l\gg_{k,n} F_0^{3/5},
\]
since $(19/20)(2/3)>3/5$. All choices can be made from a bounded finite list after conditioning.

Let $R_1$ be the product of the detected grid sizes including the primes of $E_2$, and $T_1$ the product
of the undetected primes of $E_2$. For $l^2\Vert E_2$ we have $j=1$, $d y''$ of order $l$ and $d^2y''=0$
since $d\in lA$. Thus $g^a y''=y''+a d y''$ gives an actual uniform coset of a subgroup of order $l$
before projection. At an undetected prime this subgroup lies in the kernel of the pairing with $w$.
Together these primes give a uniform coset of a subgroup of order $T_1$ in that kernel, independent of
the other variables. In particular
\[
                         R_1T_1\gg_{k,n} F_0^{3/5}\sqrt{E_2}.
\]

\proofstep{Counting in the fiber}
By the bound on $\|w\|$, the pairing with $w$ maps the target ball into an arc of length $O_{k,n}(\epsilon)$. For any subproduct $R_2$ of the
detected grids, freeze the other detected variables as well as those at the undetected primes of $F_0$.
By coprimality the projected sum is supported on a translate of the grid of size $R_2$.
Each grid point determines at most one tuple of projected values, so its mass is at most
$C_n^{\omega(R_2)}/R_2$, where $\omega$ counts distinct prime divisors. If $R_1\ge1/\epsilon$,
stop at the first subproduct reaching $1/\epsilon$. Its product before the last prime is below
$1/\epsilon$, so $C_n^{\omega(R_2)}\ll_{n,\eta}\epsilon^{-\eta}$. Counting points in the arc gives
$O_{k,n,\eta}(\epsilon^{1-\eta})$.

Suppose $R_1<1/\epsilon$. Using all detected primes, the arc condition costs
$O_{k,n}(C_n^{\omega(F_0)}/R_1)$ since all grids from $E_2$ are uniform. Conditionally on the detected variables and the frozen coordinates,
membership in the ball costs at most $O(\epsilon+1/T_1)$ under the remaining uniform coset. Indeed for
any finite subgroup of order $T_1$ either the ball contains at most one coset point, or their difference
gives a nonzero subgroup element of length at most $2\epsilon\lambda_1$. For $\epsilon<1/32$ take a
multiple with lift of length between $3\epsilon\lambda_1$ and $5\epsilon\lambda_1$ by rounding up. Its
first $\lfloor 1/(12\epsilon)\rfloor$ multiples separate translates of the ball, since their pairwise
differences have lifted lengths at most $\lambda_1/2$ and at least $3\epsilon\lambda_1$. The larger radii
are trivial. The arc condition is independent of the remaining choice because the subgroup pairs to zero.
If $p$ denotes the conditional probability of the ball, we obtain
\[
 p\ll_{k,n} \frac{C_n^{\omega(F_0)}}{R_1}
                     \left(\epsilon+\frac1{T_1}\right)
 \ll_{k,n}\epsilon+E^{-1/2}.
\]
Indeed, $C_n^{\omega(F_0)}\ll_n F_0^{1/10}$ and $R_1\gg_{k,n} F_0^{3/5}$.
For the second term we also use $R_1T_1\gg_{k,n} F_0^{3/5}\sqrt{E_2}$
and $F_0E_2=E$. Removing the conditioning proves \eqref{v:allorbit}.
\end{proof}

\Needspace{12\baselineskip}
\subsection{The two bounds for a single point}
The discriminant determines which estimate is effective at a given
radius. Recall that $c=1/(16n(n-1))$ and $\beta=1/(20n)$.

\begin{proof}[Proof of Proposition~\ref{v:approach} \textup{(ii)}]
Fix $0\ne y\in K/M$ and $0<\epsilon\le1$. Use the notation
$\Lambda=b_P^{-1/\nabs}\Lambda_t$ and $q_y=\ord(y)$.

\proofstep{The discriminant term}
Choose a lift of $y$ to $K$ and set $J'=M+\ok y$ and
$A=[J':M]=\N(\operatorname{Ann}_{\ok}(y))$.
Every nonzero element of the annihilator has absolute norm at least
$A$, so $L(y)^{d_0}\ge A$. If $A\ge\min(\epsilon^{-d_0},\Delta^c)$,
then \eqref{v:tuple} with $r=1$ gives
\begin{equation}\label{v:discpoint}
 \Pr_{t\in[T]}\{\delta_t(y)\le\epsilon\}
     \ll_{k,n} \epsilon^{d_0}+\Delta^{-c}.
\end{equation}

Suppose now that $A<\min(\epsilon^{-d_0},\Delta^c)$. Put
$Q_M=[RM:M]H$ and $Q'=[RJ':J']H$, with $R=\OO_K$ and
$H=|\disc K|^{1/2}$. By \eqref{v:sizes} for $M$,
\[
 Q'=Q_M\,\frac{[RJ':RM]}{A}
       \ge \Delta^{1/(2(n-1))}/A>\Delta^{(8n-1)c}.
\]
Put $J'(t)=K\cap t_f\wh J'$ and
$\Lambda'_t=b_P^{-1/\nabs}d_t\sigma J'(t)$. Additive approximation
and multiplication by $t_f^{-1}$ give
\[
 J'(t)/M(t)\simeq t_f\wh J'/t_f\wh M
          \simeq \wh J'/\wh M\simeq J'/M .
\]
Thus $\Lambda'_t$ contains $\Lambda$ with index $A$ and has covolume
$A^{-1}$. By the finite congruence in Section~\ref{v:conventions},
every lift of the normalized point $z_t=b_P^{-1/\nabs}y_t\bmod\Lambda$
lies in $\Lambda'_t$. No such lift is zero by
Lemma~\ref{v5:transport}~\textup{(ii)}. Hence $\delta_t(y)\le\epsilon$
implies that the unimodular lattice $A^{1/\nabs}\Lambda'_t$ has
a nonzero vector of length at most $u=A^{1/\nabs}\epsilon\le1$.

Use the scales $l_j=(A/b_P)^{1/\nabs}c_j$ and invert the torus
parameter as in Corollary~\ref{v:cusp}. Apply \eqref{v:ballphase}
with $J=J'$, $g=1$ and the required places alone, so that $A_0=2$
suffices as in the proof of Proposition~\ref{pos}~\textup{(iii)}.
For $\nu=1/(7n)$ this gives
\[
 \begin{aligned}
 \Pr_{t\in[T]}\{\delta_t(y)\le\epsilon\}
 &\ll_{k,n} A\epsilon^{\nabs}+(Q')^{-\nu}\\
 &\le \epsilon^{\nabs-d_0}+\Delta^{-\nu(8n-1)c}
 \le \epsilon^{d_0}+\Delta^{-c}.
 \end{aligned}
\]
Here $\nabs=nd_0$ and $\nu(8n-1)\ge1$. This proves
\eqref{v:discpoint} in both ranges.

\proofstep{Uniform decay in the radius}
If $\Delta\ge\epsilon^{-4(n-1)/5}$, then
$\Delta^{-c}\le\epsilon^\beta$, and \eqref{v:discpoint} suffices.
Otherwise discard $\lambda_1(\Lambda)\le\epsilon^{1/8}$ at cost
$O_{k,n}(\epsilon^{d_0/56})$ by \eqref{v:thinlattice}. Average the
remaining indicator over an independent Haar element $u$ of $V_M$
by replacing $t$ with $tu$. This preserves the parameter law and
leaves $\Lambda$ fixed. For a fixed remaining $t$, the inner
average is zero unless some $z_{tu}$ has a lift $v$ with
$\|v\|\le\epsilon$. For any such lift,
Lemma~\ref{v5:transport} gives $q_y v\in\Lambda\setminus\{0\}$, whence
$q_y\epsilon\ge\lambda_1(\Lambda)>\epsilon^{1/8}$. Proposition~\ref{v:traceorbit}
\textup{(i)} now implies
\[
             E(y)\gg_{k,n}\epsilon^{-7/8+4/5}=\epsilon^{-3/40}.
\]
This bound depends only on $y$ and the arithmetic data. Apply
Proposition~\ref{v:traceorbit} \textup{(ii)} to the entire inner average, at center zero
with $\eta=1/2$ and relative radius $\epsilon^{7/8}$, since
$\epsilon<\epsilon^{7/8}\lambda_1(\Lambda)$. Adding back the discarded mass gives
\[
 \Pr_{t\in[T]}\{\delta_t(y)\le\epsilon\}
 \ll_{k,n}\epsilon^{d_0/56}+\epsilon^{7/16}+\epsilon^{3/80}
 \ll_{k,n}\epsilon^{1/(20n)},
\]
since $n\ge3$. Together with \eqref{v:discpoint} this proves
\eqref{v:one}.
\end{proof}

\end{document}